\documentclass[aps,pra,reprint,nofootinbib,longbibliography]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{21,64,111}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,
  pdfauthor={Alexander Schmidhuber},
  pdftitle={Canonical Labeling of Random Linear Codes},
  bookmarksnumbered=true]{hyperref}

\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\newcommand{\pr}{\operatorname{Pr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{Tr}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Hull}{\operatorname{Hull}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\rref}{\operatorname{rref}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}

\newcommand{\qref}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\dref}[2]{\href{https://doi.org/#1}{#2}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}%
  {\z@}%
  {1.15ex \@plus.5ex \@minus.2ex}%
  {-0.85em}%
  {\normalfont\bfseries}}
\makeatother

\begin{document}

\title{Canonical Labeling of Random Linear Codes}

\author{\normalfont\small communicated by\\[0.25em]\normalsize Alexander Schmidhuber}
\affiliation{Center for Theoretical Physics, Massachusetts Institute of Technology}

\date{\today}

\begin{abstract}
Deciding whether two linear codes are equivalent up to coordinate
permutations or column scalings is a foundational problem in coding theory
and post-quantum cryptography, underlying the security of code-based
signature schemes and recent quantum money proposals. While random graphs
were shown decades ago to admit simple polynomial-time canonical labeling,
random linear codes have resisted rigorous analysis: unlike graphs, codes
have no canonical basis, and existing algorithms remain heuristic and
typically break down when a code intersects its dual nontrivially (a
nontrivial hull), which includes most binary codes. In this paper, we give
deterministic polynomial-time algorithms that compute canonical forms,
exact automorphism groups, and canonical labelings for random linear codes
of length $m$ over any finite field $\F_q$, with no restriction on the
hull. Combining orthogonal projections with coordinatewise products solves
permutation equivalence in time $O(m^3)$ over every finite field---with
negligible failure probability uniformly in $q$ whenever both dimension
and codimension are superlogarithmic---and extends in the same time to
signed and Hermitian symmetries over larger fields, as well as to full
monomial and semilinear equivalence over $\F_3$ and $\F_4$ in time
$O(m^4)$. Strikingly, rigidity is not the barrier to canonicalization:
over any fixed field, our algorithms recover exact canonical forms and
automorphism groups a factor of two below the $2\log_q m$ rigidity
threshold, even when codes have nontrivial symmetries. We also determine
the exact probability of rigidity across the critical window and tighten
the rigidity threshold directly to $2\log_q m+\omega(1)$, canonically
labeling almost all rigid codes. Finally, our results unconditionally
resolve an open assumption in code-based cryptography (Bardet et al.,
CRYPTO 2026), yield canonical forms for random matroids and quantum
stabilizer codes, and are validated numerically on random and binary Goppa
codes.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Determining whether two linear codes $C,C'\leq\F_q^m$ are related by a
coordinate permutation is the \emph{permutation code equivalence problem}
(PEP). A stronger task is \emph{canonical labeling}: given a single
generator matrix of $C$, deterministically assign an intrinsic bijection
$\ell_C:[m]\to[m]$ satisfying
\begin{equation}
 \ell_{\pi C}(\pi j)=\ell_C(j)
 \qquad\text{for all }\pi\in S_m,\ j\in[m],
 \label{eq:canonical}
\end{equation}
independent of the chosen basis of $C$. Whenever $\ell_C$ succeeds on $C$,
putting the columns of $C$ in the order induced by $\ell_C$ and taking the
reduced row echelon form yields a canonical representative of the orbit of
$C$, solves PEP against \emph{every} target code $C'$ by direct comparison,
and certifies that the permutation automorphism group $\Aut_{S_m}(C)$ is
trivial.

For graphs, Babai, Erd\H{o}s, and Selkow~\cite{BES} and Babai and
Ku\v{c}era~\cite{BK} proved decades ago that simple degree-based invariants
canonically label almost all random graphs in polynomial time. For linear
codes, the situation has remained markedly different. Sendrier's Support
Splitting Algorithm (SSA)~\cite{Sendrier} is remarkably effective in
practice when the hull $H=C\cap C^\perp$ has small dimension, and Bardet,
Otmani, and Saeed-Taha~\cite{BOST} showed that PEP reduces to graph
isomorphism for trivial-hull codes via the orthogonal projector
$P_C=M^{\mathsf T}(MM^{\mathsf T})^{-1}M$ (see also
Pendavingh~\cite{Pendavingh} over $\F_2$). Yet the running time and success
probability of SSA on random codes remain heuristic~\cite[Sec.~3.2]{Simos},
\cite[Sec.~5 and Table~1]{Survey}. Even the existence of a polynomial-time
permutation signature separating an information set on almost all
trivial-hull codes was recently isolated as an explicit open assumption
(Assumption~1) in the CRYPTO~2026 linear-equivalence framework of Bardet,
Brion, Otmani, Saeed, and Sendrier~\cite{BBOSS}. Meanwhile, a random binary
code has trivial hull with limiting probability only
$\prod_{j\geq 1}(1+2^{-j})^{-1}\approx 0.4194$~\cite{SendHull,Carlet}, so
any analysis restricted to trivial hulls misses the majority of binary
codes.

A separate line of work studies the purely combinatorial question of
\emph{rigidity}: when does a uniformly random $n$-dimensional code
$C\leq\F_q^m$ have trivial automorphism group? Putting $k=\min(n,m-n)$,
Lefmann, Phelps, and R\"odl~\cite{LPR} proved that random binary codes are
rigid with probability $1-o(1)$ whenever $k\geq(2+\delta)\log_2 m$ (and
non-rigid with constant probability below $2\log_2 m$ by the birthday
collision of generator columns). Very recently, Li, Wang, and
Zhou~\cite{LWZ} extended this sharp rigidity threshold to monomial
automorphisms over every fixed prime power $q$, establishing trivial
monomial automorphism group with probability $1-o(1)$ whenever
$k\geq(2+\delta)\log_q m$. Rigidity guarantees that an equivalence
permutation is unique, but gives no efficient algorithm to find it.
Conversely, our results show that rigidity is not the algorithmic
threshold for canonicalization: deterministic polynomial-time exact
canonical forms and exact automorphism groups $\Aut_{S_m}(C)$ are
recovered a factor of two below the rigidity threshold---down to
$k\geq(1+\delta)\log_q m$---even on non-rigid codes. A separate,
self-contained Poissonization argument (Lemma~\ref{lem:poisson-rigid})
pins the probability that this automorphism group is trivial, yielding the
exact birthday-window rigidity law and the sharp threshold
$2\log_q m+\omega(1)$ without appeal to external rigidity bounds, while
our algorithm canonically labels almost all rigid codes throughout the
window.

Beyond permutations, \emph{monomial} (linear) code equivalence allows both
coordinate permutations and independent nonzero column scalings
$d\in(\F_q^\times)^m$. Sendrier and Simos~\cite{Simos} observed a striking
dichotomy via the closure reduction: heuristically, monomial equivalence is
easy for random codes over $\F_3$ and $\F_4$, whereas for $q\geq 5$ the
reduction maps random instances into hard large-hull instances of PEP. This
barrier underlies modern code-based signature schemes such as LESS.

\paragraph{Motivation from quantum money.}
A direct algorithmic motivation for the present work comes from our
companion paper~\cite{Companion}, which breaks the symmetric-group quantum
money and quantum lightning proposals of Bostanci, Nehoran, and
Zhandry~\cite{BNZ}. While quantum lightning and signed public-key quantum
money fall without solving PEP on random codes, breaking a strengthened
verifier equipped with an exact orbit-membership oracle for a random code
over a small or moderate field reduces directly to efficient permutation
recovery on almost all codes. The canonical labeling results proved here
close that remaining regime and, as we show in Section~\ref{sec:exp},
empirically extend even to classical irreducible binary Goppa codes of the
type used in McEliece.

\subsection{Main results}\label{sec:results}

Throughout, we consider two standard ensembles for a random $n$-dimensional
linear code $C\leq\F_q^m$ of length $m$ ($0<n<m$; matching companion
paper~\cite{Companion}, we use $(m,n)$ for length and dimension rather than
the coding-theory convention $[n,k]$ and reserve $k:=\min(n,m-n)$):
\begin{enumerate}
\item the \emph{uniform subspace model}, where $C$ is drawn uniformly from
the Grassmannian $\Gr(n,m;\F_q)$; and
\item the \emph{uniform systematic model}, where $C$ is generated by
$[I_n\mid B]$ with $B$ uniform over $\F_q^{n\times(m-n)}$.
\end{enumerate}
We measure running time in field operations and comparisons of field
elements (each taking time $\poly(\log q)$ in standard bit arithmetic). A
function of $m$ is \emph{negligible} if it is $o(m^{-c})$ for every constant
$c>0$.

\begin{theorem}[Permutation canonical forms, exact automorphisms, and sharp
rigidity]\label{thm:perm}
Let $C\leq\F_q^m$ be an $n$-dimensional linear code with $k=\min(n,m-n)$,
given by an arbitrary generator matrix, and set $W_{\mathrm{code}}=C$ if
$n\leq m/2$ and $W_{\mathrm{code}}=C^\perp$ if $n>m/2$. There is a
deterministic zero-seed algorithm running in worst-case time $O(m^3)$
across all prime powers $q\geq 2$ that outputs either failure or a
basis-independent, $S_m$-invariant canonical reduced row echelon form
$R(C)$ equivalent to $C$ under $S_m$, together with a subgroup
$\widehat{\Aut}(C)\leq S_m$ and a canonical coordinate labeling
$\ell_C:[m]\to[m]$ satisfying Eq.~\eqref{eq:canonical} whenever
$\widehat{\Aut}(C)=\{\mathrm{id}\}$. Under either the uniform subspace or
uniform systematic model:
\begin{enumerate}
\item \emph{Superlogarithmic dimension ($k=\omega(\log m)$):}
Augmenting the zero-seed algorithm with Schur-power hull extension
($q\geq 3$) outputs $R(C)$, $\widehat{\Aut}(C)=\{\mathrm{id}\}$, and a
bijective labeling $\ell_C$ in worst-case time $O(m^3)$ for every $q\geq 2$.
The failure probability is negligible in $m$ \emph{uniformly over all
finite fields $\F_q$}, overcoming the $\Omega(m^{-2})$ empty-seed
obstruction of Proposition~\ref{prop:obstruction}.
\item \emph{Exact canonical forms and automorphism groups below rigidity
(fixed $q\geq 2$, $k\geq(1+\delta)\log_q m$):}
For every fixed prime power $q\geq 2$ and every $\delta>0$, whenever
$k\geq(1+\delta)\log_q m$, the zero-seed $O(m^3)$ algorithm (using the
two-stage branch for $k\leq\lceil\log_q m\rceil^2$ and the single-stage
branch above) outputs an exact $S_m$-invariant canonical form $R(C)$
(solving PEP even on non-rigid codes) and the exact automorphism group
$\widehat{\Aut}(C)=\Aut_{S_m}(C)$ with failure probability negligible in
$m$ for every $q\geq 3$, and $O(2^{-k})+m^{-\omega(1)}$ for $q=2$ (the
$O(2^{-k})$ term coming solely from the even-weight event
$\one_Z\in U^\perp$). Moreover, the joint event that
$\Aut_{S_m}(C)=\{\mathrm{id}\}$ yet $\ell_C$ fails has the same
probability bound.
\item \emph{Exact birthday law and sharp rigidity (fixed $q\geq 2$):}
For every fixed prime power $q\geq 2$ (including $q=2$) and every
$\delta>0$, whenever $(1+\delta)\log_q m\leq k\leq\frac14\sqrt{m/\ln q}$,
every permutation automorphism of $C$ fixes $W_{\mathrm{code}}$ pointwise
except with probability $e^{-\Omega(m)}$, and
\begin{equation}
 \Bigl|\pr\bigl(\Aut_{S_m}(C)=\{\mathrm{id}\}\bigr)
 -\prod_{j=0}^{m-1}\Bigl(1-\frac{j}{q^k}\Bigr)\Bigr|
 = O_q(q^{-k/2})
 \label{eq:birthday-law}
\end{equation}
(with error $e^{-\Omega(m)}$ in the uniform subspace model). In particular:
\begin{itemize}
\item in the critical window $k=2\log_q m+c_m$ with $c_m=O(1)$, rigidity
holds with probability $\exp(-\frac12 q^{-c_m})+O_q(m^{-1})$, and the
algorithm canonically labels $1-m^{-\omega(1)}$ of all rigid codes for
every $q\geq 3$ (and $1-O(m^{-2})$ for $q=2$);
\item whenever $k=2\log_q m+\omega(1)$ (for all $k\leq m/2$), a random code
is permutation rigid and canonically labeled with probability $1-o(1)$,
without appealing to external rigidity bounds (strictly tightening the
$(2+\delta)\log_q m$ thresholds of~\cite{LPR,LWZ}).
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{table*}[t]
\centering
\caption{Summary of the algorithms in Theorems~\ref{thm:perm}
and~\ref{thm:monomial}. Here $\delta>0$ is arbitrary, $q_0$ denotes the
ambient field size ($q$, or $Q=q^2$ in the Hermitian rows), and
$h_d=|H_{\mathrm{diag}}|$ is the diagonal subgroup size governing the
critical birthday law $\exp(-\frac{h_d}{2}q_0^{-c_m})$ at
$k=2\log_{q_0} m+c_m$. All rigidity thresholds $2\log_{q_0} m+\omega(1)$
are proved directly without external rigidity bounds. Every infinite family ($S_m$, $B_m$ for $q\geq 5$, and $U_m(\F_{q^2})$ for
$q\geq 3$) runs in zero-seed $O(m^3)$ field operations (plus
$O(m(\log q)^2)$ field operations for $\mu_{q+1}$ phase recovery when
$\log q\gg m$, still $O(m^3\poly(\log q))$ bit operations) with negligible
failure uniformly in $q$ at $k=\omega(\log m)$ via Schur-power hull
extension, while $\F_3$ and $\F_4$ run in $1$-seed $O(m^4)$ time; down to $(1+\delta)\log_{q_0} m$ for
fixed fields, exact $R(C)$ and $\Aut_{G_m}(C)$ succeed with negligible
failure $m^{-\omega(1)}$ for every $q_0\geq 3$ (and $O(2^{-k})+m^{-\omega(1)}$
for $q=2$).}
\label{tab:variants}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccccc@{}}
\toprule
Group / Field & Seeds & Time & Exact $R(C)$ \& $\Aut$ & Rigid labeling (self-cont.) & Uniform-$q$ ($\omega(\log m)$) \\
\midrule
$S_m$, all $q\geq 2$ & $0$ & $O(m^3)$ & $(1+\delta)\log_q m$ & $2\log_q m+\omega(1)$ ($h_d=1$) & $m^{-\omega(1)}$ (Schur-power) \\
\midrule
$B_m$, odd $q\geq 5$ & $0$ & $O(m^3)$ & $(1+\delta)\log_q m$ & $2\log_q m+\omega(1)$ ($h_d=2$) & $m^{-\omega(1)}$ (Schur-power) \\
$U_m(\F_{q^2})$, $q\geq 3$ & $0$ & $O(m^3)$ & $(1+\delta)\log_Q m$ & $2\log_Q m+\omega(1)$ ($h_d=q+1$) & $m^{-\omega(1)}$ (Schur-power) \\
$B_m=\mathrm{Mon}$, $q=3$ & $1$ & $O(m^4)$ & $(1+\delta)\log_3 m$ & $2\log_3 m+\omega(1)$ ($h_d=2$) & $m^{-\omega(1)}$ (fixed $q$) \\
$U_m(\F_4)=\mathrm{Mon}$ & $1$ & $O(m^4)$ & $(1+\delta)\log_4 m$ & $2\log_4 m+\omega(1)$ ($h_d=3$) & $m^{-\omega(1)}$ (fixed $q$) \\
$\Gamma U_m(\F_4)$ (semilin.) & $1$ & $O(m^4)$ & $(1+\delta)\log_4 m$ & $2\log_4 m+\omega(1)$ ($h_d=3$) & $m^{-\omega(1)}$ (fixed $q$) \\
\bottomrule
\end{tabular}
\end{table*}

\paragraph{Overview of techniques.}
Table~\ref{tab:variants} summarizes the algorithms in
Theorems~\ref{thm:perm} and~\ref{thm:monomial}. The core idea is simple.
When the hull $H=C\cap C^\perp$ vanishes, orthogonal projection $P_C$ and
coordinatewise (Hadamard/Schur) multiplication $\circ$ are both
$S_m$-equivariant; coordinatewise Schur products have recently been
exploited for code equivalence by Battagliola, Mora, and
Santini~\cite{BMS}, and here iterating $P_C$ with $\circ$ yields a
zero-seed deterministic invariant. For $q\geq 3$, starting from
$x_1=\one$, $x_2=u_1^{\circ 2}$, and iterating $x_{i+1}=u_{i-1}\circ u_i$
with $u_i=P_C x_i$ distinguishes all $m$ positions in a single $O(m^3)$
pass. Over $\F_2$, squaring is the identity ($u_1^{\circ 2}=u_1$), so we
instead evaluate four steps simultaneously across all $a\in Z$ using two
binary matrix multiplications ($O(m^3)$), record each coordinate's
$16$-entry joint histogram $H_4(a)$, and initialize $x_2=e_{a_r}$ on the
top canonical coordinates whose histograms are unique---unifying $q=2$ and
$q\geq 3$ into a single zero-seed $O(m^3)$ framework (and a matching
$3$-step multiset $H_3(a)$ removes both the $q^{-k}$ Stage-1 bottleneck
for $q\geq 3$ and the external seed search for $B_m$ ($q\geq 5$) and
$U_m(\F_{q^2})$ ($q\geq 3$)).
When $H\neq 0$, the projection $P_U$ remains well defined on the quotient
$W=H^\perp/H$: its entries are unambiguous on the hull-zero set
$Z=\{j:h(j)=0\ \forall h\in H\}$, and differences $u_i(j)-u_i(\ell)$ are
unambiguous inside each nonzero hull coordinate class. Comparing incident
pair signatures within each class breaks all coordinate symmetries without
ever computing a canonical basis of $H$.

Three clean technical ingredients push this framework to its sharp limits
across every dimension regime and field size, with \emph{no} Gram-radical
contraction or heavy dependence machinery:
\begin{itemize}
\item \emph{Two-stage square-free subset spanning, histogram seed
selection, and directed separation} in
Sections~\ref{sec:multiset}--\ref{sec:twostage-proof}:
for $k\leq\lceil\log_q m\rceil^2$, running Stage~1 for only
$s=O(\log\log m)$ steps ($s\approx\log_2(4K\log_2 K)$) keeps $2s\ll K$, so
the elementary three-line bound $16q^{2s-K}$ controls output dependence
without any Gram-radical analysis. Projecting all $L_0=O(K\log K)$
square-free subset products $\one_Z\circ\prod_{i\in I}u_i$ ($|I|\geq 3$)
onto $U$ spans the entire quotient $U=W_{\mathrm{code}}/H$ except with
negligible probability $m^{-\omega(1)}$, while testing the top
$c=\lceil\log_2 m\rceil$ unique-$H_3$ (or $H_4$ for $q=2$) canonical
coordinates still costs $O(m^2\log^4 m)=o(m^3)$ before a single final RREF
and drives Stage-1 failure to $m^{-\omega(1)}$ for every $q\geq 3$ (and
$O(2^{-k})+m^{-\omega(1)}$ for $q=2$). Evaluating the canonical basis
$(b_1,\dots,b_K)$ via \emph{directed} difference multisets
$M(j)$ over same-type pairs $(j,\ell)$
produces no false ties on $Z$, and greedily extracting
$r=\lfloor\frac\delta 2\log_q m\rfloor$ independent difference vectors
bounds false ties on $[m]\setminus Z$ by $m^{-\omega(1)}$ down to
$(1+\delta)\log_q m$. Verifying that coordinates in each tied signature
class carry identical columns of $W_{\mathrm{code}}$ yields exact
canonical forms even on non-rigid codes and exact automorphism groups
$\Aut_{S_m}(C)=\prod_E\operatorname{Sym}(E)$ for all $q\geq 2$.
\item \emph{Universal Poissonization rigidity}
(Lemma~\ref{lem:poisson-rigid}): for any diagonal subgroup
$H_{\mathrm{diag}}\leq\F_q^\times$ of size $h_d$ and
$G_m=H_{\mathrm{diag}}^m\rtimes S_m$, Poissonizing column-orbit counts
rules out all non-scalar matrix actions $A\in\GL_k(\F_q)\setminus
(H_{\mathrm{diag}}\cdot I_k)$ with probability $1-e^{-\Omega(m)}$ across
$(1+\delta)\log_q m\leq k\leq\frac14\sqrt{m/\ln q}$. Every automorphism
therefore reduces to zero-column scalings and proportional-column swaps,
immediately giving the exact birthday transition
$\exp(-\frac{h_d}{2}q^{-c_m})+O_q(m^{-1})$ and sharp rigidity at
$2\log_q m+\omega(1)$ for every group in Table~\ref{tab:variants} (and for
full monomial equivalence over every fixed $\F_q$).
\item \emph{Schur-power hull extension} (Section~\ref{sec:schur}):
over growing fields where $Z$ can vanish with probability $\Omega(m^{-2})$
(Proposition~\ref{prop:obstruction}), we replace $Z$ with the orthogonal
complement of a basis-independent, $G_m$-equivariant Schur-power extension
($K_r=H+H^{\star r}$ for $S_m$ and odd $r\equiv 3\pmod 4$ for $B_m$;
$K_r^{(H)}=H_H+H_H^{\star(r,r+1)}$ for $U_m(\F_{q^2})$). A multivariate
free-monomial uniformity lemma derived from Weil's additive character-sum
bound~\cite[Theorem~5.38]{LN}, paired with an explicit nonvanishing
witness, shows that $K_{r_t}$ is nondegenerate for some
$t\leq\lceil(\ln\ln m)^2\rceil+2$ except with negligible probability
$m^{-\omega(1)}$ uniformly across all fields, yielding zero-seed
$K^\perp$-relativized $O(m^3)$ algorithms for all three infinite families
in Table~\ref{tab:variants}.
\end{itemize}

Next, we extend the quotient-projection framework beyond coordinate
permutations to two natural monomial isometry groups: the \emph{signed
permutation group} $B_m=\{\pm 1\}^m\rtimes S_m$ acting on $\F_q^m$ in odd
characteristic, and the \emph{Hermitian unitary monomial group}
$U_m(\F_{q^2})=\mu_{q+1}^m\rtimes S_m$ acting on $\F_{q^2}^m$, where
$\mu_{q+1}=\{\alpha\in\F_{q^2}^\times:\alpha^{q+1}=1\}$. Because
$\F_3^\times=\{\pm 1\}$ and $\F_4^\times=\mu_3$, these two groups equal the
\emph{full monomial groups} over $\F_3$ and $\F_4$, respectively, providing
a rigorous algorithmic counterpart to the $q\in\{3,4\}$ side of the
Sendrier--Simos dichotomy~\cite{Simos}. Over $\F_4$, adjoining the
Frobenius automorphism $\sigma(x)=x^2$ gives the \emph{full semilinear
equivalence group}
$\Gamma U_m(\F_4)=U_m(\F_4)\rtimes\operatorname{Gal}(\F_4/\F_2)$.

\begin{theorem}[Signed, Hermitian, and $\F_3/\F_4$ monomial and semilinear
equivalence]\label{thm:monomial}
Let $G_m$ denote (a) the signed permutation group
$B_m=\{\pm 1\}^m\rtimes S_m$ over an odd-characteristic field $\F_q$,
(b) the Hermitian unitary monomial group $U_m(\F_{q^2})=\mu_{q+1}^m\rtimes
S_m$ over a quadratic extension $\F_Q=\F_{q^2}$, or (c) the full semilinear
group $\Gamma U_m(\F_4)=U_m(\F_4)\rtimes\operatorname{Gal}(\F_4/\F_2)$
over $\F_4$. Let $S(G_m)\trianglelefteq G_m$ be its subgroup of global
scalar matrices ($\{\pm I\}$ in~(a), $\mu_{q+1}\cdot I$ in~(b),
$\F_4^\times\cdot I$ in~(c)), of size $h_d=|S(G_m)|$ ($2$ in~(a), $q+1$
in~(b), $3$ in~(c)), and write $q_0$ for $q$ in~(a), $Q$ in~(b), and $4$
in~(c). There is a deterministic polynomial-time algorithm---running in
worst-case time $O(m^3)$ with zero seeds for $B_m$ ($q\geq 5$) and
$U_m(\F_{q^2})$ ($q\geq 3$, plus $O(m(\log q)^2)$ field operations for
$\mu_{q+1}$ phase recovery, which is $O(m^3)$ whenever $\log q=O(m)$ and
$O(m^3\poly(\log q))$ bit operations for all $q$), and $O(m^4)$ with one
seed for $q=3$ in~(a), $Q=4$ in~(b), and~(c)---that outputs either failure
or a
basis-independent, $G_m$-invariant canonical form $R(C)$ (equivalent to $C$
under $G_m$), together with a subgroup $\widehat{\Aut}_{G_m}(C)\leq G_m$
and a canonical coset $g_C\in G_m/S(G_m)$ satisfying
$g_{hC}\equiv g_C h^{-1}\pmod{S(G_m)}$ for all $h\in G_m$ whenever
$\widehat{\Aut}_{G_m}(C)=S(G_m)$. Under either the uniform subspace or
uniform systematic model:
\begin{enumerate}
\item \emph{Superlogarithmic dimension ($k=\omega(\log m)$):}
Augmenting the zero-seed algorithms with odd ($B_m$) and Hermitian
($U_m(\F_{q^2})$) Schur-power hull extension, $R(C)$,
$\widehat{\Aut}_{G_m}(C)=S(G_m)$, and $g_C$ succeed in worst-case time
$O(m^3)$ (zero seeds, $q\geq 5$ in~(a) and $q\geq 3$ in~(b)) or $O(m^4)$
(one seed, $\F_3$ and $\F_4$) with failure probability negligible in $m$,
\emph{uniformly over all fields} in~(a) and~(b).
\item \emph{Exact canonical forms and automorphism groups below rigidity
(fixed field, $\delta>0$):}
Whenever $k\geq(1+\delta)\log_{q_0} m$, the algorithm (two-stage for
$k\leq\lceil\log_{q_0} m\rceil^2$ and single-stage above) outputs an exact
$G_m$-invariant canonical form $R(C)$ and the exact automorphism group
$\widehat{\Aut}_{G_m}(C)=\Aut_{G_m}(C)$ with failure probability
\emph{negligible in $m$}. Moreover, the joint event that
$\Aut_{G_m}(C)=S(G_m)$ yet $g_C$ fails has negligible probability in $m$.
\item \emph{Exact birthday law and sharp rigidity (fixed field):}
For every $(1+\delta)\log_{q_0} m\leq k\leq\frac14\sqrt{m/\ln q_0}$,
\begin{multline}
 \Bigl|\pr\bigl(\Aut_{G_m}(C)=S(G_m)\bigr)
 -\prod_{j=0}^{m-1}\Bigl(1-\frac{1+h_d j}{q_0^k}\Bigr)\Bigr|\\
 = O_{q_0}(q_0^{-k/2})
 \label{eq:mon-birthday-law}
\end{multline}
(with error $e^{-\Omega(m)}$ in the uniform subspace model). In particular,
at $k=2\log_{q_0} m+c_m$ with $c_m=O(1)$, rigidity holds with probability
$\exp(-\frac{h_d}{2}q_0^{-c_m})+O_{q_0}(m^{-1})$, and $g_C$ succeeds on
$1-m^{-\omega(1)}$ of all rigid codes; for $k=2\log_{q_0} m+\omega(1)$
(for all $k\leq m/2$), a random code is $G_m$-rigid and canonically
labeled with probability $1-o(1)$ (strictly tightening~\cite{LWZ}).
\end{enumerate}
\end{theorem}

Three algebraic ideas power Theorem~\ref{thm:monomial}. First, replacing
the quadratic step $u_{i-1}\circ u_i$ by $u_{i-1}^{\circ 2}\circ u_i$ for
$B_m$ and $u_{i-1}^{\circ(q+1)}\circ u_i$ for $U_m(\F_{q^2})$ cancels all
individual coordinate scalings while carrying a single global scalar
$\alpha$. Second, whenever $q\geq 5$ in~(a) or $q\geq 3$ in~(b),
evaluating three steps simultaneously across all $a\in Z$ via two $O(m^3)$
matrix products and selecting canonical seeds via the $G_m$-invariant
projective multiset $H_3(a)$ eliminates seed search entirely ($O(m^3)$
zero-seed, extending via odd and Hermitian Schur powers to uniform-in-$q$
negligible failure); for $\F_3$ and $\F_4$, where $y^3=y$ and $y^4=y$ kill
the unary power step, selecting the second seed via the $4$-step invariant
histogram $H_4^{(a)}(b)$ reduces the running time from $O(m^5)$ to
$1$-seed $O(m^4)$. Third, in Stage~2, odd-sized square-free products
$\one_Z\circ\prod_{i\in I}u_i$ (for $B_m$) and balanced conjugate products
$\one_Z\circ\prod_{a\in I}u_a^{\circ q}\circ\prod_{b\in J}u_b$ with
$|J|=|I|+1$ (for $U_m(\F_{q^2})$) span the full quotient $U$ in only
$s=O(\log\log m)$ steps with negligible failure down to
$(1+\delta)\log_{q_0} m$, while for~(c) a short Galois-descent count
bounds nontrivial Frobenius-semilinear automorphisms by
$2^{-\Omega(m\log m)}$.

Finally, Theorems~\ref{thm:perm} and~\ref{thm:monomial} yield three direct
corollaries proved in Section~\ref{sec:apps}:
\begin{enumerate}
\item \emph{Trivial-hull signatures (Corollary~\ref{cor:bboss}):}
Assumption~1 of Bardet et al.~\cite{BBOSS} holds unconditionally in
deterministic time $O(m^3)$ for all $q\geq 2$, with failure negligible in
$m$ uniformly over all fields $\F_q$ for $k=\omega(\log m)$, and for every
fixed $q\geq 2$ down to the sharp threshold $k=2\log_q m+\omega(1)$ (with
negligible joint failure $m^{-\omega(1)}$ on rigid trivial-hull codes
inside the critical window for every $q\geq 3$, and $O(m^{-2})$ for
$q=2$). The conditioning step uses a short, self-contained uniform-in-$q,n$
lower bound $\pr(C\cap C^\perp=0)\geq 1/9-o(1)$ across all $q\geq 2$ and
all $1\leq n\leq m-1$.
\item \emph{Binary, ternary, and quaternary matroids
(Corollary~\ref{cor:matroids}):}
Random represented matroids over $\F_2$, $\F_3$, and $\F_4$---the exact
three finite fields over which $3$-connected matroids are uniquely
representable~\cite{BrylawskiLucas,Kahn,Oxley}---admit deterministic
polynomial-time exact canonical isomorphism forms ($O(m^3)$ for $q=2$,
$O(m^4)$ for $q\in\{3,4\}$) down to $k\geq(1+\delta)\log_q m$ for
$q\in\{2,3\}$ (with negligible failure for $q=3$ and
$O(2^{-k})+m^{-\omega(1)}$ for $q=2$) and $k=2\log_4 m+\omega(1)$ for
$q=4$, and canonical ground-set labeling down to $k=2\log_q m+\omega(1)$
for all $q\in\{2,3,4\}$ (with negligible failure for $k=\omega(\log m)$).
\item \emph{Random binary stabilizer and CSS codes
(Corollary~\ref{cor:stab}):} Uniformly random $[[m,m-r]]$ binary stabilizer
codes admit deterministic $O(m^3)$ exact canonical signed stabilizer
matrices and canonical labeling of all $m$ physical qubits (certifying
physical qubit-permutation rigidity) down to
$\min(r,m-r)\geq(1+\delta)\log_2 m$---a factor of two below classical
binary codes---with negligible failure for $\omega(\log m)$, whereas random
CSS codes admit $O(m^3)$ canonical qubit labeling down to
$2\log_2 m+\omega(1)$ (negligible for $\omega(\log m)$).
\end{enumerate}

The remainder of the paper is organized as follows. Section~\ref{sec:alg}
presents the single-stage and two-stage quotient-projection algorithms,
exact canonical forms and automorphism groups, and worst-case complexity
bounds. Section~\ref{sec:count} develops the probabilistic
analysis---transcript counting, histogram seed selection, incident-edge
separation, square-free subset spanning, directed-multiset separation, and
universal Poissonization rigidity---proving parts~2 and~3 of
Theorem~\ref{thm:perm} (and the fixed-$q$ case of part~1).
Section~\ref{sec:growing} proves the $\Omega(m^{-2})$ empty-seed
obstruction at $q=m^2$ and establishes uniform-in-$q$ negligible failure
in fixed cubic time $O(m^3)$ via Schur-power hull extension (for $S_m$,
$B_m$, and $U_m(\F_{q^2})$), completing Theorem~\ref{thm:perm}(1).
Section~\ref{sec:monomial} proves Theorem~\ref{thm:monomial} for $B_m$,
$U_m(\F_{q^2})$, and $\Gamma U_m(\F_4)$. Section~\ref{sec:apps} proves the
three corollaries. Section~\ref{sec:exp} reports numerical benchmarks
across all regimes, including forced $Z=\varnothing$ Schur-power hull
extensions (for $S_m$, $B_m$, and $U_m(\F_{q^2})$), critical-window and
sub-rigidity sweeps, zero-seed $O(m^3)$ signed and Hermitian recovery,
$1$-seed $O(m^4)$ $\F_3/\F_4$ recovery, exact automorphism verification,
stabilizer codes, and classical irreducible binary Goppa codes.
Section~\ref{sec:disc} closes with open directions.

\paragraph{AI disclosure.}
The results presented in this paper arose from a broader research program
aimed at developing efficient quantum algorithms for certain algebraic
problems. They are presented separately because they may be of independent
interest.

The broader program makes extensive use of large language models, including
GPT-6 through GPT-6.3, Gemini 4 Neon and Carbon, Claude Opus 5.5, Opus 5.6,
and Fable 5.2. Large language models contributed to the discovery of the
results, the development of the proofs, the cross-checking of technical
details, and the preparation of the manuscript. The author checked the main
results and arguments and assumes responsibility for the contents of this
paper.

\section{Projections, Hadamard recursions, and canonical ordering}
\label{sec:alg}

Let $C\leq\F_q^m$ be an $n$-dimensional linear code equipped with the
standard bilinear dot product $\langle x,y\rangle=\sum_{j=1}^m x_j y_j$.
Because orthogonal complementation $C\mapsto C^\perp$ commutes with $S_m$
and preserves both the hull $H=C\cap C^\perp$ and $\Aut_{S_m}(C)$, the
algorithm works with the working code $W_{\mathrm{code}}:=C$ if
$n\leq m/2$ and $W_{\mathrm{code}}:=C^\perp$ if $n>m/2$ (keeping a
generator of the original $n$-dimensional code $C$ only for the final
canonical RREF). Thus we assume $\dim W_{\mathrm{code}}=k=\min(n,m-n)\leq m/2$
and, when no confusion can arise, write $C$ for $W_{\mathrm{code}}$.

\subsection{Quotient projections with a nontrivial hull}

When $H=0$, the orthogonal projector
$P_C=M^{\mathsf T}(MM^{\mathsf T})^{-1}M$ onto $C$ along $C^\perp$ is
uniquely defined and $S_m$-equivariant~\cite{Pendavingh,BOST}. When
$H\neq 0$, $MM^{\mathsf T}$ is singular, but $C+C^\perp=H^\perp$, so every
vector $x\in H^\perp$ admits a decomposition
\begin{equation}
 x = u + v, \qquad u\in C,\quad v\in C^\perp.
 \label{eq:decompose}
\end{equation}
Two solutions $(u,v)$ and $(u',v')$ differ by $u'-u\in C\cap C^\perp=H$.
Hence the projection onto the quotient space $U=C/H\leq W=H^\perp/H$ along
$U^\perp=C^\perp/H$ is canonical and $S_m$-equivariant.

Let $B_H\in\F_q^{h\times m}$ be any basis matrix of $H$ ($h=\dim H$). Define
the \emph{hull-zero set}
\begin{equation}
 Z := \{j\in[m] : h(j)=0\text{ for all }h\in H\},
\end{equation}
and say that two coordinates $j,\ell\in[m]$ have the same \emph{hull type}
if columns $j$ and $\ell$ of $B_H$ are equal (equivalently, $h(j)=h(\ell)$
for every $h\in H$). This partition of $[m]$ is independent of the choice of
$B_H$, and $Z$ is the unique zero type.

For any solution $u$ of Eq.~\eqref{eq:decompose}:
\begin{itemize}
\item On every $j\in Z$, the coordinate $u(j)$ is independent of the lift
$u\in C$. Writing $\one_Z$ for the indicator vector of $Z$, every vector
supported on $Z$ lies in $H^\perp$, so the coordinatewise Hadamard product
$(u\circ w)(j)=u(j)w(j)$ restricted to $Z$,
$\one_Z\circ u\circ w\in H^\perp$, is well defined on $W=H^\perp/H$.
\item On any pair $\{j,\ell\}$ of coordinates of the same nonzero hull type,
the difference $u(j)-u(\ell)$ is independent of the lift $u\in C$, because
$h(j)-h(\ell)=0$ for all $h\in H$.
\end{itemize}

For illustration, consider the binary code spanned by
$h=(1,1,1,1,0,0,0,0)$ and $w=(1,0,0,1,1,0,0,0)$, whose hull is $\spn\{h\}$
and whose zero set is $Z=\{5,6,7,8\}$. For $x=e_5\in H^\perp$, the two
lifts in Eq.~\eqref{eq:decompose} are $u=w$ and $u=w+h$. On $Z$ both agree;
on the nonzero type $\{1,2,3,4\}$, coordinates $(1,2)$ read either $(1,0)$
or $(0,1)$, so their difference $u(1)-u(2)=1$ is unambiguous.

\subsection{Unified zero-seed Hadamard recursion}

Fix a number of projection steps $T\geq 2$ and denote by $P_U(x)$ any
solution $u\in C$ of Eq.~\eqref{eq:decompose} for $x\in H^\perp$. Write
$M_Z\in\F_q^{Z\times Z}$ for the matrix of $P_U|_Z$ (whose $a$-th column
is $P_U(e_a)|_Z$ for $a\in Z$, so $P_U(\one_Z)|_Z=M_Z\one_Z$). For every
prime power $q\geq 2$, we iterate
\begin{equation}
 x_i := \one_Z\circ u_{i-2}\circ u_{i-1},\qquad u_i := P_U(x_i)
 \qquad (3\leq i\leq T),
 \label{eq:rec-common}
\end{equation}
selecting canonical initializations with zero external seed search as
follows:
\begin{enumerate}
\item \emph{Fields $q\geq 3$ (odd and even):} The primary canonical
initialization ($r=0$, $s_0=\varnothing$) sets
\begin{equation}
 x_1 := \one_Z,\qquad x_2 := \one_Z\circ u_1^{\circ 2}.
 \label{eq:rec0}
\end{equation}
If $s_0=\varnothing$ fails, we compute in $O(m^3)$ the two $|Z|\times |Z|$
matrix products $U_2:=M_Z(M_Z^{\circ 2})$ and $U_3:=M_Z(M_Z\circ U_2)$,
whose $a$-th columns are $u_2^{(a)}|_Z=P_U(\one_Z\circ(u_1^{(a)})^{\circ 2})|_Z$
and $u_3^{(a)}|_Z=P_U(\one_Z\circ u_1^{(a)}\circ u_2^{(a)})|_Z$ starting
from $u_1^{(a)}:=P_U(e_a)$. For each $a\in Z$, form the sorted multiset
\begin{multline}
 H_3(a) := \operatorname{sort}\!\Bigl\{\bigl(u_1^{(a)}(j),u_2^{(a)}(j),u_3^{(a)}(j)\bigr) :\\
 j\in Z\setminus\{a\}\Bigr\},
 \label{eq:H3}
\end{multline}
let $U_{\mathrm{uniq}}:=\{a\in Z:H_3(a)\neq H_3(b)\ \forall b\in Z\setminus\{a\}\}$
sorted lexicographically by $H_3(a)$ as $a_1,a_2,\dots$, put
$c:=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}|\}$, and test the
fallback initializations $s_r=(a_r)$ ($1\leq r\leq c$) with
\begin{equation}
 x_1 := e_{a_r},\qquad x_2 := \one_Z\circ u_1^{\circ 2}.
 \label{eq:rec0-fb}
\end{equation}
\item \emph{Binary field $q=2$:} Over $\F_2$, squaring is the identity
($u_1^{\circ 2}=u_1$) and produces no new vector. Instead, let
$u_1:=P_U(\one_Z)$ and compute the two $|Z|\times |Z|$ binary matrix
products
\[
 U_3 := M_Z\bigl(\operatorname{diag}(u_1|_Z)\,M_Z\bigr),
 \qquad
 U_4 := M_Z\bigl(M_Z\circ U_3\bigr),
\]
whose $a$-th columns are $u_3^{(a)}|_Z=P_U(\one_Z\circ u_1\circ u_2^{(a)})|_Z$
and $u_4^{(a)}|_Z=P_U(\one_Z\circ u_2^{(a)}\circ u_3^{(a)})|_Z$ for
$u_2^{(a)}:=P_U(e_a)$. For each $a\in Z$, form the $16$-entry joint
histogram $H_4(a)\in\mathbb Z_{\geq 0}^{16}$ indexed by $v\in\F_2^4$:
\begin{multline}
 H_4(a)[v] := \Bigl|\bigl\{j\in Z\setminus\{a\} :\\
 \bigl(u_1(j),u_2^{(a)}(j),u_3^{(a)}(j),u_4^{(a)}(j)\bigr)=v\bigr\}\Bigr|.
 \label{eq:H4}
\end{multline}
Let $U_{\mathrm{uniq}}:=\{a\in Z : H_4(a)\neq H_4(b)\ \forall b\in Z\setminus\{a\}\}$
sorted lexicographically by $H_4(a)$ as $a_1,a_2,\dots$, put
$c:=\min\{\lceil\log_2 m\rceil,\,|U_{\mathrm{uniq}}|\}$ (declaring
failure if $c=0$), and for $1\leq r\leq c$ set $s_r=(a_r)$ with
\begin{equation}
 x_1 := \one_Z,\qquad x_2 := e_{a_r}.
 \label{eq:rec1}
\end{equation}
\end{enumerate}
Crucially, because $M_Z$ is basis independent and $S_m$-equivariant,
both $H_3^{\pi C}(\pi a)=H_3^C(a)$ and $H_4^{\pi C}(\pi a)=H_4^C(a)$
hold for all $\pi\in S_m$ and $a\in Z$. Thus
$U_{\mathrm{uniq}}(\pi C)=\pi(U_{\mathrm{uniq}}(C))$, and every candidate
$a_r$ satisfies $a_r(\pi C)=\pi(a_r(C))$ and is fixed pointwise by every
$\pi\in\Aut_{S_m}(C)$---even on non-rigid codes (since any two coordinates
swapped by an automorphism share the same multiset/histogram and are
excluded from $U_{\mathrm{uniq}}$).

For the single-stage branch ($k>\lceil\log_q m\rceil^2$ or $k\geq m/4$),
take
\begin{equation}
 T := \min\!\left\{\lceil\log_2 m\rceil^2,\;
 \left\lfloor \log_q m + \frac{k}{4}\right\rfloor\right\}.
 \label{eq:Tchoice}
\end{equation}
Whenever $k>\lceil\log_q m\rceil^2$ (for fixed $q$) or $k=\omega(\log m)$
(uniformly in $q\geq 2$), Eq.~\eqref{eq:Tchoice} gives $T=\omega(\log m)$
with $T\leq\lceil\log_2 m\rceil^2$ and $2T-k\leq 2\log_q m-k/2\leq -k/3$
for all large $m$, so output dependence is controlled directly by the
elementary bound $16q^{2T-2-K}$ with no Gram-radical contraction.

\subsection{Incident-edge multiset signatures and canonical ordering}

Fix a total order on the encoding of $\F_q$, inducing the lexicographic
order on $\F_q^T$ and on variable-length sorted lists of vectors (comparing
length first, then lexicographically). For a canonical initialization $s_r$
($s_0=\varnothing$ or $s_r=(a_r)$), let $Z_{\mathrm{un}}=Z\setminus s_r$
be the remaining coordinates in $Z$.
\begin{itemize}
\item For each $j\in Z_{\mathrm{un}}$, define its \emph{vertex signature}
directly as
\begin{equation}
 L(j) := \bigl(u_1(j),\dots,u_T(j)\bigr)\in\F_q^T.
 \label{eq:sigZ}
\end{equation}
\item For each nonzero hull type $\tau\subseteq[m]\setminus Z$ and each
unordered pair $\{j,\ell\}\subseteq\tau$ ($j\neq\ell$), define its
\emph{pair signature}
\begin{align}
 s_{\{j,\ell\}} := \min\!\Bigl\{&\bigl(u_i(j)-u_i(\ell)\bigr)_{i=1}^T,\nonumber\\
 &\bigl(u_i(\ell)-u_i(j)\bigr)_{i=1}^T\Bigr\}\in\F_q^T,
 \label{eq:sigpair}
\end{align}
and attach to each $j\in\tau$ the sorted multiset of its incident pair
signatures:
\begin{equation}
 L(j) := \operatorname{sort}\bigl\{s_{\{j,\ell\}}:\ell\in\tau\setminus\{j\}\bigr\}.
 \label{eq:sigL}
\end{equation}
\end{itemize}
Note that every $j\in Z_{\mathrm{un}}$ is intrinsically separated from
every $j'\notin Z$ by membership in $Z$.

\paragraph{Single-stage zero-seed algorithm ($k>\lceil\log_q m\rceil^2$ or
$k\geq m/4$).}
If $T<2$, $|Z|<1$ ($|Z|<2$ for $q=2$), or any nonzero hull type has
size $<3$, declare failure (for $q\geq 3$ and $h\geq 1$, if
$|Z|<\sqrt m/2$ or any nonempty nonzero type has size $<\sqrt m/2$,
dispatch first to Section~\ref{sec:schur}). Otherwise:
\begin{enumerate}
\item Precompute a linear lift $P_U:H^\perp\to C$ by solving
Eq.~\eqref{eq:decompose} on a basis of $H^\perp$. Let the ordered list of
canonical initializations be $s_0=\varnothing$ followed (only on fallback)
by $s_1,\dots,s_c$ via Eq.~\eqref{eq:H3} for $q\geq 3$, or $s_1,\dots,s_c$
via Eq.~\eqref{eq:H4} for $q=2$.
\item Iterate through the canonical initializations $s_r$ in order:
\begin{enumerate}
\item Compute $u_1,\dots,u_T$ via Eq.~\eqref{eq:rec-common} with
Eqs.~\eqref{eq:rec0}, \eqref{eq:rec0-fb}, or~\eqref{eq:rec1}, and form
the vertex signatures $L(j)$ in Eqs.~\eqref{eq:sigZ}--\eqref{eq:sigL}.
\item If all $L(j)$ are pairwise distinct on $Z_{\mathrm{un}}$ and pairwise
distinct on $[m]\setminus Z$, stop at $r_*:=r$ and form the total coordinate
order $o$ placing $s_{r_*}$ first (when nonempty), then $Z_{\mathrm{un}}$
sorted by $L(j)$, then $[m]\setminus Z$ sorted by $L(j)$.
\end{enumerate}
\item If no $s_r$ succeeds, declare failure. Otherwise, compute
$R(C):=\rref(C_o)$ \emph{once} for the original $n$-dimensional code $C$
ordered by $o$, and output $R(C)$, $\widehat{\Aut}(C):=\{\mathrm{id}\}$,
and the canonical labeling $\ell_C(j)$ equal to the position of $j$ in $o$.
\end{enumerate}

\begin{lemma}[Correctness, automatic rigidity, and $O(m^3)$ runtime]
\label{lem:good}
For every prime power $q\geq 2$, the single-stage zero-seed algorithm runs
in worst-case time $O(m^3)$ and is basis independent, its failure event is
$S_m$-invariant, and on survival $R(C)$ is an $S_m$-invariant canonical
RREF representative of $C$, $\Aut_{S_m}(C)=\{\mathrm{id}\}$ holds
automatically, and $\ell_C$ satisfies Eq.~\eqref{eq:canonical}. Moreover, in the base
branch (when not dispatched to Section~\ref{sec:schur}), survival holds
whenever $T\geq 2$, $|Z|\geq 1$ ($|Z|\geq 2$ and
$U_{\mathrm{uniq}}\neq\varnothing$ for $q=2$), every nonzero hull type has
size at least~$3$, and at least one canonical initialization $s_r$
produces pairwise distinct signatures $L(j)$ on $Z_{\mathrm{un}}$ and on
$[m]\setminus Z$.
\end{lemma}

\begin{proof}
Computing $H$, $C^\perp$, and $P_U$ by Gaussian elimination costs $O(m^3)$
field operations; computing $U_2,U_3$ (or $U_3,U_4$ for $q=2$) via two
$|Z|\times |Z|$ matrix multiplications costs $O(m^3)$, forming and sorting
all $|Z|$ multisets $H_3(a)$ (or histograms $H_4(a)$) costs
$O(m^2\log m)$ (and sorting the $|Z|$ lists of length $\leq m$ to find
$U_{\mathrm{uniq}}$ also costs $O(m^2\log m)$). For each candidate $s_r$:
evaluating $u_1,\dots,u_T$ costs $O(Tm^2)$, forming all same-type pair
signatures costs $O(Tm^2)$, and sorting the incident lists $L(j)$ and the
vertices $[m]\setminus Z$ by $L(j)$ costs $O(Tm^2\log m)$. Since
$T\leq\lceil\log_2 m\rceil^2$ and at most $c+1\leq\lceil\log_2 m\rceil+1$
candidates are tested, the entire candidate loop costs
$O(c\,Tm^2\log m)=O(m^2\log^4 m)=o(m^3)$, and the single final RREF costs
$O(m^3)$, giving worst-case time $O(m^3)$ for every $q\geq 2$.

Because $H$, $Z$, $P_U$, $H_3$, $H_4$, and all signatures $L(j)$ depend
only on the subspace $C$, the algorithm is basis independent. Under any
$\pi\in S_m$ (with left action $(\pi x)_{\pi j}=x_j$), each $s_r$ maps to
$\pi(s_r)$, so $L_{\pi C,\pi(s_r)}(\pi j)=L_{C,s_r}(j)$. Hence survival of
each index $r$ is $S_m$-invariant, so failure and the winning index $r_*$
are $S_m$-invariant, and on survival $o_{\pi C}=\pi(o_C)$, proving
$S_m$-invariance of $R(C)$ and Eq.~\eqref{eq:canonical}. Finally, if
$\pi\in\Aut_{S_m}(C)$, then $o_C=o_{\pi C}=\pi(o_C)$ forces $\pi=\mathrm{id}$,
certifying $\Aut_{S_m}(C)=\{\mathrm{id}\}$ automatically.
\end{proof}

\subsection{Two-stage exact canonical basis and directed difference
multisets}\label{sec:twostage-alg}

When $k\leq\lceil\log_q m\rceil^2$---in particular near and below the
rigidity threshold $2\log_q m$, where random codes routinely contain
repeated columns and nontrivial automorphisms---the single-stage recursion
either cannot exceed $k$ independent outputs or lacks room for
$2T\ll K$. We therefore dispatch to a \emph{two-stage} zero-seed algorithm
whenever $k\leq\lceil\log_q m\rceil^2$ and $k<m/4$ (and $|Z|\geq\sqrt m/2$
with all nonempty nonzero types of size $\geq\sqrt m/2$ when $q\geq 3$ and
$h\geq 1$, routing to Section~\ref{sec:schur} otherwise; for every fixed
$q$ and large $m$, $k\leq\lceil\log_q m\rceil^2$ automatically implies
$k<m/4$).

\paragraph{Two-stage zero-seed exact canonical-form algorithm (for
$k\leq\lceil\log_q m\rceil^2$).}
Set $K:=k-h$ and
\begin{equation}
 s := \min\bigl\{\max(4,K-2),\,\max(5,\lceil\log_2(4K\log_2(K+2))\rceil)\bigr\}
 \label{eq:s-choice}
\end{equation}
(so $s\geq 4$ and $s+\sum_{d=3}^s\binom sd>K$ for every $K\geq 4$, while
$s=\lceil\log_2(4K\log_2(K+2))\rceil=O(\log\log m)$ for all $K\geq 11$).
If $K<4$, $|Z|<1$ ($|Z|<2$ for $q=2$), or any nonzero hull type has size
$<2$, declare failure. Otherwise, precompute $P_U$ and iterate through the
canonical initializations $s_r$ in order ($s_0=\varnothing$ followed on
fallback by $s_1,\dots,s_c$ via Eq.~\eqref{eq:H3} for $q\geq 3$;
$s_1,\dots,s_c$ via Eq.~\eqref{eq:H4} for $q=2$):
\begin{enumerate}
\item \emph{Stage~1 (short recursion):} Compute $u_1,\dots,u_s\in W$ via
Eq.~\eqref{eq:rec-common} with Eqs.~\eqref{eq:rec0},~\eqref{eq:rec0-fb},
or~\eqref{eq:rec1}.
\item \emph{Stage~2 (square-free subset spanning):} Form the ordered list
of candidates starting with $u_1,\dots,u_s$, followed by the
$L_0=\sum_{d=3}^s\binom sd=2^s-1-s-\binom s2$ projected square-free subset
products
\begin{equation}
 P_U\!\Bigl(\one_Z\circ\prod_{i\in I}u_i\Bigr)
 \qquad \bigl(I\subseteq\{1,\dots,s\},\ |I|\geq 3\bigr)
 \label{eq:cubic-burst}
\end{equation}
ordered by increasing $|I|$ and lexicographically within each size.
Greedily extract the first $K$ candidates that are linearly independent
modulo $H$, obtaining a canonical ordered basis $(b_1,\dots,b_K)$ of
$U=W_{\mathrm{code}}/H$. If fewer than $K$ linearly independent vectors are
found, discard $s_r$ and continue to the next candidate.
\item \emph{Stage~3 (exact signatures, directed multisets, and
column-equality verification):}
\begin{itemize}
\item For each coordinate $j\in Z_{\mathrm{un}}$, set
$M(j):=(b_1(j),\dots,b_K(j))\in\F_q^K$.
\item For each nonzero hull type $\tau\subseteq[m]\setminus Z$ and each
$j\in\tau$, define the \emph{directed} difference multiset
\begin{equation}
 M(j) := \operatorname{sort}\!\bigl\{\bigl(b_i(j)-b_i(\ell)\bigr)_{i=1}^K
 : \ell\in\tau\setminus\{j\}\bigr\}.
 \label{eq:dir-multiset}
\end{equation}
\end{itemize}
Partition $Z_{\mathrm{un}}$ and $[m]\setminus Z$ into signature classes
(equivalence classes of equal $M(j)$). Explicitly verify that for every
class $E$ of size $>1$, all coordinates in $E$ carry identical columns in
$W_{\mathrm{code}}$ (i.e., $e_{j_1}-e_{j_2}\in W_{\mathrm{code}}^\perp$
for all $j_1,j_2\in E$). If any class fails this check, discard $s_r$ and
continue to the next candidate.
\item Otherwise, stop at $r_*:=r$ and form a coordinate order $o$ by
placing $s_{r_*}$ first (when nonempty), then the classes of
$Z_{\mathrm{un}}$ sorted by $M(\cdot)$, then the classes of
$[m]\setminus Z$ sorted by $M(\cdot)$ (with arbitrary internal order
within each class).
\end{enumerate}
If no candidate survives, declare failure. Otherwise, compute
$R(C):=\rref(C_o)$ \emph{once} for the original $n$-dimensional code $C$,
and output $R(C)$ together with the subgroup
\begin{equation}
 \widehat{\Aut}(C) := \prod_E\operatorname{Sym}(E),
 \label{eq:exact-aut}
\end{equation}
where $E$ ranges over the signature classes of $s_{r_*}$ (with $s_{r_*}$
in its own singleton class when nonempty). Finally, output a canonical
bijection $\ell_C$ from $o$ whenever $\widehat{\Aut}(C)=\{\mathrm{id}\}$.

\begin{lemma}[Exact canonical forms, exact automorphisms, and $O(m^3)$ runtime]
\label{lem:twostage-good}
For every prime power $q\geq 2$ and $k\leq\lceil\log_q m\rceil^2$, the
two-stage zero-seed algorithm runs in worst-case time $O(m^3)$. Its output
and failure event are basis independent, failure is $S_m$-invariant, and
on survival:
\begin{enumerate}
\item $R(C)$ is an $S_m$-invariant canonical RREF representative of $C$
(so $C\sim_{S_m}C'\iff R(C)=R(C')$ on the success domain), independent of
internal ordering within signature classes.
\item $\widehat{\Aut}(C)=\Aut_{S_m}(C)$ holds identically on every
surviving input.
\item Whenever $\Aut_{S_m}(C)=\{\mathrm{id}\}$, the algorithm also outputs
a valid canonical labeling $\ell_C$ satisfying Eq.~\eqref{eq:canonical}.
\end{enumerate}
\end{lemma}

\begin{proof}
When $k\leq\lceil\log_q m\rceil^2$, the choice~\eqref{eq:s-choice}
gives $s=O(\log\log m)$ and $L_0<2^s$, with
$2^s\leq\max(32,8K\log_2(K+2))$, hence
$L_0=O(\log^2 m\log\log m)$. Precomputing
$P_U$, computing $U_2,U_3$ (or $U_3,U_4$), and forming and sorting $H_3$
(or $H_4$) cost $O(m^3)$. For each candidate $s_r$: projecting $L_0$
subset products via $P_U$ costs $O(L_0 m^2)=O(m^2\log^2 m\log\log m)$;
greedy basis extraction modulo $H$ maintains an incremental echelon basis
of dimension $\leq k$, costing $O(L_0 km)$ (which is $o(m^2)$) in
total; forming and sorting the directed multisets $M(j)$ and sorting the
vertices $[m]\setminus Z$ by $M(j)$ costs
$O(Km^2\log m)=O(m^2\log^3 m)$; and verifying column equality costs
$O(km)$. Across at most $c+1\leq\lceil\log_2 m\rceil+1$ candidates,
Stages~1--3 total $O(c\,m^2\log^3 m)=O(m^2\log^4 m)=o(m^3)$, and the
single final RREF costs $O(m^3)$, giving worst-case time $O(m^3)$.

For the surviving initialization $s_{r_*}$, Stage~3 guarantees that all
coordinates in each class $E$ carry identical columns in $W_{\mathrm{code}}$.
Permuting coordinates inside $E$ therefore fixes $W_{\mathrm{code}}$
pointwise, hence fixes $W_{\mathrm{code}}^\perp$ and $C$ as a subspace,
leaving $R(C)=\rref(C_o)$ completely independent of internal class order.
By $S_m$-equivariance of $H$, $Z$, $P_U$, $H_3$, $H_4$, and Stages~1--3,
the winning index $r_*$ is $S_m$-invariant, $s_{r_*}(\pi C)=\pi(s_{r_*}(C))$,
and $\pi$ carries each signature class of $s_{r_*}(C)$ onto the matching
signature class of $s_{r_*}(\pi C)$, proving~(1).

For~(2), every $\pi\in\widehat{\Aut}(C)=\prod_E\operatorname{Sym}(E)$ fixes
$W_{\mathrm{code}}$ pointwise by Stage~3 verification and hence fixes $C$,
giving $\widehat{\Aut}(C)\subseteq\Aut_{S_m}(C)$. Conversely, for any
$\pi\in\Aut_{S_m}(C)$, $S_m$-equivariance forces
$\pi(s_{r_*})=s_{r_*}(\pi C)=s_{r_*}$ and forces $\pi$ to fix every
signature class $E$ of $s_{r_*}$ setwise, so
$\pi\in\prod_E\operatorname{Sym}(E)=\widehat{\Aut}(C)$. Part~(3) follows
immediately since $\widehat{\Aut}(C)=\{\mathrm{id}\}$ implies every
signature class is a singleton. (Whenever $q\geq 3$ and $h\geq 1$ triggers
the rare Schur-power dispatch to Section~\ref{sec:schur}, that branch
likewise runs in worst-case time $O(m^3)$ with $S_m$-invariant failure and
certifies $\widehat{\Aut}(C)=\Aut_{S_m}(C)=\{\mathrm{id}\}$ on survival.)
\end{proof}

\section{Probabilistic analysis and sharp rigidity}\label{sec:count}

We now prove parts~2 and~3 of Theorem~\ref{thm:perm}, together with the
base-algorithm analysis for part~1 (uniform-in-$q$ negligible failure is
completed in Section~\ref{sec:schur}). The analysis is modular:
Lemma~\ref{lem:hull} controls hull dimension and type sizes;
Lemma~\ref{lem:count} and Section~\ref{sec:persist} bound Stage-1
transcript counts and dependence; Lemmas~\ref{lem:multiset}--\ref{lem:hist-seed}
bound single-stage signature collisions and $H_4$/$H_3$ seed uniqueness;
Lemmas~\ref{lem:cubic-span} and~\ref{lem:greedy-sep} handle Stage-2
square-free spanning and Stage-3 directed separation; and
Lemma~\ref{lem:poisson-rigid} proves universal birthday rigidity. We work
first in the uniform subspace model---replacing $C$ with $W_{\mathrm{code}}$
so that $\dim C=k=\min(n,m-n)\leq m/2$---and transfer to the systematic
model at the end of the section.

\subsection{Hull dimension and coordinate types}\label{sec:hull}

Write $\gb{a}{b}=\prod_{i=0}^{b-1}\frac{q^a-q^i}{q^b-q^i}$ for the Gaussian
binomial coefficient. Since $\prod_{i\geq 1}(1-2^{-i})>1/4$,
\begin{equation}
 q^{b(a-b)}\leq \gb{a}{b}\leq 4q^{b(a-b)}.
 \label{eq:binom}
\end{equation}
For any fixed totally isotropic $h$-dimensional subspace $H\subseteq
H^\perp$ with $h\leq k$, let $E_H=\{H\subseteq C\subseteq H^\perp\}$.
Conditioned on $E_H$, the quotient $U=C/H$ is uniform among all
$K$-dimensional subspaces of the nondegenerate symmetric bilinear space
$W=H^\perp/H$, where $M=m-2h$ and $K=k-h$. Counting subspaces of $W$ gives
\begin{equation}
 \pr(E_H)=\frac{\gb{m-2h}{k-h}}{\gb{m}{k}}\leq 4q^{-h(m-h)}.
 \label{eq:extension}
\end{equation}
By~\eqref{eq:binom}, summing~\eqref{eq:extension} over all $h$-subspaces
$H$ of $\F_q^m$ contributes at most $16$ for each fixed $h$.

\begin{lemma}[Hull dimension and type sizes]\label{lem:hull}
For any integer $1\leq\ell\leq k$:
\begin{enumerate}
\item In characteristic~$2$,
\begin{align}
 \pr(\dim H\geq\ell)
 &\leq \sum_{\substack{\dim H_0=\ell\\H_0\subseteq H_0^\perp}}\pr(E_{H_0})
 \leq 16 q^{-\ell(\ell+1)/2}\nonumber\\
 &\quad + 16 q^{-(m-1)-(\ell-1)(\ell-2)/2}.
 \label{eq:hullchar2}
\end{align}
In odd characteristic,
\begin{align}
 \pr(\dim H\geq\ell)
 &\leq \sum_{\substack{\dim H_0=\ell\\H_0\subseteq H_0^\perp}}\pr(E_{H_0})\nonumber\\
 &\leq 16\cdot 2^\ell q^{-\ell(\ell+1)/2}
 \leq 16 q^{-\ell(\ell-1)/2},
 \label{eq:hullodd}
\end{align}
where the first bound also yields $32/q$ at $\ell=1$.
\item For any threshold $h_{\max}\leq\frac12\log_q m$, the actual hull $H$
satisfies
\begin{equation}
 \dim H\leq h_{\max},\qquad
 \min_{t\in\F_q^h}\#\{j\in[m]:\tau(j)=t\}\geq\frac{m}{2q^h}
 \label{eq:types}
\end{equation}
(where $\tau(j)\in\F_q^h$ is column $j$ of a basis matrix of $H$) except
with probability at most
$\pr(\dim H\geq h_{\max}+1)+16\sum_{h=1}^{h_{\max}}q^h\exp\!\bigl(-m/(8q^h)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
A code with $\dim H\geq\ell$ satisfies $E_{H_0}$ for some totally isotropic
$\ell$-space $H_0$. We bound the number of ordered bases
$(v_1,\dots,v_\ell)$ of such $H_0$.

In odd characteristic, given linearly independent orthogonal isotropic
vectors $v_1,\dots,v_i$, the vector $v_{i+1}$ must lie in
$V_i^\perp=\spn(v_1,\dots,v_i)^\perp$ (dimension $m-i$) and satisfy
$\langle v_{i+1},v_{i+1}\rangle=0$. Because $V_i^\perp/V_i$ is a
nondegenerate symmetric space of dimension $m-2i\geq 1$, choosing an
orthogonal basis and fixing all coordinates except one leaves a quadratic
equation $cz^2=b$ ($c\neq 0$) with at most~$2$ solutions; thus there are at
most $2q^{m-i-1}$ choices for $v_{i+1}$. Multiplying over
$i=0,\dots,\ell-1$, dividing by $|\GL_\ell(\F_q)|\geq q^{\ell^2}/4$, and
multiplying by~\eqref{eq:extension} yields
$16\cdot 2^\ell q^{-\ell(\ell+1)/2}$. For $q\geq 3$ (and indeed all
$q\geq 2$), $2^\ell q^{-\ell}\leq 1$ gives $16q^{-\ell(\ell-1)/2}$.

In characteristic~$2$, $\langle v,v\rangle=\langle\one,v\rangle^2$, so
every isotropic vector lies in $\one^\perp$. If $\one\notin H_0$, then
$\one\notin V_i=(V_i^\perp)^\perp$ at every step $i=0,\dots,\ell-1$, so
$\langle\one,v_{i+1}\rangle=0$ imposes an independent linear constraint on
$V_i^\perp$, leaving at most $q^{m-i-1}$ choices for $v_{i+1}$ and yielding
the first term $16q^{-\ell(\ell+1)/2}$. If $\one\in H_0$ (possible only for
even $m$), fix $v_1=\one$; the quotient $H_0/\spn(\one)$ is a totally
isotropic $(\ell-1)$-space in the symplectic space
$\one^\perp/\spn(\one)$ of dimension $m-2$. There are at most
$4q^{(\ell-1)(m-2-(\ell-1))-(\ell-1)(\ell-2)/2}$ such subspaces, and
multiplying by~\eqref{eq:extension} yields the second term
in~\eqref{eq:hullchar2}.

For part~2, fix $1\leq h\leq h_{\max}$ and consider a uniform unrestricted
$h\times m$ array over $\F_q$. Each column type $t\in\F_q^h$ occurs with
mean $\mu=m/q^h\geq\sqrt m$. By the multiplicative Chernoff bound and a
union bound over $t\in\F_q^h$, the probability that some type has fewer
than $\mu/2$ occurrences is at most $q^h e^{-\mu/8}$. Every bad $h$-space
contributes $|\GL_h(\F_q)|\geq q^{h^2}/4$ bad arrays; multiplying the
resulting count of bad $h$-spaces by~\eqref{eq:extension} gives at most
$16q^h e^{-m/(8q^h)}$ for each $h$. Summing over $1\leq h\leq h_{\max}$
completes the proof.
\end{proof}

Two specializations of Lemma~\ref{lem:hull} drive our two regimes:
\begin{itemize}
\item For $k=\omega(\log m)$: setting $h_{\max}=\lfloor\frac12\log_q m\rfloor$
gives $q^h\leq\sqrt m$, every type size (and $|Z|$) at least $\sqrt m/2$,
minimum hull weight $d_{\min}(H)\geq\sqrt m/2$, and failure probability
$O(m^{-1/4})$ uniformly in $q$ (and negligible in $m$ for fixed $q$).
\item For fixed $q$ and $(1+\delta)\log_q m\leq k\leq\lceil\log_q m\rceil^2$:
setting $h_{\max}=\lfloor(\log_q m)^{2/3}\rfloor$ gives
$\pr(\dim H>h_{\max})\leq 16q^{-h_{\max}^2/2}+q^{-\Omega(m)}=m^{-\omega(1)}$,
$h=o(\log_q m)$ so that $K=k-h=k-o(\log_q m)$, and every type size at
least $m/(2q^{h_{\max}})=m^{1-o(1)}$.
\end{itemize}

\subsection{Counting compatible projection transcripts}\label{sec:transcripts}

Fix a totally isotropic $h$-space $H$ satisfying~\eqref{eq:types} and
condition on $E_H$. Recall $W=H^\perp/H$, $M=m-2h$, $K=k-h$, and $U=C/H$ is
uniform among $K$-spaces of $W$. The exact-hull event is $U\cap U^\perp=0$,
on which $u_i$ in $W$ is the unique orthogonal projection of $x_i$ onto $U$.
Throughout, we bound the \emph{joint} probability of a bad event and
$U\cap U^\perp=0$ conditional only on $E_H$; we may therefore upper bound
probabilities by counting \emph{all} $K$-spaces $U\leq W$ (including
degenerate ones) satisfying necessary constraints.

Fix a single recursion run of length $T$ (with a fixed deterministic
initialization $s_H$ in $Z$, depending only on $H$: empty for $q\geq 3$,
or $s_H=(a_H)$ for any $q\geq 2$). A \emph{transcript} after $s$ queries
consists of the outputs $(u_1,\dots,u_s)\in W^s$ in processing order; these
uniquely determine the inputs $(x_1,\dots,x_s)$ because restriction to $Z$
is well defined on $W$.

Let $S_0\subset W$ be a fixed \emph{reserved set} consisting of:
\begin{enumerate}
\item all seed unit vectors $e_a$ (including those not yet queried),
\item in characteristic~$2$, the vector $\one\in H^\perp$, \emph{except} in
the degenerate subcase where the recursion sets $x_1=\one_Z$ and
$\one_Z\equiv\one\pmod H$ (which occurs under~\eqref{eq:types} when $h=0$,
or $q=2$ and $h=1$),
\item optionally, a linearly independent set $\{d_1,\dots,d_p\}\subset
H^\perp$ of $p=O(1)$ test vectors, each of Hamming weight at most~$4$ and
supported away from the seeds.
\end{enumerate}
Call a prefix $(u_1,\dots,u_s)$ \emph{independent} if the list formed by
$S_0$ together with each non-seed input $x_i$ and each output $u_i$
($1\leq i\leq s$) is linearly independent in $W$. For large $m$, $S_0$
itself is linearly independent in $W$: any nontrivial combination of
$\{e_a,d_1,\dots,d_p\}$ has weight at most $4p+4<\sqrt m/2\leq d_{\min}(H)$
and cannot lie in $H$; when $\one$ is reserved, evaluating at a coordinate
of $Z$ outside the seeds and $\bigcup_t\supp(d_t)$ eliminates $\one$ (and
in the $x_1=\one_Z$ case with $\one_Z\not\equiv\one\pmod H$, evaluating on
$Z$ and on nonzero hull types eliminates $\one_Z$ and $\one$, since every
nonzero hull word vanishes on at least one nonzero type when $q=2,h\geq 2$
and takes at least $q-1\geq 3$ nonzero values on $[m]\setminus Z$ when
even $q\geq 4,h\geq 1$).

For any transcript $(u_1,\dots,u_s)$, set
\begin{equation}
 A_s:=\spn\{u_i:i\leq s\},\qquad B_s:=\spn\{x_i-u_i:i\leq s\}.
 \label{eq:AB}
\end{equation}
For an independent transcript, $A_s$ and $B_s$ are disjoint $s$-spaces
(since $(x_i,u_i)\mapsto(u_i,x_i-u_i)$ is invertible). Compatibility with a
$K$-space $U$ requires $A_s\subseteq U\subseteq B_s^\perp$, hence
$A_s\perp B_s$. Counting intermediate subspaces of $B_s^\perp/A_s$ using
Eq.~\eqref{eq:binom} bounds the conditional probability of any fixed
independent transcript by
\begin{equation}
 \frac{\gb{M-2s}{K-s}}{\gb{M}{K}} \leq 4q^{-s(M-s)}.
 \label{eq:fixed}
\end{equation}
This holds even though the queries are adaptive, because fixing the
outputs $(u_1,\dots,u_s)$ fixes the entire sequence of inputs
$(x_1,\dots,x_s)$.

Next we count compatible independent transcripts. After $j$ queries, given
the next input $x$ outside $A_j+B_j+\spn(S_0\setminus\{x\})$, a compatible
output $u\in W$ must satisfy
\begin{align}
 u\perp B_j,\qquad & x-u\perp A_j,\nonumber\\
 \langle u,u\rangle &= \langle u,x\rangle,
 \label{eq:equations}
\end{align}
together with any $\nu\in\{0,p\}$ imposed linear test equations
$\langle d_t,u\rangle=0$ ($t=1,\dots,\nu$).

\begin{lemma}[Transcript count]\label{lem:count}
Let $s=O(\log^2 m)$ and suppose $m$ is sufficiently large. The number of
compatible independent transcripts $(u_1,\dots,u_s)$ satisfying
$\langle d_t,u_i\rangle=0$ for all $1\leq t\leq\nu$ and $1\leq i\leq s$
(with $\nu\in\{0,p\}$, $p=O(1)$) is at most
\begin{equation}
 2q^{s(M-s)-\nu s},
 \label{eq:number}
\end{equation}
in every characteristic (including the characteristic-$2$ degenerate case
$x_1=\one_Z\equiv\one\pmod H$).
\end{lemma}

\begin{proof}
At step $j$ ($0\leq j<s$), the linear conditions $u\perp B_j$,
$x-u\perp A_j$, and $\langle d_t,u\rangle=0$ ($t\leq\nu$) impose
$2j+\nu$ independent affine equations on $u$, defining an affine
subspace $\mathcal A\subset W$ of size $q^{M-2j-\nu}$ with direction
$L=(A_j+B_j+\spn\{d_t:t\leq\nu\})^\perp$.

\emph{Characteristic~$2$, nondegenerate case ($\one\in S_0$):} By list
independence, the linear functionals $\langle\one,u\rangle$ and
$\langle x,u\rangle$ are independent of each other and of $L^\perp$, so
they are jointly uniform on $\mathcal A$. The equation
$\langle u,x\rangle=\langle u,u\rangle=\langle\one,u\rangle^2$ therefore
holds on exactly a $1/q$ fraction of $\mathcal A$, leaving
$q^{M-2j-\nu-1}$ choices for $u$.

\emph{Characteristic~$2$, degenerate case ($x_1=\one_Z\equiv\one\pmod H$):}
At $j=0$, $x_1=\one\notin\spn\{d_1,\dots,d_\nu\}$ in $W$ (as any
combination of test vectors has weight at most $4p<|Z|$), so
$z=\langle\one,u\rangle$ is uniform on $\mathcal A$; the equation
$\langle u,u\rangle=\langle u,\one\rangle$ reads $z^2=z$, which has $2$
solutions ($z\in\{0,1\}$), giving $2q^{M-\nu-1}$ choices (even for
$q=2$, where $2/q=1$). At every subsequent step $j\geq 1$,
$\one=x_1=u_1+(x_1-u_1)\in A_j+B_j$, so the linear equations $u\perp B_j$
and $x-u\perp A_j$ already fix
$\langle\one,u\rangle=\langle u_1,u\rangle=\langle u_1,x\rangle$. Hence
$\langle u,x\rangle=\langle\one,u\rangle^2=\langle u_1,x\rangle^2$ is a
single nonconstant linear equation on $\mathcal A$ (as $x\notin L^\perp$),
cutting the count by exactly $1/q$. Multiplying over $j=0,\dots,s-1$ gives
at most $2q^{s(M-s)-\nu s}$ with no further factor.

\emph{Odd characteristic:} The restricted symmetric form on $L$ has rank
$R\geq M-2(2j+\nu)$ because $\dim(L\cap L^\perp)\leq\dim L^\perp=2j+\nu$.
Put $Q(u)=\langle u,u\rangle-\langle u,x\rangle$. For any nontrivial
additive character $\chi$ of $\F_q$, Weyl differencing gives
\begin{equation}
 \bigl|\E_{u\in\mathcal A}\chi(Q(u))\bigr|^2
 =\E_{w\in L}\E_{u\in\mathcal A}\chi\bigl(Q(u+w)-Q(u)\bigr)
 \leq q^{-R},
 \label{eq:weyl}
\end{equation}
since $Q(u+w)-Q(u)=2\langle u,w\rangle+\langle w,w\rangle-\langle w,x\rangle$
has a nonconstant linear term in $u$ unless $w\in\rad(L)$, which has
fraction $q^{-R}$ in $L$. Averaging over all $q$ characters bounds the
fraction of solutions in $\mathcal A$ by
$q^{-1}\bigl(1+(q-1)q^{-R/2}\bigr)$. Since $s=O(\log^2 m)$ and $p=O(1)$,
$R=m-O(\log^2 m)$, so $\prod_{j=0}^{s-1}(1+(q-1)q^{-R/2})\leq 2$ for large
$m$, uniformly in $q$. Multiplying $q^{M-2j-\nu-1}$ over
$j=0,\dots,s-1$ gives $q^{s(M-s)-\nu s}$ and proves~\eqref{eq:number}.
\end{proof}

\subsection{Persistence of independence and output dependence}
\label{sec:persist}

Consider the first failure of list independence along a run. It can occur
either when appending a new product input $x_{s+1}$ or when appending a
new output $u_{s+1}$.

\paragraph{Input dependence.}
Suppose the prefix $(u_1,\dots,u_s)$ is independent and the next product
input $x_{s+1}$ lies in the span of the current list (of size at most
$2s+c_S$, where $c_S=|S_0|=p+O(1)$). Fixing the coefficient of $x_{s+1}$ to
$1$, there are at most $q^{2s+c_S}$ candidate linear relations. To count
transcripts satisfying one fixed relation, temporarily sample
$u_1,\dots,u_s$ independently and uniformly from $W$. Because zero
extension maps $\F_q^Z$ into $H^\perp$ and all hull words vanish on $Z$,
coordinate restriction $W\to\F_q^Z$ is surjective; hence the $s$ restricted
output vectors in $\F_q^Z$ are independent and uniform.

Restrict the relation to any coordinate $j\in Z$ outside the seeds and
$\bigcup_{t\leq p}\supp(d_t)$ (at least $|Z|-c_1$ coordinates, where
$c_1=4p+4$).
\begin{itemize}
\item If $s=1$ and $x_2=\one_Z\circ u_1^{\circ 2}$ (used only for
$q\geq 3$), the relation at coordinate $j$ is a monic quadratic
$y^2+\alpha y+\beta=0$ in $y=u_1(j)$, which has at most $2$ roots in
$\F_q$; its solution fraction satisfies $2/q\leq q^{-1/3}$ for every
$q\geq 3$.
\item If $s\geq 2$ and $x_{s+1}=\one_Z\circ u_{s-1}\circ u_s$,
the newest output $y=u_s(j)$
appears only linearly in $u_s(j)$ and in the newest product
$u_{s-1}(j)u_s(j)$ (with coefficient~$1$). Conditioning on all earlier
variables leaves $(x+\gamma)y=P(x)$ in $(x,y)=(u_{s-1}(j),u_s(j))$. Each
$x\neq -\gamma$ determines a unique $y$, leaving at most
$(q-1)+q=2q-1$ solutions out of $q^2$, with fraction
$(2q-1)/q^2\leq q^{-1/3}$ for every $q\geq 2$.
\end{itemize}
Multiplying the $q^{Ms}$ unrestricted transcripts by $q^{2s+c_S}$ relations
and $q^{-(|Z|-c_1)/3}$, and applying~\eqref{eq:fixed} to every transcript
with an independent prefix, bounds the probability of a first dependence at
input $x_{s+1}$ by
\begin{equation}
 4q^{s^2+2s+c_S-(|Z|-c_1)/3}.
 \label{eq:badx}
\end{equation}
Since $s\leq 2\lceil\log_2 m\rceil^2$ and $|Z|\geq\sqrt m/2$, Eq.~\eqref{eq:badx}
is $q^{-\Omega(\sqrt m)}$ uniformly in $q$ (and easily absorbs any
$m^{O(1)}$ union bound over seeds and test vectors).

\paragraph{Output dependence.}
Suppose now that $(u_1,\dots,u_s)$ is independent, the next input
$x=x_{s+1}$ is independent of the current list, and the output $u=u_{s+1}$
is dependent on the list (including $x$). Let $a=\dim(A_s+\spn\{u\})$ and
$b=\dim(B_s+\spn\{x-u\})$. Because $x=u+(x-u)\notin A_s+B_s$, we have
$(a,b)\in\{(s+1,s+1),(s+1,s),(s,s+1)\}$. For any fixed compatible $(u_1,\dots,u_s,u)$,
counting subspaces $U$ with $A_{s+1}\subseteq U\subseteq B_{s+1}^\perp$
gives
\begin{equation}
 \frac{\gb{M-a-b}{K-a}}{\gb{M}{K}}
 \leq 4q^{-a(M-K)-bK+ab}.
 \label{eq:abbound}
\end{equation}
We split into three subcases relative to the exponent $-s(M-s)$ of
Eq.~\eqref{eq:fixed}:
\begin{itemize}
\item \emph{Subcase~A ($a=s+1,b=s+1$):} The exponent drops by $M-2s-1$.
There are at most $q^{2s+c_S+1}$ choices for $u$ in the span of the list;
multiplying by Lemma~\ref{lem:count} (with $\nu=0$) gives at most
$8q^{4s+c_S+2-M}=q^{-\Omega(m)}$.
\item \emph{Subcase~B ($a=s+1,b=s$, i.e.\ $x-u\in B_s$):} The exponent drops
by $M-K-s\geq M/2-s$. There are at most $q^s$ choices for $u\in x+B_s$,
giving at most $8q^{2s-(M-K)}=q^{-\Omega(m)}$.
\item \emph{Subcase~C ($a=s,b=s+1$, i.e.\ $u\in A_s$):} The exponent drops
by $K-s$. Crucially, the event $\{u\in A_s\}$ \emph{does not depend on any
reserved test vectors $d_1,\dots,d_p$}, so it requires no union bound over
test vectors. Since $|A_s|=q^s$, multiplying by Lemma~\ref{lem:count}
($\nu=0$) and Eq.~\eqref{eq:abbound} bounds Subcase~C at step $s$ by
$2q^{s(M-s)}\cdot q^s\cdot 4q^{-s(M-s)-(K-s)}=8q^{2s-K}$. Summing over
$0\leq s<T$ (using $\sum_{s=0}^{T-1}q^{2s}\leq 2q^{2T-2}$ for all
$q\geq 2$) yields total Subcase~C probability at most
\begin{equation}
 16\,q^{2T-2-K}.
 \label{eq:subcaseC}
\end{equation}
\end{itemize}
Because our two-stage algorithm runs Stage~1 for only $s=O(\log\log m)$
steps up to $k\leq\lceil\log_q m\rceil^2$, and our single-stage algorithm
takes $T\leq\log_q m+k/4$ above, we have $2s\ll K$ in every regime;
Eq.~\eqref{eq:subcaseC} therefore controls output dependence directly
across every characteristic with no Gram-radical analysis.

\subsection{Incident-edge multiset separation and histogram seed selection}
\label{sec:multiset}

We now bound signature collisions in the single-stage regime and establish
canonical histogram seed selection for both $q=2$ and $q_0\geq 3$.

\begin{lemma}[Incident-edge multiset separation]\label{lem:multiset}
Condition on $E_H$ with $H$ satisfying~\eqref{eq:types} and
$h\leq\frac12\log_q m$, let $T=O(\log^2 m)$, and fix a deterministic seed
choice $s_H$ in $Z$. For any fixed integer $p\geq 1$ and sufficiently large
$m$, on the event that the single run $(u_1,\dots,u_T)$ is independent
(with respect to every reserved test set of size at most $p$) and
$U\cap U^\perp=0$, the probability that two distinct coordinates in
$Z_{\mathrm{un}}$ or two distinct coordinates in $[m]\setminus Z$ share the
same signature $L(j)$ is at most
\begin{equation}
 8m^2 q^{-T} + 8\cdot 2^p m^{p+2} q^{-pT} + 4\cdot 4^p m^{2p+2} q^{-pT}.
 \label{eq:multiset}
\end{equation}
\end{lemma}

\begin{proof}
We bound the three possible collisions on independent transcripts:

\emph{1. Same signature inside $Z_{\mathrm{un}}$:} If $j_1\neq j_2$ in
$Z_{\mathrm{un}}$ satisfy $L(j_1)=L(j_2)$, then $u_i(j_1)-u_i(j_2)=0$ for
all $i=1,\dots,T$, so every $u_i$ is orthogonal to the nonzero vector
$d=e_{j_1}-e_{j_2}\in H^\perp$. Reserving $\{d\}$ ($\nu=1$),
Eq.~\eqref{eq:fixed} and Lemma~\ref{lem:count} bound this by $8q^{-T}$ per
pair (at most $\binom m2$ pairs), giving at most $4m^2 q^{-T}$.

\emph{2. Different nonzero hull types:} Suppose $j_1\in\tau_1$ and
$j_2\in\tau_2$ ($\tau_1\neq\tau_2$, both nonzero) satisfy $L(j_1)=L(j_2)$.
Then $|\tau_1|=|\tau_2|\geq\sqrt m/2>p+1$. Fix the first $p$ distinct
vertices $\ell_1,\dots,\ell_p\in\tau_1\setminus\{j_1\}$ deterministically
given $(j_1,j_2)$ (costing no union bound). Equality of the multisets
$L(j_1)$ and $L(j_2)$ implies the existence of $p$ distinct vertices
$b_1,\dots,b_p\in\tau_2\setminus\{j_2\}$ and signs
$\sigma_1,\dots,\sigma_p\in\{\pm 1\}$ such that every $u_i$
($1\leq i\leq T$) is orthogonal to
\[
 d_t := (e_{j_1}-e_{\ell_t})-\sigma_t(e_{j_2}-e_{b_t})\in H^\perp
 \qquad(t=1,\dots,p).
\]
Because $\ell_1,\dots,\ell_p\in\tau_1$ are distinct and disjoint from
$\{j_1\}\cup\tau_2$, coordinate $\ell_t$ appears only in $d_t$; hence
$d_1,\dots,d_p$ are linearly independent in $\F_q^m$ (and in $W$, as any
combination has weight $\leq 4p<d_{\min}(H)$). Reserving $\{d_1,\dots,d_p\}$
($\nu=p$) gives probability at most $8q^{-pT}$ per choice of
$(j_1,j_2,b_1,\dots,b_p,\sigma_1,\dots,\sigma_p)$. Summing over at most
$m^2\cdot m^p\cdot 2^p$ choices gives $8\cdot 2^p m^{p+2}q^{-pT}$.

\emph{3. Same nonzero hull type:} Suppose $j_1<j_2$ in $\tau$ satisfy
$L(j_1)=L(j_2)$. Removing one copy of the shared edge $s_{\{j_1,j_2\}}$
from both multisets leaves a bijection
$\phi:\tau\setminus\{j_1,j_2\}\to\tau\setminus\{j_1,j_2\}$ and signs
$\sigma_\ell\in\{\pm 1\}$ such that
$u_i(j_1)-u_i(\ell)=\sigma_\ell\bigl(u_i(j_2)-u_i(\phi(\ell))\bigr)$ for
all $\ell\in\tau\setminus\{j_1,j_2\}$ and $1\leq i\leq T$.
\begin{itemize}
\item \emph{Subcase~3a:} If some $\ell$ satisfies $\phi(\ell)=\ell$ and
$\sigma_\ell=+1$ (the only sign in characteristic~$2$), then $u_i(\ell)$
cancels and $u_i(j_1)-u_i(j_2)=0$ for all $i$. Thus $d=e_{j_1}-e_{j_2}\in
H^\perp$ is orthogonal to $u_1,\dots,u_T$, contributing at most
$4m^2 q^{-T}$ across $\binom m2$ pairs.
\item \emph{Subcase~3b:} Otherwise, for every $\ell\in\tau\setminus\{j_1,j_2\}$,
either $\phi(\ell)\neq\ell$ or (in odd characteristic) $\phi(\ell)=\ell$
and $\sigma_\ell=-1$. Fix the first $2p$ distinct elements
$\ell_1,\dots,\ell_{2p}\in\tau\setminus\{j_1,j_2\}$ deterministically given
$(j_1,j_2)$, set $b_t=\phi(\ell_t)$, and consider the $2p$ vectors
$d_t=(e_{j_1}-e_{\ell_t})-\sigma_t(e_{j_2}-e_{b_t})\in H^\perp$.
Projecting onto $R=\tau\setminus\{j_1,j_2\}$ yields
$\pi_R(d_t)=-e_{\ell_t}+\sigma_t e_{b_t}$ (which equals $-2e_{\ell_t}\neq 0$
in odd characteristic if $b_t=\ell_t$). Consider the directed graph $D$ on
$R$ with the $2p$ edges $(\ell_t\to b_t)$. Because the $\ell_t$ are
distinct and the $b_t$ are distinct, every vertex of $D$ has in-degree and
out-degree at most~$1$. Thus $D$ decomposes into vertex-disjoint directed
paths of length $L\geq 1$ (contributing rank $L$ to
$\spn\{\pi_R(d_t)\}$), self-loops in odd characteristic (contributing rank
$1$), and directed cycles of length $L\geq 2$ (contributing rank at least
$L-1\geq L/2$). Summing across components shows
$\dim\spn\{d_1,\dots,d_{2p}\}\geq\dim\spn\{\pi_R(d_t)\}\geq p$.
Picking a linearly independent subset of $p$ vectors among
$\{d_1,\dots,d_{2p}\}$ and reserving it ($\nu=p$) gives probability at
most $8q^{-pT}$ per choice of $(j_1,j_2,b_1,\dots,b_{2p},\sigma_1,\dots,\sigma_{2p})$.
Summing over $\binom m2 m^{2p} 2^{2p}$ choices yields at most
$4\cdot 4^p m^{2p+2}q^{-pT}$.
\end{itemize}
Adding the three bounds yields~\eqref{eq:multiset}.
\end{proof}

\begin{lemma}[Canonical binary seed selection via $H_4$]\label{lem:f2-seed}
Let $q=2$, condition on $E_H$ for a good hull $H$ satisfying~\eqref{eq:types}
(so $|Z|\geq\sqrt m/2$), and let integers $c_0\geq 1$ and $s\geq 1$ satisfy
$c_0=O(\log m)$, $s\leq\frac{1}{40}\log_2 m$, and $1+6s<K$. Then for all
sufficiently large $m$, the set $U_{\mathrm{uniq}}\subseteq Z$ of
coordinates with unique $4$-step histograms~\eqref{eq:H4} satisfies
\begin{align}
 &\pr\bigl((|U_{\mathrm{uniq}}|<c_0)\cap(U\cap U^\perp=0)\mid E_H\bigr)\nonumber\\
 &\quad \leq 4\cdot 2^{-K}
 + 8\cdot 2^{c_0}\Bigl(8m\cdot 2^{12s+20}\bigl(2^{-K}+|Z|^{-4}\bigr)\Bigr)^s\nonumber\\
 &\qquad + 2^{-\Omega(|Z|)}.
 \label{eq:f2-seed}
\end{align}
\end{lemma}

\begin{proof}
First pull out three bad events for $u_1=P_U(\one_Z)$:
$\mathcal B_0=\{u_1=0\}=\{\one_Z\in U^\perp\}$ has probability
$\gb{M-1}{K}/\gb{M}{K}\leq 4\cdot 2^{-K}$;
$\mathcal B_1=\{u_1=\one_Z\}=\{\one_Z\in U\}$ has probability
$\gb{M-1}{K-1}/\gb{M}{K}\leq 4\cdot 2^{-(M-K)}=2^{-\Omega(m)}$; and for
$\mathcal B_2=\{u_1\notin\{0,\one_Z\},\ \min(|\{u_1|_Z=0\}|,|\{u_1|_Z=1\}|)
<|Z|/3\}$, each fixed $u_1\notin\{0,\one_Z\}$ has probability at most
$4\cdot 2^{-(M-1)}$ by~\eqref{eq:fixed}, while Hoeffding's inequality and
surjectivity of $\pi_Z:W\to\F_2^Z$ (fiber size $2^{M-|Z|}$) leave at most
$2^{M+1}e^{-|Z|/18}$ such $u_1\in W$, giving
$\pr(\mathcal B_2\mid E_H)\leq 16\,e^{-|Z|/18}=2^{-\Omega(|Z|)}$.

We also record an elementary projection-density inequality: for any affine
subspace $\mathcal A'\subseteq W$ of exact size $2^{M-c}$ and any event
$E\subseteq\F_2^Z$, since $|\mathcal A'\cap\pi_Z^{-1}(y)|\leq|\ker\pi_Z|
=2^{M-|Z|}$ for every $y\in E$,
\begin{equation}
 |\{u\in\mathcal A':\pi_Z(u)\in E\}|
 \leq |\mathcal A'|\cdot 2^c\,\pr_{v\sim\mathrm{Unif}(\F_2^Z)}(v\in E).
 \label{eq:proj-density}
\end{equation}

We may assume $F:=6\cdot 2^{12s-K}+2^{12s+20}|Z|^{-4}<1$, since otherwise
the second term on the right-hand side of~\eqref{eq:f2-seed} exceeds
$8\cdot 2^{c_0}(8mF)^s>1$ and the bound holds trivially.

Now fix deterministically the first $3s+c_0$ coordinates $I_0\subseteq Z$.
On $|U_{\mathrm{uniq}}|<c_0$, at least $3s$ elements of $I_0$ lie in
$H_4$-equivalence classes of size $\geq 2$; let $I'_0\subseteq I_0$ be the
first $3s$ such elements, partitioned by $H_4$-classes into
$I'_1,\dots,I'_p$ ($n_j=|I'_j|\geq 1$, $\sum n_j=3s$). Whenever $n_j=1$,
pick one $d\in Z\setminus I'_0$ in the same $H_4$-class (disjoint classes
yield distinct partners $d$); whenever $n_j\geq 2$, pair elements inside
$I'_j$ into $\lfloor n_j/2\rfloor\geq n_j/3$ disjoint pairs. This yields at
least $\sum_j\max(1,\lfloor n_j/2\rfloor)\geq s$ pairwise vertex-disjoint
pairs $(c_1,d_1),\dots,(c_s,d_s)$ in $Z$ with $c_\ell\in I_0$
($c_1<\dots<c_s$) and $H_4(c_\ell)=H_4(d_\ell)$. There are at most
$\binom{3s+c_0}{s}m^s\leq 2^{c_0}8^s m^s$ choices of
$(c_1,d_1,\dots,c_s,d_s)$.

Fix one such tuple and let
$S_0:=\{e_{c_1},e_{d_1},\dots,e_{c_s},e_{d_s}\}\cup(\{\one\}\text{ if }
\one_Z\not\equiv\one\pmod H)$ ($|S_0|\leq 2s+1$). Because every $h\in H$
vanishes on $Z$ and $2s<|Z|$, the set $S_0\cup\{\one_Z\}$ is linearly
independent in $W$. Moreover, for any
$u_1\notin\mathcal B_0\cup\mathcal B_1\cup\mathcal B_2$, $u_1|_Z$ has
Hamming weight in $[|Z|/3,2|Z|/3]$, whereas every vector in
$\spn(\one_Z,S_0)$ has weight $\leq 2s$ or $\geq |Z|-2s$ on $Z$, forcing
$u_1\notin\spn(\one_Z,S_0)$ in $W$ (root linear independence). Starting
from $A=\spn\{u_1\}$, $B=\spn\{\one_Z+u_1\}$ ($a=b=1$), process pairs
$\ell=1,\dots,s$ sequentially, querying for each pair $\ell$ up to six
inputs in order:
$q_{\ell,1}=e_{c_\ell}$, $q_{\ell,2}=\one_Z\circ u_1\circ u_2^{(c_\ell)}$,
$q_{\ell,3}=\one_Z\circ u_2^{(c_\ell)}\circ u_3^{(c_\ell)}$, and
$q_{\ell,4}=e_{d_\ell}$, $q_{\ell,5}=\one_Z\circ u_1\circ u_2^{(d_\ell)}$,
$q_{\ell,6}=\one_Z\circ u_2^{(d_\ell)}\circ u_3^{(d_\ell)}$. Maintain
dimensions $(a,b)=(\dim A,\dim B)$ ($a\leq b\leq 1+6s$, $A\cap B=\{0\}$ on
$U\cap U^\perp=0$) and the node weight $w(\tau):=2^{-a(M-K)-bK+ab}$ (so
Eq.~\eqref{eq:abbound} bounds the probability of any completed transcript
$\tau$ by $4w(\tau)$). At each query $x=q_{\ell,r}$:
\begin{itemize}
\item \emph{Normal independent step ($r\in\{1,\dots,5\}$):} When
$x\notin A+B+\spn(S_0\setminus\{x\})$ and $u\notin A+B+\spn(x,S_0)$, we
have $(a,b)\to(a+1,b+1)$ and $w(\tau')/w(\tau)=2^{-(M-a-b-1)}$. Because
$\langle u,u\rangle=\langle\one,u\rangle$ is linear over $\F_2$, the
compatible outputs form an affine subspace $\mathcal A'\subseteq W$ of
exact size $2^{M-a-b-1}$, giving branching ratio $\sum w(\tau')/w(\tau)\leq 1$.
At $r=4,5$, we additionally require every atom of $(u_1,u_2^{(d_\ell)})$ on
$Z\setminus\{c_\ell,d_\ell\}$ to have size $\geq |Z|/9$ and every atom of
$(u_1,u_2^{(d_\ell)},u_3^{(d_\ell)})$ to have size $\geq |Z|/19$; by
Hoeffding's inequality and~\eqref{eq:proj-density}, failure at $r\in\{4,5\}$
has branching ratio at most $2^{12s+4}e^{-\Omega(|Z|)}$ (global abort).
\item \emph{Case~I (dependent output $u\in A$ at some $r\in\{1,\dots,6\}$):}
Then $x-u\notin A+B$, so $(a,b)\to(a,b+1)$ (preserving linear independence
of $S_0\cup\{\text{non-seed inputs}\}\cup\{\text{independent outputs}\}$),
and we \emph{stop pair $\ell$ immediately} and advance to $\ell+1$. There
are at most $|A|=2^a$ choices for $u$ and $w(\tau')/w(\tau)=2^{-(K-a)}$,
giving branching ratio at most $2^{2a-K}\leq 2^{12s-K}$ per $r$, hence at
most $6\cdot 2^{12s-K}$ across $r\in\{1,\dots,6\}$.
\item \emph{Case~II (independent $u_4^{(d_\ell)}$ at $r=6$ with
$H_4(d_\ell)=H_4(c_\ell)$):} Fixing the single bit $u_4^{(d_\ell)}(c_\ell)\in\F_2$
($2$ choices) determines all $8$ target Hamming weights of $u_4^{(d_\ell)}$
on the $8$ disjoint atoms $\Omega_\sigma\subseteq Z\setminus\{c_\ell,d_\ell\}$
(each of size $n_\sigma\geq |Z|/19$). Under $v\sim\mathrm{Unif}(\F_2^Z)$,
the $8$ weights are independent $\mathrm{Bin}(n_\sigma,1/2)$ variables,
each with maximum point probability at most $n_\sigma^{-1/2}\leq\sqrt{19/|Z|}$.
Applying~\eqref{eq:proj-density} on $\mathcal A'$ (codimension
$a+b+1\leq 12s+1$) bounds the branching ratio by
$2^{12s+1}\cdot 2\cdot 19^4|Z|^{-4}\leq 2^{12s+20}|Z|^{-4}$.
\item \emph{Global aborts (Subcases~A--B and input dependence):} Since
$F<1$, the total node weight reaching any step $(\ell,r)$ is at most
$2F^{\ell-1}\leq 2$. Subcase~A has branching ratio at most
$2^{2(a+b)+2s+3-M}=2^{-\Omega(m)}$, and Subcase~B at most
$2^{2b-M/2}=2^{-\Omega(m)}$ (and atom-size aborts at $r\in\{4,5\}$ give
at most $2^{12s+4}e^{-\Omega(|Z|)}$ per step). For input dependence, since
Case~I stops pair $\ell$ immediately, no Case-I output ever enters a later
product input, and linear independence of $S_0\cup\{\one_Z\}$ in $W$
ensures that even when the dependent input is a seed $e_{c_\ell}$ or
$e_{d_\ell}$, the relation involves at least one independent output or
product input. Conditioning on the $\leq 7^s$ stopping patterns, at most
$2^{a(b-a)}$ Case-I linear combinations, and at most $2^{a+b+2s+1}$
candidate linear relations, the latest independent output appearing
(directly or inside a product) in the relation yields solution fraction at
most $3/4$ on each of the $|Z|-2s$ free coordinates of
$Z\setminus\{c_1,d_1,\dots,c_s,d_s\}$, bounding input dependence by
$4\cdot 7^s 2^{2ab+a+b+2s+1}(3/4)^{|Z|-2s}=2^{O(s^2)}(3/4)^{|Z|-2s}$.
\end{itemize}
Multiplying the per-pair factor
$F=6\cdot 2^{12s-K}+2^{12s+20}|Z|^{-4}\leq 2^{12s+20}(2^{-K}+|Z|^{-4})$
across $\ell=1,\dots,s$, multiplying by $4$ (from~\eqref{eq:abbound}), by
initial weight $\leq 2$ at $u_1$, and by the $2^{c_0}8^s m^s$ tuple
choices (noting $2^{c_0}8^s m^s\cdot 2^{O(s^2)}(3/4)^{|Z|-2s}=2^{-\Omega(|Z|)}$
for $s\leq\frac{1}{40}\log_2 m$ and $c_0=O(\log m)$), and adding
$\pr(\mathcal B_0\cup\mathcal B_1\cup\mathcal B_2\mid E_H)$ yields
Eq.~\eqref{eq:f2-seed}.
\end{proof}

\begin{lemma}[Unified projective $H_3$ seed selection for $q_0\geq 3$]
\label{lem:hist-seed}
Let $\F_{q_0}$ be a finite field ($q_0\geq 3$) with diagonal subgroup
$H_{\mathrm{diag}}\leq\F_{q_0}^\times$ and $3$-step recursion
$(e_2,e_p)$ given by: (i) $S_m$ ($q_0=q\geq 3$, $H_{\mathrm{diag}}=\{1\}$,
$(e_2,e_p)=(2,1)$); (ii) $B_m$ ($q_0=q\geq 5$ odd,
$H_{\mathrm{diag}}=\{\pm 1\}$, $(e_2,e_p)=(3,2)$); or (iii)
$U_m(\F_{q^2})$ ($q_0=Q=q^2\geq 9$, $H_{\mathrm{diag}}=\mu_{q+1}$,
$(e_2,e_p)=(q+2,q+1)$). Condition on a good hull $H$ (bilinear in~(i)--(ii),
Hermitian in~(iii)), either in the base branch ($Z_{\mathrm{tot}}=I=Z$,
$d=0$, $N_0:=|I|\geq\sqrt m/2$, $x_1^{(a)}=e_a$,
$x_2^{(a)}=\one_Z\circ(u_1^{(a)})^{\circ e_2}$,
$x_3^{(a)}=\one_Z\circ(u_1^{(a)})^{\circ e_p}\circ u_2^{(a)}$) or, in
cases~(ii)--(iii), in the Schur-power branch of Section~\ref{sec:schur}
with nondegenerate extension $K_{\mathrm{ext}}\supseteq H$
($Z_{\mathrm{tot}}=[m]$, $I=[m]\setminus S_{K_{\mathrm{ext}}}$,
$d=|S_{K_{\mathrm{ext}}}|\leq(\ln m)^{1+o(1)}$, $N_0:=m-d$,
$q_0\geq q_*(m)$ from Lemma~\ref{lem:schur-nondeg}, $x_1^{(a)}=P(e_a)$,
$x_2^{(a)}=P(\Phi_{K_{\mathrm{ext}}}(u_1^{(a)})^{\circ e_2})$,
$x_3^{(a)}=P(\Phi_{K_{\mathrm{ext}}}(u_1^{(a)})^{\circ e_p}\circ
\Phi_{K_{\mathrm{ext}}}(u_2^{(a)}))$, and $K_{\mathrm{ext}}$ containing
no nonzero vector of weight $\leq\lfloor\log_2 m\rfloor$). Writing
$u_i^{(a)}(j)$ for the lift-independent coordinate on $Z$ (or
$\Phi_{K_{\mathrm{ext}}}(u_i^{(a)})_j$ when $d>0$), let
$U_{\mathrm{uniq}}\subseteq Z_{\mathrm{tot}}$ be the coordinates with
unique projective multisets
\[
 H_3(a):=\operatorname{sort}\!\Bigl\{\widehat{\bigl(u_1^{(a)}(j),
 u_2^{(a)}(j),u_3^{(a)}(j)\bigr)} : j\in Z_{\mathrm{tot}}\setminus\{a\}\Bigr\},
\]
where $\widehat w$ denotes any complete $H_{\mathrm{diag}}$-orbit
invariant (specifically $w$ in~(i), $\min\{\pm w\}$ in~(ii), and the
$O(1)$-time invariant $\widetilde w$ of Section~\ref{sec:hermitian}
in~(iii)). For any integers $c_0\geq 1$ and $s\geq 1$ with $c_0=O(\log m)$,
$s\leq\frac{1}{60}\log_2 m$, and $6s<K:=k-h$, and all sufficiently large
$m$ (uniformly in $q_0$):
\begin{multline}
 \pr\bigl((|U_{\mathrm{uniq}}|<c_0)\cap(U\cap U^\perp=0)\mid E_H\bigr)\\
 \leq 8\cdot 2^{c_0}\Bigl(8m\bigl(6q_0^{12s-K}+C_0\beta(q_0,s,N_0)\bigr)\Bigr)^s
 + 2^{-\Omega(N_0)},
 \label{eq:hist-seed}
\end{multline}
where $C_0$ is an absolute constant and
\[
 \beta(q_0,s,N_0) := \begin{cases}
  q_0^{12s+2}N_0^{-4}, & d=0,\ q_0\in\{3,4\},\\
  11^{12s+2}N_0^{-5}, & d=0,\ q_0\geq 5,\\
  2^{-m^{\Omega(1/\ln\ln m)}}, & \text{Schur }(q_0\geq q_*(m)).
 \end{cases}
\]
\end{lemma}

\begin{proof}
Set $F:=6q_0^{12s-K}+C_0\beta(q_0,s,N_0)$; we may assume $F<1$, since
otherwise the right-hand side of~\eqref{eq:hist-seed} exceeds~$1$.
Note that for any subset $\mathcal A'\subseteq W$ and any event
$E\subseteq\F_{q_0}^I$, surjectivity of $\pi_I:W\to\F_{q_0}^I$ (equal
fiber size $q_0^{M-N_0}$, with $\pi_I(u):=\Phi_{K_{\mathrm{ext}}}(u)|_I$
in the Schur branch) gives $|\{u\in\mathcal A':\pi_I(u)\in E\}|\leq|\pi_I^{-1}(E)|
=q_0^{M}\pr_{v\sim\mathrm{Unif}(\F_{q_0}^I)}(v\in E)$; dividing by
$q_0^{M-a-b-1}$ bounds the branching ratio of $E$ at step $(a,b)$ by
$q_0^{a+b+1}\pr_{v}(v\in E)$.

Fix the first $3s+c_0$ coordinates $I_0\subseteq I$. By the exact pairing
argument of Lemma~\ref{lem:f2-seed}, $|U_{\mathrm{uniq}}|<c_0$ yields
$s$ pairwise vertex-disjoint pairs $(c_1,d_1),\dots,(c_s,d_s)$ in
$Z_{\mathrm{tot}}$ ($c_1<\dots<c_s$ in $I_0$, at most $2^{c_0}8^s m^s$
choices) with $H_3(c_\ell)=H_3(d_\ell)$. Fix one tuple and let
$S_0:=\{x_1^{(c_\ell)},x_1^{(d_\ell)}:\ell\leq s\}\cup(\{\one\}\text{ if
char.~$2$ in case~(i)})$ ($|S_0|\leq 2s+1$, linearly independent in $W$ by
$2s<N_0$ in the base branch and weight-$\leq\lfloor\log_2 m\rfloor$
exclusion from $K_{\mathrm{ext}}$ in the Schur branch). Start from
$A=B=\{0\}$
($a=b=0$, initial weight~$1$) and process $\ell=1,\dots,s$ sequentially,
querying $q_{\ell,1}=x_1^{(c_\ell)}$, $q_{\ell,2},q_{\ell,3}$ for
$c_\ell$ and $q_{\ell,4}=x_1^{(d_\ell)}$, $q_{\ell,5},q_{\ell,6}$ for
$d_\ell$, maintaining $a\leq b\leq 6s$ and node weight
$w(\tau)=q_0^{-a(M-K)-bK+ab}$.
\begin{itemize}
\item \emph{Normal independent step ($r\in\{1,\dots,5\}$):} By
Lemma~\ref{lem:count} (and Section~\ref{sec:hermitian} item~2 in the
Hermitian case), compatible outputs number at most $(1+\eta)q_0^{M-a-b-1}$
with $\eta=q_0^{-\Omega(m)}$, giving branching ratio $\leq 1+\eta$
(product across $6s$ steps $\leq 2$). At $r=4$ (choosing $u_1^{(d_\ell)}$),
require $|Z^*|\geq N_0/2$, where
$Z^*:=\{j\in I\setminus\{c_\ell,d_\ell\}:u_1^{(d_\ell)}(j)\neq 0\}$. For
$q_0\leq 9$, Hoeffding gives $\pr(|Z^*|<N_0/2)\leq e^{-\Omega(N_0)}$; for
$q_0\geq 11$, at least $t:=\lfloor N_0/2\rfloor-1$ of the first $N_0-2$
coordinates of $I\setminus\{c_\ell,d_\ell\}$ vanish, so
$\pr(|Z^*|<N_0/2)\leq\binom{N_0-2}{t}q_0^{-t}\leq
q_0^2(4/q_0)^{N_0/2}\leq q_0^{2-0.21N_0}$, and multiplying by
$q_0^{12s+1}$ gives a global abort of branching ratio at most
$2^{-\Omega(N_0)}$ uniformly in $q_0$. When $d=0$ and $q_0\in\{3,4\}$, we
additionally require at $r=4$ that every value $a\in\F_{q_0}$ occurs at
least $N_0/(2q_0)$ times in $u_1^{(d_\ell)}|_{I\setminus\{c_\ell,d_\ell\}}$
(Hoeffding global abort $\leq q_0\cdot q_0^{12s+1}e^{-\Omega(N_0)}
=e^{-\Omega(N_0)}$). When $d=0$ and $q_0\leq 9$, we additionally require
at $r=5$ balanced atoms on $I\setminus\{c_\ell,d_\ell\}$: for
$q_0\in\{3,4\}$ ($S_m$), all $q_0^2\geq 9$ atoms of
$(u_1^{(d_\ell)},u_2^{(d_\ell)})$ of size $\geq N_0/(3q_0^2)$ (by
Hoeffding on each of the $q_0$ fibers of $u_1^{(d_\ell)}$, each of size
$\geq N_0/(2q_0)$); for $q_0\in\{5,7,8,9\}$, all $q_0\geq 5$ atoms of
$\rho_2(j):=u_2^{(d_\ell)}(j)/u_1^{(d_\ell)}(j)$ on $Z^*$ of size
$\geq N_0/(3q_0)$ (Hoeffding global abort $\leq q_0^2\cdot q_0^{12s+1}
e^{-\Omega(N_0)}=e^{-\Omega(N_0)}$).
\item \emph{Case~I (dependent output $u\in A$ at some $r\in\{1,\dots,6\}$):}
Stop pair $\ell$ immediately and advance to $\ell+1$; branching ratio is
at most $q_0^{2a-K}\leq q_0^{12s-K}$ per $r$, hence $\leq 6q_0^{12s-K}$.
\item \emph{Case~II (independent $u_3^{(d_\ell)}$ at $r=6$ with
$H_3(d_\ell)=H_3(c_\ell)$):} On $Z^*$ ($N:=|Z^*|\geq N_0/2$), the
normalized ratio $\rho_3(j):=u_3^{(d_\ell)}(j)/u_1^{(d_\ell)}(j)\in\F_{q_0}$
is $H_{\mathrm{diag}}$-invariant and, under
$v\sim\mathrm{Unif}(\F_{q_0}^I)$, i.i.d.\ uniform in $\F_{q_0}$ across
$j\in Z^*$. For any $\lambda\geq 1$, Robbins' bound gives
$\max_{k\geq 0}\pr(\mathrm{Poi}(\lambda)=k)\leq(\pi\lambda)^{-1/2}
<(2\lambda)^{-1/2}$; hence by Poissonization, the maximum point
probability of $\mathrm{Mult}(n;1/q_0,\dots,1/q_0)$ is at most
$3\sqrt n\,(q_0/(2n))^{q_0/2}$ whenever $n\geq q_0$. We bound the
branching ratio $q_0^{12s+1}\pr_v(H_3(d_\ell)=H_3(c_\ell))$ across all
$q_0\geq 3$:
\begin{enumerate}
\item \emph{$d=0$, $q_0\in\{3,4\}$ ($S_m$):} Fixing the single entry at
$c_\ell$ ($q_0$ choices) determines the $\{u_3=0\}$ count on each of the
$q_0^2\geq 9$ atoms (size $\geq N_0/(3q_0^2)$), each binomial having max
point probability $\leq\sqrt{3q_0^3/N_0}$, giving at most
$C_0 q_0^{12s+2}N_0^{-9/2}\leq C_0 q_0^{12s+2}N_0^{-4}$.
\item \emph{$d=0$, $q_0\in\{5,7,8,9\}$:} Fixing the entry at $c_\ell$
determines the $q_0$-bin multinomial of $\rho_3$ on each of the
$q_0\geq 5$ atoms of $\rho_2$ (size $n_v\geq N_0/(3q_0)$), giving at most
$C_0 q_0^{12s+2}\prod_{v}(n_v^{-(q_0-1)/2})\leq C_0 q_0^{12s+2}N_0^{-10}
\leq C_0 11^{12s+2}N_0^{-5}$.
\item \emph{$11\leq q_0\leq N$:} Fixing
$u_3^{(d_\ell)}|_{(S_{K_{\mathrm{ext}}}\cup\{c_\ell\})\setminus\{d_\ell\}}$
(at most $q_0^{d+1}$ choices) determines the sub-multiset of $H_3(d_\ell)$
on $Z^*$ (the triples with nonzero first entry outside
$S_{K_{\mathrm{ext}}}\cup\{c_\ell\}$)
and hence the $q_0$-bin multinomial of $\rho_3$ on $Z^*$, giving branching
ratio at most $3\sqrt N\,q_0^{12s+d+2}$ times $(q_0/(2N))^{q_0/2}$. For
$d=0$ and $s\leq\frac{1}{60}\log_2 m$, put $C:=12s+2\leq 0.2\log_2 m+2$
and $g(x):=\frac x2\ln(2N/x)-C\ln x$: on $[11,N/e^2]$ we have
$g'(x)=\frac12\ln(2N/x)-\frac12-C/x>0$ (for large $m$), and on
$[N/e^2,N]$ we have $x\gg 2C$ so $g$ is concave and $\Omega(N)$. Thus
$g(q_0)\geq g(11)$, bounding the branching ratio by
$3\sqrt N\,11^{12s+2}(11/(2N))^{5.5}$, which is at most
$C_0 11^{12s+2}N_0^{-5}$. In the Schur branch
($q_0\geq q_*(m)=m^{\Omega(1/\ln\ln m)}$ and $d\leq(\ln m)^{1+o(1)}$),
$12s+d+2=(\ln m)^{1+o(1)}\ll q_0/2$, yielding
$2^{-m^{\Omega(1/\ln\ln m)}}$.
\item \emph{$N<q_0\leq 2m$:} Any fixed multiset of size $N$ has
probability at most $N!/q_0^N\leq 3\sqrt N\,e^{-N}$; multiplying by
$q_0^{12s+d+2}\leq(2m)^{(\ln m)^{1+o(1)}}=e^{(\ln m)^{2+o(1)}}\ll
e^{\Omega(N_0)}$ yields $e^{-\Omega(N_0)}$.
\item \emph{$q_0>2m$:} Every $j\in Z^*$ must land in the at most $m$
values of $\rho_3$ appearing in $H_3(c_\ell)$, giving probability at most
$(m/q_0)^{N_0/2}$; since $12s+1<N_0/2$, $q_0^{12s+1}(m/q_0)^{N_0/2}$ is
decreasing in $q_0$ on $[2m,\infty)$ and bounded by
$(2m)^{12s+1}2^{-N_0/2}=2^{-\Omega(N_0)}$.
\end{enumerate}
\item \emph{Global aborts (Subcases~A--B and input dependence):} Since
$F<1$, total node weight reaching any step $(\ell,r)$ is at most $2$, so
Subcases~A--B contribute $q_0^{-\Omega(m)}$. For input dependence, the
coordinatewise solution fraction on the at least $N_0-2s$ free coordinates
of $I\setminus\{c_1,d_1,\dots,c_s,d_s\}$ is at most $q_0^{-1/3}$ ($S_m$),
$q_0^{-1/5}$ ($B_m$), or $q_0^{-1/7}$ ($U_m(\F_{q^2})$, verified in
Section~\ref{sec:hermitian}), bounding input dependence (including the
$q_0^d$ kernel choices $w\in K_{\mathrm{ext}}$ in the Schur branch) by
$4\cdot 7^s q_0^{O(s^2)+d-(N_0-2s)/7}=q_0^{-\Omega(N_0)}$.
\end{itemize}
Multiplying $F^s$ by $4\cdot 2\cdot 2^{c_0}8^s m^s$ and adding the
global-abort contribution $2^{c_0}8^s m^s\cdot 2^{-\Omega(N_0)}
=2^{-\Omega(N_0)}$ proves Eq.~\eqref{eq:hist-seed}.
\end{proof}

\paragraph{Single-stage regimes ($k>\lceil\log_q m\rceil^2$ and
$k=\omega(\log m)$).}
We now analyze the single-stage zero-seed algorithm of
Section~\ref{sec:alg} whenever either (a) $q\geq 2$ is fixed and
$k>\lceil\log_q m\rceil^2$, or (b) $q=q(m)\geq 2$ is arbitrary and
$k=\omega(\log m)$. Set $h_{\max}:=\lfloor\frac12\log_q m\rfloor$.
Lemma~\ref{lem:hull} bounds bad hulls by $O(m^{-1/4})$ uniformly in $q$
and negligible $m^{-\omega(1)}$ for every fixed $q\geq 2$. By
Eq.~\eqref{eq:Tchoice}, $T=\min\{\lceil\log_2 m\rceil^2,\lfloor\log_q m+k/4\rfloor\}
=\omega(\log m)$ in both~(a) and~(b), and
$2T-2-K\leq 2\log_q m+k/2-(k-h_{\max})\leq -k/3$ for all large $m$,
uniformly in $q\geq 2$. Conditioned on $E_H$ and any fixed deterministic
initialization $s_H$:
\begin{itemize}
\item First, let $\mathcal F_{\mathrm{ind}}$ be the event that the single
run $(u_1,\dots,u_T)$ fails independence with respect to
$S_0^{\mathrm{base}}$ (no test vectors). Examining the first failure step,
input dependence~\eqref{eq:badx} and Subcases~A--B are $q^{-\Omega(\sqrt m)}$,
and Subcase~C is bounded directly by Eq.~\eqref{eq:subcaseC} as
$16q^{2T-2-K}\leq 16\cdot 2^{-k/3}=m^{-\omega(1)}$, uniformly in $q\geq 2$.
\item Second, on $\mathcal F_{\mathrm{ind}}^c$, $u_{s+1}\notin A_s$ holds
automatically for every $s<T$, so Subcase~C cannot occur for \emph{any}
reserved test set $D=\{d_1,\dots,d_r\}$ of size $r\leq p=2$; hence
independence failure across all $m^{O(1)}$ test sets occurs only
via~\eqref{eq:badx} or Subcases~A--B, contributing $q^{-\Omega(\sqrt m)}$.
\item Third, Lemma~\ref{lem:multiset} with $p=2$ bounds signature
collisions by $O(m^2 q^{-T}+m^6 q^{-2T})=m^{-\omega(1)}$, uniformly in
$q\geq 2$.
\end{itemize}
For $q\geq 3$, the primary initialization $s_0=\varnothing$ already
succeeds with negligible failure (and Section~\ref{sec:schur} removes the
remaining $O(m^{-1/4})$ varying-$q$ hull failure completely). For $q=2$,
Lemma~\ref{lem:f2-seed} with $c_0=1$ and
$s=\lfloor\frac{1}{40}\log_2 m\rfloor$ gives
$\pr(U_{\mathrm{uniq}}=\varnothing\mid E_H)\leq 4\cdot 2^{-K}
+16(2^{27}m^{-0.7}+2^{23+1.3\log_2 m-K})^s+2^{-\Omega(\sqrt m)}
=m^{-\omega(1)}$ (since $K=\omega(\log m)$), and union-bounding
single-seed failure over all $|Z|\leq m$ seeds keeps failure negligible in
$m$. By Lemma~\ref{lem:good}, the single-stage zero-seed $O(m^3)$ algorithm
outputs $R(C)$, $\ell_C$, and certifies $\Aut_{S_m}(C)=\{\mathrm{id}\}$
with negligible failure for every fixed $q\geq 2$ whenever
$k>\lceil\log_q m\rceil^2$, and for $q=2$ whenever $k=\omega(\log m)$
(and when $k\leq\lceil\log_2 m\rceil^2$, the two-stage branch dispatched in
Section~\ref{sec:twostage-alg} likewise yields negligible failure
$O(2^{-k})+m^{-\omega(1)}=m^{-\omega(1)}$ and trivial $\Aut_{S_m}(C)$ by
Section~\ref{sec:twostage-proof}).

\subsection{Two-stage subset spanning, directed separation, and universal
rigidity}\label{sec:twostage-proof}

We now analyze the two-stage zero-seed algorithm of
Section~\ref{sec:twostage-alg} for fixed $q\geq 2$, fixed $\delta>0$, and
$(1+\delta)\log_q m\leq k\leq\lceil\log_q m\rceil^2$ (replacing $\delta$
by $\delta_0:=\min(\delta,1)$ without loss of generality). Set
$h_{\max}:=\lfloor(\log_q m)^{2/3}\rfloor$; by Lemma~\ref{lem:hull},
$\pr(\dim H>h_{\max})\leq 16q^{-h_{\max}^2/2}+q^{-\Omega(m)}
=m^{-\Omega((\log m)^{1/3})}=m^{-\omega(1)}$, and for every
$0\leq h\leq h_{\max}$ all hull types satisfy~\eqref{eq:types} with
$|Z|\geq m/(2q^{h_{\max}})=m^{1-o(1)}$ except with probability
$\exp(-m^{1-o(1)})$. Condition on $E_H$ for a fixed good $H$ of dimension
$h\leq h_{\max}$, fix a deterministic initialization $s_H$ in $Z$ (empty
or one element $a_H\in Z$), and recall $K=k-h\geq(1+\delta_0-o(1))\log_q m$;
for all sufficiently large $m$, Eq.~\eqref{eq:s-choice} gives
$s=\lceil\log_2(4K\log_2(K+2))\rceil=O(\log\log m)$,
$2^s\leq 8K\log_2(K+2)=O(\log^2 m\log\log m)$,
$L_0=2^s-1-s-\binom s2\geq 3K\log_2(K+2)$, and
$L_1:=2^{s-1}-1-(s-1)-\binom{s-1}{2}\geq 1.5K\log_2(K+2)$.

\begin{lemma}[Square-free subset spanning]\label{lem:cubic-span}
Conditioned on $E_H$ (for good $H$ with $h\leq h_{\max}$) and a fixed
initialization $s_H$, on the event that the Stage-1 transcript
$(u_1,\dots,u_s)$ is independent and $U\cap U^\perp=\{0\}$, the
Stage-2 candidates $A_s+P_U(X_0)$---where
$X_0:=\spn_W\{\one_Z\circ\prod_{i\in I}u_i:I\subseteq\{1,\dots,s\},\,|I|\geq 3\}$---span
all of $U$ except with probability at most $q^{-K\log_2(K+2)}=m^{-\omega(1)}$
(for all sufficiently large $m$).
\end{lemma}

\begin{proof}
Because $U$ is nondegenerate ($U\cap U^\perp=\{0\}$) and
$\langle w,P_U(x)\rangle=\langle w,x\rangle$ for all $w\in U$ and
$x\in X_0$, we have $A_s+P_U(X_0)\subsetneq U$ if and only if there exists
a nonzero $w\in U\cap A_s^\perp\cap X_0^\perp$.

\emph{Step 1 (Linear independence of subset inputs):} Let
$\mathcal E_{\mathrm{sub}}$ be the event that the $L_0$ vectors
$x_I:=\one_Z\circ\prod_{i\in I}u_i$ ($|I|\geq 3$) are linearly independent
in $W$ and $X_0\cap(A_s+B_s+\spn(S_0^{\mathrm{base}}))=\{0\}$. If
$\mathcal E_{\mathrm{sub}}$ fails while $(u_1,\dots,u_s)$ is independent,
there is a linear relation with some $\lambda_I\neq 0$:
\begin{multline*}
 \sum_{|I|\geq 3}\lambda_I\,x_I
 +\sum_{i=1}^s\alpha_i u_i
 +\sum_{r=1}^s\beta_r x_r
 +\sum_{v\in S_0^{\mathrm{base}}}\gamma_v v \in H.
\end{multline*}
The number of candidate relations ($c_0\leq 2$) is at most
\[
 q^{L_0+2s+c_0}\leq q^{2^s+s+2}\leq q^{O(\log^2 m\log\log m)}.
\]
Sample $u_1,\dots,u_s$ independently and uniformly in $W$. At each of the
at least $|Z|-2=m^{1-o(1)}$ free coordinates $\ell\in Z\setminus s_H$, write
$y_i=u_i(\ell)$. Because every term in $A_s+B_s+\spn(S_0^{\mathrm{base}})$
has total degree at most~$2$ in $(y_1,\dots,y_s)$, the degree-$\geq 3$
square-free part is untouched, so the relation becomes a \emph{nonzero}
polynomial $f(y_1,\dots,y_s)=0$ with individual degrees at most
$d_1\leq 2$ ($q\geq 3$) or $d_1\leq 1$ ($q=2$) and $d_i\leq 1$ for
$2\leq i\leq s$. Because $d_i<q$ for every $i$, expanding $f$ in one
variable $y_i$ appearing in $f$ and inducting on the number of variables
gives
\[
 \pr(f(y_1,\dots,y_s)\neq 0)
 \geq \prod_{i=1}^s\Bigl(1-\frac{d_i}{q}\Bigr)
 \geq \frac{1}{2\cdot 2^s}
\]
for every $q\geq 2$. Multiplying $q^{Ms}$ unrestricted tuples by
$q^{L_0+2s+c_0}(1-\frac{1}{2\cdot 2^s})^{|Z|-2}$ and Eq.~\eqref{eq:fixed}
(noting $q^{s^2}=m^{o(1)}$ and $2^s=O(\log^2 m\log\log m)$) yields
\begin{align*}
 &\pr(\neg\mathcal E_{\mathrm{sub}}\text{ and Stage~1 indep}\mid E_H)\\
 &\quad \leq 4q^{O(\log^2 m\log\log m)}\exp\!\Bigl(-\frac{|Z|-2}{O(\log^2 m\log\log m)}\Bigr)\\
 &\quad = \exp\bigl(-\Omega(m^{1-o(1)})\bigr).
\end{align*}

\emph{Step 2 (Case~2a: $A_s\cap X_0^\perp\neq\{0\}$):} Fix any nonzero
$\beta\in\F_q^s\setminus\{0\}$ ($q^s-1$ choices) and pick one index
$i_*\in\{1,\dots,s\}$ with $\beta_{i_*}\neq 0$. Let
$X_0^{(-i_*)}:=\spn_W\{x_I:|I|\geq 3,\,i_*\notin I\}$, which depends
\emph{only} on $\{u_j:j\neq i_*\}$. On $\mathcal E_{\mathrm{sub}}$,
$\dim_W X_0^{(-i_*)}=L_1\geq 1.5K\log_2(K+2)$. For any fixed tuple
$(u_j)_{j\neq i_*}\in W^{s-1}$ making $\dim_W X_0^{(-i_*)}=L_1$, the
condition $\sum_{i=1}^s\beta_i u_i\perp X_0^{(-i_*)}$ places $u_{i_*}$ in
a fixed affine translate of $(X_0^{(-i_*)})^\perp$, leaving exactly
$q^{M-L_1}$ choices for $u_{i_*}$. Counting all such tuples in $W^s$,
summing over $\beta\neq 0$, and applying Eq.~\eqref{eq:fixed} bounds
Case~2a by
\begin{align*}
 &4q^{-s(M-s)}\cdot q^s\cdot q^{M(s-1)}\cdot q^{M-L_1}\\
 &\qquad = 4q^{s^2+s-L_1} \leq 4q^{O((\log\log m)^2)-1.5K\log_2(K+2)}.
\end{align*}

\emph{Step 3 (Case~2b: $A_s\cap X_0^\perp=\{0\}$ and
$(U\setminus A_s)\cap A_s^\perp\cap X_0^\perp\neq\varnothing$):}
Fix any compatible independent transcript $(u_1,\dots,u_s)$ satisfying
$\mathcal E_{\mathrm{sub}}$ and $A_s\cap X_0^\perp=\{0\}$. Set
$W_{\mathrm{bad}}:=\bigl((B_s^\perp\cap A_s^\perp\cap X_0^\perp)+A_s\bigr)/A_s
\leq B_s^\perp/A_s$. On $\mathcal E_{\mathrm{sub}}$,
$\dim(A_s+B_s+X_0)=2s+L_0$, so $\dim W_{\mathrm{bad}}=M-2s-L_0$. The
number of $K$-spaces $U\leq W$ satisfying $A_s\subseteq U\subseteq B_s^\perp$
and $(U/A_s)\cap W_{\mathrm{bad}}\neq\{0\}$ is at most
\begin{align*}
 &\frac{q^{M-2s-L_0}-1}{q-1}\,\gb{M-2s-1}{K-s-1}\\
 &\quad = \frac{q^{M-2s-L_0}-1}{q-1}\,\frac{q^{K-s}-1}{q^{M-2s}-1}\,
 \gb{M-2s}{K-s}\\
 &\quad \leq \frac{q^{K-s-L_0}}{q-1}\,\gb{M-2s}{K-s}.
\end{align*}
Dividing by $\gb{M}{K}$ via Eq.~\eqref{eq:fixed} and summing over all at
most $2q^{s(M-s)}$ compatible independent transcripts (Lemma~\ref{lem:count}
with $\nu=0$) bounds Case~2b by
\begin{align*}
 &2q^{s(M-s)}\cdot\frac{4}{q-1}\,q^{K-s-L_0}q^{-s(M-s)}\\
 &\qquad =\frac{8}{q-1}\,q^{K-s-L_0}\leq 8q^{-2.5K\log_2(K+2)}.
\end{align*}
Summing Steps~1--3 gives at most $q^{-K\log_2(K+2)}=m^{-\omega(1)}$ for
all sufficiently large $m$.
\end{proof}

\begin{lemma}[Directed-multiset separation]\label{lem:greedy-sep}
Fix $q\geq 2$, $\delta>0$ (with $\delta_0:=\min(\delta,1)$), and
$(1+\delta)\log_q m\leq k\leq\lceil\log_q m\rceil^2$, and set
$r:=\lfloor\frac{\delta_0}{2}\log_q m\rfloor$. On the event that Stage~2
yields a basis $(b_1,\dots,b_K)$ of the entire quotient
$U=W_{\mathrm{code}}/H$ (for a good hull $H$ with
$h\leq h_{\max}=\lfloor(\log_q m)^{2/3}\rfloor$), the probability
(unconditioned over $\dim H\leq h_{\max}$) that any pair of coordinates
with distinct columns in $W_{\mathrm{code}}$ receives the same signature
$M(j)$ in Stage~3 is at most
$q^{-\frac14\delta_0^2(\log_q m)^2}=m^{-\omega(1)}$ (simultaneously for
every initialization $s_H$).
\end{lemma}

\begin{proof}
Because $(b_1,\dots,b_K)$ spans all of $U$ and every $h\in H$ vanishes on
$Z$, for any $j_1,j_2\in Z_{\mathrm{un}}$ we have
$M(j_1)=M(j_2)\iff (e_{j_1}-e_{j_2})+H\in U^\perp\iff
e_{j_1}-e_{j_2}\in W_{\mathrm{code}}^\perp$,
so \emph{zero} false ties can occur on $Z_{\mathrm{un}}$.

Condition on $E_H$ (good $H$, $h\leq h_{\max}$), and consider a false tie
$M(j_1)=M(j_2)$ on $[m]\setminus Z$ with $e_{j_1}-e_{j_2}\notin
W_{\mathrm{code}}^\perp$. Notice this event depends only on the uniform
$K$-space $U\leq W$ (not on the Stage-1 or Stage-2 transcript): for any
$r$-dimensional subspace $D\leq W$,
\begin{equation}
 \pr(D\subseteq U^\perp\mid E_H)
 = \frac{\gb{M-r}{K}}{\gb{M}{K}}
 = \prod_{i=0}^{K-1}\frac{q^{M-r}-q^i}{q^M-q^i}
 \leq q^{-rK}.
 \label{eq:exact-perp}
\end{equation}
Since $r=O(\log_q m)$ while every nonzero hull type has size
$|\tau|=m^{1-o(1)}$ and $d_{\min}(H)\geq m^{1-o(1)}$, we have $2r+2<|\tau|$
and $4r<d_{\min}(H)$ for all large $m$.
\begin{itemize}
\item \emph{Case~A (different nonzero types $j_1\in\tau_1$, $j_2\in\tau_2$):}
Fix the first $r$ distinct elements $\ell_1,\dots,\ell_r\in\tau_1\setminus\{j_1\}$
deterministically given $(j_1,j_2)$. Equality $M(j_1)=M(j_2)$ gives
distinct $b_1,\dots,b_r\in\tau_2\setminus\{j_2\}$ with
$d_t:=(e_{j_1}-e_{\ell_t})-(e_{j_2}-e_{b_t})\in H^\perp\cap U^\perp$
($t=1,\dots,r$). Since coordinate $\ell_t$ appears only in $d_t$,
$d_1,\dots,d_r$ are linearly independent in $\F_q^m$ (and in $W$, as any
nonzero combination has weight $\leq 4r<d_{\min}(H)$). Summing~\eqref{eq:exact-perp}
over at most $m^{r+2}$ choices of $(j_1,j_2,b_1,\dots,b_r)$ gives at most
$m^{r+2}q^{-rK}$.
\item \emph{Case~B (same nonzero type $j_1\neq j_2\in\tau$, with
$e_{j_1}-e_{j_2}\notin U^\perp$):} Equality of the \emph{directed}
multisets $M(j_1)=M(j_2)$ gives a bijection
$\phi:\tau\setminus\{j_1\}\to\tau\setminus\{j_2\}$ such that
$(e_{j_1}-e_\ell)-(e_{j_2}-e_{\phi(\ell)})\in U^\perp$ for all
$\ell\in\tau\setminus\{j_1\}$. Crucially, $\phi(\ell)\neq\ell$ for every
$\ell\in\tau\setminus\{j_1,j_2\}$ (otherwise $e_\ell$ cancels and forces
$e_{j_1}-e_{j_2}\in U^\perp$, a contradiction). Greedily define
$a_1,\dots,a_r\in\tau\setminus\{j_1,j_2\}$ and $b_t:=\phi(a_t)$ by taking
\[
 a_t := \min\!\Bigl(\tau\setminus\bigl(\{j_1,j_2\}\cup
 \{a_1,b_1,\dots,a_{t-1},b_{t-1}\}\bigr)\Bigr)
\]
for $t=1,\dots,r$. Each $a_t$ is deterministically determined by
$(j_1,j_2,b_1,\dots,b_{t-1})$, so there are at most $m^{r+2}$ choices of
$(j_1,j_2,b_1,\dots,b_r)$. Put
$d_t:=(e_{j_1}-e_{a_t})-(e_{j_2}-e_{b_t})\in H^\perp\cap U^\perp$. For
any nontrivial linear combination $\sum_{t=1}^{t^*}\lambda_t d_t$ with
$\lambda_{t^*}\neq 0$, coordinate $a_{t^*}$ does not appear in
$d_1,\dots,d_{t^*-1}$ (by choice of $a_{t^*}$) and appears with
coefficient $-1$ in $d_{t^*}$ (as $b_{t^*}\neq a_{t^*}$ and
$a_{t^*}\notin\{j_1,j_2\}$); hence $d_1,\dots,d_r$ are linearly
independent in $\F_q^m$ and in $W$. By~\eqref{eq:exact-perp}, Case~B
contributes at most $m^{r+2}q^{-rK}$.
\end{itemize}
For every $h\geq 0$, completing the square gives
$rh-h(h-1)/2\leq\frac12 r^2+\frac12 r+\frac18$. Summing Cases~A and~B
against Lemma~\ref{lem:hull}(1) across $0\leq h\leq h_{\max}$ (noting
$m^{r+2}q^{-rk}\leq q^{2\log_q m-r\delta_0\log_q m}$ and
$\frac12 r^2-r\delta_0\log_q m\leq-\frac38\delta_0^2(\log_q m)^2
+\delta_0\log_q m$) bounds total false-tie probability by
\begin{multline*}
 32(h_{\max}+1)\,q^{-\frac38\delta_0^2(\log_q m)^2+O(\log_q m)}
 + q^{-\Omega(m)}\\
 \leq q^{-\frac14\delta_0^2(\log_q m)^2},
\end{multline*}
which is $m^{-\omega(1)}$ for all sufficiently large $m$.
\end{proof}

Before finishing Theorem~\ref{thm:perm}(2)--(3), we establish a short,
universal Poissonization lemma that determines the exact automorphism
structure and birthday rigidity transition across all diagonal monomial
groups $G_m=H_{\mathrm{diag}}^m\rtimes S_m$ (including $S_m$ for $q=2$,
$B_m$, $U_m(\F_{q^2})$, and full monomial equivalence $\mathrm{Mon}_m(\F_q)$
over any fixed $\F_q$).

\begin{lemma}[Universal Poissonization rigidity and birthday law]
\label{lem:poisson-rigid}
Fix a prime power $q\geq 2$, a subgroup $H_{\mathrm{diag}}\leq\F_q^\times$
of size $h_d:=|H_{\mathrm{diag}}|$, and $\delta>0$. Let
$G_m:=H_{\mathrm{diag}}^m\rtimes S_m$ act on $\F_q^m$ by
$(gx)_{\pi j}=d_j x_j$ (in matrix form $x\mapsto xP_g$, where
$(GP_g)_{:,\pi j}=d_j c_j$) with scalar subgroup
$S(G_m)=H_{\mathrm{diag}}\cdot I_m$, and let $C\leq\F_q^m$ be a random
$n$-dimensional code with $(1+\delta)\log_q m\leq k=\min(n,m-n)\leq
\frac14\sqrt{m/\ln q}$. Write $g^*:=(d^{-1},\pi)\in G_m$ for the
contragredient of $g=(d,\pi)$ (so $(gC)^\perp=g^*(C^\perp)$, with $g^*=g$
for $S_m$ and $B_m$), and set $\tilde g:=g$ if $n\leq m/2$ and
$\tilde g:=g^*$ if $n>m/2$ (note that $\tilde g=g$ also holds when taking
the Hermitian dual $W_{\mathrm{code}}=C^{\perp_H}$ for $U_m(\F_{q^2})$).
For all sufficiently large $m$:
\begin{enumerate}
\item Under either the uniform subspace or uniform systematic model, except
with probability $e^{-\Omega(m)}$, every automorphism
$g=(d,\pi)\in\Aut_{G_m}(C)$ induces
$\tilde g\in\Aut_{G_m}(W_{\mathrm{code}})$ acting on $W_{\mathrm{code}}$ by
a global scalar in $H_{\mathrm{diag}}$ (that is, $AG=GP_{\tilde g}$ holds
with $A\in H_{\mathrm{diag}}\cdot I_k$ for any generator matrix $G$ of
$W_{\mathrm{code}}$). Equivalently,
$\Aut_{G_m}(C)/S(G_m)\cong\Aut_{G_m}(W_{\mathrm{code}})/S(G_m)$ consists
solely of independent $H_{\mathrm{diag}}$-scalings on zero columns (when
$h_d>1$) and $H_{\mathrm{diag}}$-proportional column permutations of
$W_{\mathrm{code}}$.
\item In the uniform subspace model,
\begin{multline}
 \Bigl|\pr\bigl(\Aut_{G_m}(C)=S(G_m)\bigr)
 -\prod_{j=0}^{m-1}\Bigl(1-\frac{\mathbf 1_{h_d>1}+h_d j}{q^k}\Bigr)\Bigr|\\
 = e^{-\Omega(m)},
 \label{eq:univ-birthday}
\end{multline}
and the same holds in the uniform systematic model with error
$O_q(q^{-k/2})$. In particular, at $k=2\log_q m+c_m$ ($c_m=O(1)$),
$\pr(\Aut_{G_m}(C)=S(G_m))=\exp(-\frac{h_d}{2}q^{-c_m})+O_q(m^{-1})$, and
whenever $k=2\log_q m+\omega(1)$ (up to $k\leq\frac14\sqrt{m/\ln q}$),
$\pr(\Aut_{G_m}(C)=S(G_m))=1-o(1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Work first in the uniform subspace model. Because $(gC)^\perp=g^*(C^\perp)$
under Euclidean duality (and $(gC)^{\perp_H}=g(C^{\perp_H})$ under
Hermitian duality for $U_m(\F_{q^2})$), the map $g\mapsto\tilde g$ is an
isomorphism $\Aut_{G_m}(C)\xrightarrow{\sim}\Aut_{G_m}(W_{\mathrm{code}})$
preserving $S(G_m)$, while $W_{\mathrm{code}}$ is uniform in
$\Gr(k,m;\F_q)$. It therefore suffices to analyze
$\tilde g=(\tilde d,\pi)\in\Aut_{G_m}(W_{\mathrm{code}})$. Sample a uniform
unrestricted matrix $G\in\F_q^{k\times m}$ with i.i.d.\ uniform columns
$c_1,\dots,c_m\in\F_q^k$. Since $\pr(\rank G<k)\leq q^{k-m}=q^{-\Omega(m)}$
and conditioned on full rank the row space of $G$ is uniform in
$\Gr(k,m;\F_q)$, working with unrestricted $G$ multiplies event
probabilities by at most~$2$ and adds error $q^{-\Omega(m)}$.

An element $\tilde g=(\tilde d,\pi)\in G_m$ preserves the row space of $G$
if and only if there exists $A\in\GL_k(\F_q)$ with $AG=GP_{\tilde g}$,
i.e., $Ac_{\pi(j)}=\tilde d_j c_j$ for all $j\in[m]$. Partition $\F_q^k$
into $\{0\}$ and the set
$\mathcal O:=(\F_q^k\setminus\{0\})/H_{\mathrm{diag}}$ of
$P=(q^k-1)/h_d$ orbits of size $h_d$, and let $N_0$ and
$(N_L)_{L\in\mathcal O}$ record the column multiplicities of $G$. Existence
of $\tilde g\in\Aut_{G_m}(W_{\mathrm{code}})$ realizing $A$ requires the
multiset $(N_L)$ to be $A$-invariant: $N_{AL}=N_L$ for every
$L\in\mathcal O$.

Fix any $A\in\GL_k(\F_q)\setminus(H_{\mathrm{diag}}\cdot I_k)$, and let
$X\subseteq\mathcal O$ be the set of $H_{\mathrm{diag}}$-orbits \emph{not}
fixed by $A$. We claim that $|X|h_d/q^k\geq 1/2$ for every $q\geq 2$ and
$k\geq 3$:
\begin{itemize}
\item If $A=\lambda I_k$ with $\lambda\in\F_q^\times\setminus H_{\mathrm{diag}}$,
then $A$ fixes no orbit in $\mathcal O$, so $X=\mathcal O$ and
$|X|h_d/q^k=1-q^{-k}\geq 1/2$.
\item If $A$ is non-scalar, an orbit $L=H_{\mathrm{diag}}v$ is fixed by $A$
only if $v$ is an eigenvector of $A$. For $q=2$ ($h_d=1$), the only
possible eigenvalue is $1$, so $|\ker(A-I_k)|\leq 2^{k-1}$ and
$|X|=2^k-|\ker(A-I_k)|\geq 2^{k-1}$. For $q\geq 3$, let $d_1\geq\dots\geq d_r\geq 1$
be the dimensions of the eigenspaces of $A$ over $\F_q$; then
$d_1\leq k-1$ and $\sum_{i=1}^r d_i\leq k$. Because
$(q^{a+1}-1)+(q^{b-1}-1)>(q^a-1)+(q^b-1)$ for all $a\geq b\geq 1$, the
total number of nonzero eigenvectors is maximized at $r=2,d_1=k-1,d_2=1$,
giving at most $q^{k-1}+q-2$ nonzero eigenvectors. Hence
$|X|h_d\geq(q^k-1)-(q^{k-1}+q-2)=(q-1)(q^{k-1}-1)$ and
$|X|h_d/q^k\geq(1-1/q)(1-q^{1-k})\geq 16/27>1/2$.
\end{itemize}

Now replace $(N_0,(N_L)_{L\in\mathcal O})$ by independent Poisson random
variables $\widetilde N_0\sim\mathrm{Poi}(m/q^k)$ and
$\widetilde N_L\sim\mathrm{Poi}(\lambda_H)$ with $\lambda_H:=mh_d/q^k$.
Their sum is $\mathrm{Poi}(m)$, and conditioned on summing to $m$ their
joint distribution is exact; since
$\pr(\mathrm{Poi}(m)=m)=e^{-m}m^m/m!\geq 1/(3\sqrt m)$, Poissonization
costs a factor at most $3\sqrt m$. Decompose $X$ into disjoint $A$-orbits
$O_1,\dots,O_t$, each of size $s_i=|O_i|\geq 2$ with $\sum s_i=|X|$. For
large $m$, $k\geq(1+\delta)\log_q m$ implies
$\lambda_H=mh_d/q^k\leq h_d m^{-\delta}\leq 1/2$,
so on each orbit $O_i$ (using $(r!)^{s_i}\geq r!$ and
$\lambda_H^{s_i}\leq\lambda_H^2\leq\frac{s_i}{4}\lambda_H$),
\begin{align*}
 \pr\bigl(\widetilde N_L\text{ all equal on }O_i\bigr)
 &= e^{-s_i\lambda_H}\sum_{r=0}^\infty\frac{\lambda_H^{s_i r}}{(r!)^{s_i}}\\
 &\leq e^{-s_i\lambda_H+\lambda_H^{s_i}}
 \leq e^{-\frac34 s_i\lambda_H}.
\end{align*}
By independence across orbits,
$\pr(\widetilde N_{AL}=\widetilde N_L\ \forall L\in X)
\leq\exp(-\frac34|X|\lambda_H)\leq e^{-3m/8}$. Summing over all
$|\GL_k(\F_q)|\leq q^{k^2}\leq e^{m/16}$ matrices $A$ (for
$k\leq\frac14\sqrt{m/\ln q}$) bounds the probability of any
$A\in\GL_k(\F_q)\setminus(H_{\mathrm{diag}}\cdot I_k)$ by
$6\sqrt m\,e^{-5m/16}+q^{k-m}=e^{-\Omega(m)}$, proving part~(1) (and
multiplying by~$4$ transfers it to the uniform systematic model).

For part~(2), on the event of part~(1), after absorbing the global scalar
$A=\lambda I_k$ ($\lambda\in H_{\mathrm{diag}}$) into $\tilde g$, an
element $(d',\pi)\in G_m$ fixes $G$ iff $c_{\pi(j)}=d'_j c_j$ for all
$j\in[m]$. When $h_d=1$, a nontrivial solution exists iff two columns of
$G$ coincide; when $h_d>1$, a nontrivial solution exists iff some column
vanishes or two columns lie in the same $H_{\mathrm{diag}}$-orbit. For $m$
i.i.d.\ uniform columns in $\F_q^k$, the probability that no such collision
occurs is exactly $\prod_{j=0}^{m-1}(1-(\mathbf 1_{h_d>1}+h_d j)/q^k)$,
yielding Eq.~\eqref{eq:univ-birthday}. In the uniform systematic model,
$W_{\mathrm{code}}$ has generator $[I_k\mid B]$ when $n\leq m/2$, and
$[-B^{\mathsf T}\mid I_k]$ (or $[-\bar B^{\mathsf T}\mid I_k]$ under
Hermitian duality) when $n>m/2$; in either case $k$ columns are standard
basis vectors (already nonzero and in distinct orbits) and the remaining
$m-k$ columns are i.i.d.\ uniform in $\F_q^k$, so the product starts at
$j=k$, differing from Eq.~\eqref{eq:univ-birthday} by at most
$(k+h_d k(k-1)/2)/q^k=O_q(q^{-k/2})$. Finally, at $k=2\log_q m+c_m$,
$\sum_{j=0}^{m-1}\ln(1-(\mathbf 1_{h_d>1}+h_d j)/q^k)
=-\frac{h_d m(m-1)}{2q^k}+O_q(m^{-1})=-\frac{h_d}{2}q^{-c_m}+O_q(m^{-1})$,
giving the critical-window law and $1-o(1)$ rigidity at
$k=2\log_q m+\omega(1)$. Moreover, the exact same proof holds uniformly
over all prime powers $q=q(m)\geq 2$ whenever $\omega(\log m)=k\leq
\lceil\log_q m\rceil^2$: then $k^2\ln q=O((\ln m)^4)\ll m/16$ and
$\lambda_H=mh_d/q^k\leq mq^{1-k}\leq m2^{1-k}=m^{-\omega(1)}$, so
$\pr(\Aut_{G_m}(C)\neq S(G_m))\leq e^{-\Omega(m)}+m^2 2^{1-k}=m^{-\omega(1)}$
uniformly in $q\geq 2$ (under both models).
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:perm}(2)--(3).}
For $k>\lceil\log_q m\rceil^2$, the single-stage analysis above already
gives negligible failure $m^{-\omega(1)}$ for $R(C)$,
$\widehat{\Aut}(C)=\Aut_{S_m}(C)=\{\mathrm{id}\}$, and $\ell_C$ across
all fixed $q\geq 2$ (by Lemma~\ref{lem:good}). For
$(1+\delta)\log_q m\leq k\leq\lceil\log_q m\rceil^2$ (with
$\delta_0:=\min(\delta,1)$), bad hulls ($h>h_{\max}=\lfloor(\log_q m)^{2/3}\rfloor$)
occur with negligible probability $m^{-\omega(1)}$, and for every good
$H$ ($h\leq h_{\max}$) we have $s=O(\log\log m)$. Set
$c_0:=\lfloor(\log_2 m)^{1/3}\rfloor$ (so $c_0\leq\lceil\log_2 m\rceil$
and $c_0 s=O((\log m)^{1/3}\log\log m)\ll K$ for large $m$).
\begin{itemize}
\item \emph{Case $q\geq 3$ ($s_0=\varnothing$ with fallback
$a_1,\dots,a_c\in U_{\mathrm{uniq}}$ via $H_3$):} All candidates fail only
if one of the following occurs:
\begin{enumerate}
\item $|U_{\mathrm{uniq}}|<c_0$: by Lemma~\ref{lem:hist-seed} (with
$s_{\mathrm{pair}}:=c_0$ and $N_0=|Z|=m^{1-o(1)}$), summed over
$h\leq h_{\max}$ using $c_0 h-h(h-1)/2\leq\frac12 c_0^2+\frac12 c_0+\frac18$,
this has probability at most
\begin{multline*}
 O(h_{\max})\,q^{c_0\log_q m+12c_0^2+\frac12 c_0^2-c_0 k+O(c_0)}\\
 + m^{-3c_0+o(c_0)} + 2^{-\Omega(m^{1-o(1)})}
 = m^{-\omega(1)};
\end{multline*}
\item some $a\in Z$ fails Stage~2 after an independent Stage~1: unioning
Lemma~\ref{lem:cubic-span} over all $|Z|\leq m$ seeds gives
$m\cdot q^{-K\log_2(K+2)}=m^{-\omega(1)}$;
\item Stage~3 produces a false tie: $m^{-\omega(1)}$ by
Lemma~\ref{lem:greedy-sep}; or
\item there exist $c_0$ distinct coordinates $b_1,\dots,b_{c_0}\in Z$
($\leq m^{c_0}$ choices) that \emph{all} fail Stage-1 list independence
under Eq.~\eqref{eq:rec0-fb}.
\end{enumerate}
To bound~(4), fix $\{b_1,\dots,b_{c_0}\}\subseteq Z$ and run the $c_0$
Stage-1 transcripts sequentially in the joint framework of
Lemma~\ref{lem:hist-seed} from $A=B=\{0\}$ ($a=b=0$) with reserved set
$S_0=\{e_{b_1},\dots,e_{b_{c_0}}\}\cup(\{\one\}\text{ if char.~}2)$,
stopping each seed $b_r$ at its first dependent output $u_t^{(b_r)}\in A$
($1\leq t\leq s$). Always $a\leq b\leq c_0 s\ll K$, and each Subcase-C
step $(a,b)\to(a,b+1)$ has branching ratio at most
$q^{2a-K}\leq q^{2c_0 s-K}$, giving per-seed factor
$s\,q^{2c_0 s-K}\ll 1$. Total node weight reaching any global abort is
thus at most~$2$, and global aborts contribute $q^{-\Omega(m^{1-o(1)})}$.
Multiplying across $r=1,\dots,c_0$, multiplying by $8m^{c_0}$, and summing
over $h\leq h_{\max}$ bounds~(4) by
\begin{multline*}
 O(h_{\max})\,q^{c_0\log_q m+2c_0^2 s+\frac12 c_0^2-c_0 k+O(c_0\log s)}\\
 + q^{-\Omega(m^{1-o(1)})}
 = m^{-\omega(1)}
\end{multline*}
(since $c_0\delta_0\log_q m=\Omega(\delta_0(\log m)^{4/3})\gg c_0^2 s
=O((\log m)^{2/3}\log\log m)$). Combining~(1)--(4) yields negligible
failure $m^{-\omega(1)}$ for every fixed $q\geq 3$.
\item \emph{Case $q=2$ ($c\leq\lceil\log_2 m\rceil$ canonical candidates
$a_1,\dots,a_c\in U_{\mathrm{uniq}}$ via $H_4$):} All $c$ candidates fail
only if one of the following occurs:
\begin{enumerate}
\item $u_1\in\mathcal B_0\cup\mathcal B_1\cup\mathcal B_2$ from
Lemma~\ref{lem:f2-seed}, which has probability at most
$4\cdot 2^{-K}+2^{-\Omega(m)}+2^{-\Omega(|Z|)}$ given $E_H$, summing over
$h\leq h_{\max}$ to $O(2^{-k})+m^{-\omega(1)}$;
\item $|U_{\mathrm{uniq}}|<c_0$, which by Lemma~\ref{lem:f2-seed} (with
$s_{\mathrm{pair}}:=c_0=\lfloor(\log_2 m)^{1/3}\rfloor$ and
$|Z|=m^{1-o(1)}$) sums over $h\leq h_{\max}$ to
$O(2^{-k})+m^{-\omega(1)}$;
\item some $a\in Z$ fails Stage~2 after an independent Stage~1, which by
Lemma~\ref{lem:cubic-span} unioned over $|Z|\leq m$ gives failure at most
$m\cdot 2^{-K\log_2(K+2)}=m^{-\omega(1)}$;
\item Stage~3 produces a false tie, which occurs with probability
$m^{-\omega(1)}$ by Lemma~\ref{lem:greedy-sep}; or
\item $u_1\notin\mathcal B_0\cup\mathcal B_1\cup\mathcal B_2$ and there
exist $c_0$ distinct coordinates $b_1,\dots,b_{c_0}\in Z$ ($\leq m^{c_0}$
choices) that \emph{all} fail Stage-1 list independence.
\end{enumerate}
Bounding~(5) identically to~(4) above from $A=\spn\{u_1\}$,
$B=\spn\{\one_Z+u_1\}$ ($a=b=1$) with $S_0=\{e_{b_1},\dots,e_{b_{c_0}}\}
\cup(\{\one\}\text{ if }\one_Z\not\equiv\one\pmod H)$---where
$u_1\notin\mathcal B_0\cup\mathcal B_1\cup\mathcal B_2$ ensures
$u_1\notin\spn(\one_Z,S_0)$ in $W$, so root list independence holds and
every seed fails at some $t\in\{2,\dots,s\}$---gives
\begin{multline*}
 O(h_{\max})\,2^{c_0\log_2 m+2c_0^2 s+\frac12 c_0^2-c_0 k+O(c_0\log s)}\\
 + 2^{-\Omega(m^{1-o(1)})}
 = m^{-\omega(1)}.
\end{multline*}
Combining (1)--(5) yields total failure $O(2^{-k})+m^{-\omega(1)}$ for
$q=2$.
\end{itemize}
By Lemma~\ref{lem:twostage-good}, this proves part~(2) for every fixed
$q\geq 2$ (including exact $\widehat{\Aut}(C)=\Aut_{S_m}(C)$ and the
identical bound on the joint event that $\Aut_{S_m}(C)=\{\mathrm{id}\}$
yet $\ell_C$ fails).

For part~(3), applying Lemma~\ref{lem:poisson-rigid} with
$H_{\mathrm{diag}}=\{1\}$ ($h_d=1$) immediately yields
Eq.~\eqref{eq:birthday-law} and the critical-window law
$\exp(-\frac12 q^{-c_m})+O_q(m^{-1})$ for every fixed $q\geq 2$ (including
$q=2$). Since the joint event that $\Aut_{S_m}(C)=\{\mathrm{id}\}$ yet
$\ell_C$ fails has probability $m^{-\omega(1)}$ for $q\geq 3$ and
$O(m^{-2})$ for $q=2$ at $k=2\log_q m+O(1)$, the algorithm canonically
labels $1-m^{-\omega(1)}$ of all rigid codes inside the critical window
for every $q\geq 3$ (and $1-O(m^{-2})$ for $q=2$). Finally, whenever
$k=2\log_q m+\omega(1)$, rigidity and canonical labeling hold with
probability $1-o(1)$ by Lemma~\ref{lem:poisson-rigid} for
$k\leq\frac14\sqrt{m/\ln q}$ and by the zero-seed single-stage analysis
above (Lemma~\ref{lem:good}, automatic rigidity for all $q\geq 2$) for
$k>\frac14\sqrt{m/\ln q}$. Transfer of failure bounds from the uniform
subspace model to the uniform systematic model follows throughout by the
factor-$4$ information-set conditioning of Eq.~\eqref{eq:binom}
($q^{n(m-n)}/\gb{m}{n}\geq 1/4$), while Eq.~\eqref{eq:birthday-law} in the
uniform systematic model is established directly in
Lemma~\ref{lem:poisson-rigid}(2).

\section{Growing fields: empty-seed obstruction and Schur-power hull
extension}\label{sec:growing}

The base $Z$-seeded algorithm of Section~\ref{sec:alg} fails with
probability $O(m^{-1/4})$ uniformly over arbitrary varying fields $q=q(m)$
when $k=\omega(\log m)$. Can the failure probability of the base algorithm
itself be made negligible uniformly in $q$? In
Section~\ref{sec:obstruction} we show that the answer is no: over growing
fields, the hull-zero set $Z$ can itself be empty with inverse-polynomial
probability. In Section~\ref{sec:schur} we overcome this obstruction
completely---in fixed cubic time $O(m^3)$ with zero seeds---by extending
the hull to a nondegenerate Schur-power subspace $K_r=H+H^{\star r}$,
completing Theorem~\ref{thm:perm}(1).

\subsection{The empty-seed obstruction at \texorpdfstring{$q=m^2$}{q = m2}}\label{sec:obstruction}

\begin{proposition}[Empty-seed obstruction]\label{prop:obstruction}
Let $m=2^t$, $q=m^2$, and $n=k=m/2$. Under both the uniform subspace and
uniform systematic models, $\pr(Z=\varnothing)=\Omega(m^{-2})$. In
particular, the base $Z$-seeded algorithm of Section~\ref{sec:alg} fails
with probability $\Omega(m^{-2})$.
\end{proposition}

\begin{proof}
In characteristic~$2$, the isotropic vectors form the hyperplane
$\one^\perp$. Removing vectors with a zero coordinate and excluding
$\spn\{\one\}$, the number of full-support isotropic lines $H$ is at least
\[
 \frac{q^{m-1}-mq^{m-2}}{q-1}-1=\Omega(q^{m-2}).
\]
For each such $H$, Eqs.~\eqref{eq:binom} and~\eqref{eq:extension} give
$\pr(E_H)\geq q^{-(m-1)}/4$. In $W=H^\perp/H$ ($\dim W=M=m-2$), the image
of $\one$ is nonzero, so the isotropic vectors again form a hyperplane of
$O(q^{M-2})$ lines. Each isotropic line in $W$ lies in $U\cap U^\perp$ with
probability at most $4q^{-(M-1)}$ by~\eqref{eq:extension}, so conditioned on
$E_H$, the hull is \emph{exactly} $H$ with probability $1-O(1/q)$. Because
exact-hull events are disjoint, summing over full-support isotropic lines
$H$ gives $\pr(Z=\varnothing)=\Omega(q^{-1})=\Omega(m^{-2})$.

For the systematic model, let $D$ be the span of the last $m-k$ coordinate
vectors. Since $H$ has full support, $D\cap H^\perp$ has dimension
$m-k-1=M-K$ and injects into $W$. Conditioned on $E_H$, the first $k$
coordinates form an information set precisely when $U$ intersects this
image trivially. Each of its $(q^{M-K}-1)/(q-1)$ lines lies in $U$ with
probability $(q^K-1)/(q^M-1)$, so a union bound gives probability $O(1/q)$
of a nontrivial intersection. Intersecting the exact-hull event with the
information-set event before summing yields the same $\Omega(m^{-2})$ lower
bound.
\end{proof}

\subsection{Uniform-in-\texorpdfstring{$q$}{q} negligible failure in fixed
cubic time via Schur-power hull extension}\label{sec:schur}

The obstruction in Proposition~\ref{prop:obstruction} arises solely from
restricting queries to the hull-zero set $Z$. Rather than searching over
information sets of $H$ (which costs $O(m^{h+3})$), we embed $H$
\emph{canonically and with zero seeds} into a basis-independent,
$S_m$-equivariant Schur-power extension $K_r=H+H^{\star r}$ until the
enlarged subspace becomes nondegenerate.

For any subspace $H\leq\F_q^m$ and integer $r\geq 2$, define its $r$-th
\emph{Schur power}
\[
 H^{\star r} := \spn_{\F_q}\{h_1\circ h_2\circ\dots\circ h_r :
 h_1,\dots,h_r\in H\},
\]
and set $K_r:=H+H^{\star r}\leq\F_q^m$. Clearly $K_r$ is basis
independent and $S_m$-equivariant ($\pi(K_r)=(\pi H)+(\pi H)^{\star r}$).
If $B_H\in\F_q^{h\times m}$ is any basis matrix of $H$ with rows
$v_1,\dots,v_h$, then $K_r$ is spanned by the
$d_r:=h+\binom{h+r-1}{r}$ vectors $\{v_1,\dots,v_h\}\cup
\{v_1^{\circ\beta_1}\circ\dots\circ v_h^{\circ\beta_h}:|\beta|=r\}$.
Whereas Cascudo, Cramer, Mirandola, and Z\'emor~\cite{CCMZ} showed that the
square of a random code of dimension $\Omega(\sqrt m)$ fills the entire
ambient space $\F_q^m$, our Schur-power hull extension operates in the
complementary ultra-sparse regime $h\leq h_0(m)=o(\ln\ln m)$: here $K_r$
remains tiny ($d_r\leq(\ln m)^{1/2+o(1)}\ll\sqrt m$), yet already
becomes nondegenerate with probability $1-m^{-\omega(1)}$ uniformly over
$q\geq q_*(m)$.
Whenever $K:=K_r$ satisfies $K\cap K^\perp=\{0\}$, the orthogonal projector
$P:=P_{K^\perp}=I_m-P_K:\F_q^m\to K^\perp$ is uniquely defined,
basis independent, and $S_m$-equivariant. Because $H\subseteq K$, we
have $K^\perp\subseteq H^\perp$ and $H\subseteq\ker P$, so
\begin{equation}
 \Phi_K(u+H) := Pu \in K^\perp \subseteq \F_q^m
 \label{eq:PhiK}
\end{equation}
is a well-defined, $S_m$-equivariant, surjective linear map
$\Phi_K:W\to K^\perp$ (as $P|_{K^\perp}=I_{K^\perp}$), satisfying
$\langle\Phi_K(u),y\rangle=\langle u,Py\rangle$ for every $u\in W$ and
$y\in\F_q^m$.

\paragraph{Zero-seed Schur-power hull-extension algorithm ($q\geq 3$).}
If $h=0$, or if $|Z|\geq\sqrt m/2$ and every nonempty nonzero hull type has
size at least $\sqrt m/2$, run the base $O(m^3)$ zero-seed algorithm of
Section~\ref{sec:alg}. Otherwise ($h\geq 1$):
\begin{enumerate}
\item Set $D(m):=\max\{2,\lceil(\ln\ln m)^2\rceil+2\}$. Define the degree
list $\mathcal R(m,q)$ as follows:
\begin{itemize}
\item In characteristic~$2$ (even $q\geq 4$):
$\mathcal R(m,q):=\{2,4,6\}\cup\{r_t:=8t+2:1\leq t\leq D(m)\}$.
\item In odd characteristic $p\geq 3$: $\mathcal R(m,q):=\{r_1,\dots,r_{D(m)}\}$,
the first $D(m)$ even integers $r\geq 2$ with $p\nmid r$ and $p\nmid(r+1)$
(for $B_m$ in Section~\ref{sec:signed}, we use instead the odd degree list
$\mathcal R_{\mathrm{odd}}(m,q)$, consisting of $\{3,5,7\}$ if $p$-free
followed by the first $D(m)$ integers $r\geq 3$ with $r\equiv 3\pmod 4$,
$p\nmid r$, and $p\nmid(r+1)$).
\end{itemize}
\item Iterate through $r\in\mathcal R(m,q)$ in order. If
$h+\binom{h+r-1}{r}>\sqrt m$, stop and declare failure. Otherwise compute a
basis $B_K$ of $K_r=H+H^{\star r}$ (via RREF of its $d_r$ generators) and
test whether $G_K=B_K B_K^{\mathsf T}$ is invertible. Take the \emph{first}
$r\in\mathcal R(m,q)$ with $G_K$ invertible (declare failure if none exists),
and denote this nondegenerate subspace locally by $K:=K_r$ (reserving
$K_{\dim}:=k-h=\dim U$ in this section to avoid ambiguity) with projector
$P:=I_m-B_K^{\mathsf T}G_K^{-1}B_K$.
\item Set $T:=\min\{\lceil\log_2 m\rceil^2,\lfloor\log_q m+k/4\rfloor\}$
(if $T<2$, declare failure), and run
the zero-seed $K^\perp$-relativized recursion inside $W=H^\perp/H$:
\begin{align}
 x_1 &= P(\one),\qquad x_2 = P\bigl(\Phi_K(u_1)^{\circ 2}\bigr),\nonumber\\
 x_i &= P\bigl(\Phi_K(u_{i-2})\circ\Phi_K(u_{i-1})\bigr)
 \quad (3\leq i\leq T),
 \label{eq:schur-rec}
\end{align}
with $u_i=P_U(x_i)\in W$.
\item Assign to \emph{every} coordinate $j\in[m]$ the vertex signature
$L_K(j):=\bigl(\Phi_K(u_1)_j,\dots,\Phi_K(u_T)_j\bigr)\in\F_q^T$. If all
$m$ signatures are pairwise distinct, sort $[m]$ by $L_K(j)$ to output the
canonical RREF $R(C)$, $\widehat{\Aut}(C):=\{\mathrm{id}\}$ (certifying
$\Aut_{S_m}(C)=\{\mathrm{id}\}$ automatically), and the canonical labeling
$\ell_C$; otherwise declare failure.
\end{enumerate}

\paragraph{Worst-case running time.}
For each $r\in\mathcal R(m,q)$ with $d_r\leq\sqrt m$, forming the
$d_r\times m$ generator matrix of $K_r$, reducing it to a basis $B_K$, and
computing and inverting $G_K=B_K B_K^{\mathsf T}$ costs
$O(d_r^2 m+d_r^3)=O(m^2)$ field operations; across $|\mathcal R(m,q)|
=O((\ln\ln m)^2)$ trials this totals $O(m^2(\ln\ln m)^2)=o(m^3)$. Applying
$P(y)=y-B_K^{\mathsf T}(G_K^{-1}(B_K y))$ takes $O(d_K m)=O(m^{3/2})$
operations per step, running $T\leq\lceil\log_2 m\rceil^2$ projections via
$P_U$ takes $O(Tm^2)=o(m^3)$, and the final RREF takes $O(m^3)$. Hence the
entire algorithm runs in deterministic worst-case time $O(m^3)$ with zero
seeds.

To prove uniform-in-$q$ negligible failure, we first establish an
elementary multivariate uniformity lemma for free monomial sums over
$\F_q^h$ using only the one-variable Weil bound.

\begin{lemma}[Multivariate free-monomial uniformity]\label{lem:freemonomial}
Let $\F_q$ have characteristic $p\geq 2$, let $h\geq 1$ and $1\leq B<q$,
and define the set of $p$-free multi-indices
\begin{multline*}
 \Gamma_{\mathrm{free}} := \bigl\{\gamma\in\{0,\dots,B\}^h :
 1\leq|\gamma|\leq B,\\
 \exists\, i\in[h]\text{ with }p\nmid\gamma_i\bigr\},
\end{multline*}
of size $N:=|\Gamma_{\mathrm{free}}|\leq\binom{B+h}{h}$. For a uniformly
random matrix $B_0\in\F_q^{h\times m}$ with columns $c_1,\dots,c_m\in\F_q^h$,
define the moment vector $S(B_0):=\bigl(\sum_{j=1}^m c_j^\gamma\bigr)_{\gamma\in\Gamma_{\mathrm{free}}}\in\F_q^{\Gamma_{\mathrm{free}}}$.
Then for every subset $E\subseteq\F_q^{\Gamma_{\mathrm{free}}}$,
\begin{equation}
 \pr_{B_0}\bigl(S(B_0)\in E\bigr)
 \leq \frac{|E|}{q^N} + q^N\Bigl(\frac{2B}{\sqrt q}\Bigr)^m.
 \label{eq:freemonomial}
\end{equation}
\end{lemma}

\begin{proof}
Let $\psi(z):=\exp\bigl(2\pi i\tr_{\F_q/\F_p}(z)/p\bigr)$ be the canonical
additive character of $\F_q$, which satisfies $\psi(z^p)=\psi(z)$ for all
$z\in\F_q$. For any nonzero frequency
$a=(a_\gamma)_{\gamma\in\Gamma_{\mathrm{free}}}\in\F_q^{\Gamma_{\mathrm{free}}}\setminus\{0\}$,
independence of the columns $c_1,\dots,c_m$ gives
\[
 \E_{B_0}\!\Bigl[\psi\!\Bigl(\sum_{\gamma\in\Gamma_{\mathrm{free}}}a_\gamma S_\gamma(B_0)\Bigr)\Bigr]
 =\bigl(\E_{c\in\F_q^h}[\psi(P(c))]\bigr)^m,
\]
where $P(c):=\sum_{\gamma\in\Gamma_{\mathrm{free}}}a_\gamma c^\gamma$.
Because every individual exponent is at most $B<q$, $P$ is a nonzero
polynomial of degree $d=\deg(P)\in\{1,\dots,B\}$. Write
$P=P_d+P_{d-1}+\dots+P_1$ into homogeneous parts ($P_d\neq 0$). Averaging
over random affine lines $c=u+tv$ ($u,v\in\F_q^h$, $t\in\F_q$ uniform and
independent) gives
$|\E_c[\psi(P(c))]|\leq\E_{u,v}\bigl|\E_{t\in\F_q}[\psi(g_{u,v}(t))]\bigr|$,
where $g_{u,v}(t):=P(u+tv)\in\F_q[t]$. For fixed $(u,v)$, repeatedly apply
the character-preserving Frobenius reduction $ct^{pm}\mapsto c^{1/p}t^m$
(with $c^{1/p}=c^{q/p}\in\F_q$) to all $p$-divisible positive powers of
$t$, and drop the constant term, obtaining a reduced polynomial
$\widetilde g_{u,v}(t)$ of degree $d'\leq d$ whose every nonzero monomial
has exponent not divisible by $p$. Whenever $\widetilde g_{u,v}\neq 0$,
Weil's theorem on additive character sums~\cite[Theorem~5.38]{LN} gives
$|\E_t[\psi(g_{u,v}(t))]|=|\E_t[\psi(\widetilde g_{u,v}(t))]|\leq(d'-1)/\sqrt q$.
We examine three cases for $(p,d)$:
\begin{itemize}
\item \emph{$p\nmid d$:} The $t^d$ coefficient of $g_{u,v}$ is $P_d(v)$,
which is untouched by Frobenius reduction and receives no contribution from
lower powers. By Schwartz--Zippel~\cite{Schwartz}, $\pr_v(P_d(v)=0)\leq d/q$,
yielding $|\E_c[\psi(P(c))]|\leq d/q+(d-1)/\sqrt q\leq 2B/\sqrt q$.
\item \emph{$p\mid d$ and $(p,d)\neq(2,2)$:} Then $d\geq 3$, $d/p\leq d-2$,
and $p\nmid(d-1)$. Hence no term reduces onto $t^{d-1}$, so the $t^{d-1}$
coefficient of $\widetilde g_{u,v}$ equals
$C_{d-1}(u,v):=\sum_{i=1}^h u_i\,\partial_i P_d(v)+P_{d-1}(v)$. Picking
any $\gamma\in\Gamma_{\mathrm{free}}$ in $P_d$ with $a_\gamma\neq 0$, some
coordinate satisfies $p\nmid\gamma_i$, so $\partial_i P_d\neq 0$ and
$C_{d-1}$ is a nonzero polynomial of degree $d$ in $(u,v)$. By
Schwartz--Zippel, $\pr_{u,v}(C_{d-1}=0)\leq d/q$, giving
$|\E_c[\psi(P(c))]|\leq d/q+(d-2)/\sqrt q\leq 2B/\sqrt q$.
\item \emph{$(p,d)=(2,2)$:} Reducing $P_2(v)t^2\mapsto P_2(v)^{1/2}t$
makes $\widetilde g_{u,v}(t)=C_1(u,v)t$ linear with
$C_1(u,v):=P_2(v)^{1/2}+\sum_{i=1}^h u_i\,\partial_i P_2(v)+P_1(v)$.
Because $\Gamma_{\mathrm{free}}$ excludes pure squares $c_i^2$ in
characteristic~$2$, $P_2$ contains a cross term $a_{ij}c_i c_j$
($i\neq j$, $a_{ij}\neq 0$), so $\partial_i P_2(v)$ is a nonzero linear
form. Thus $\pr_v(\partial_i P_2(v)=0)=1/q$, and conditioned on
$\partial_i P_2(v)\neq 0$, $C_1(u,v)$ is nonconstant affine linear in
$u_i$, vanishing with probability $1/q$. When $C_1(u,v)\neq 0$,
$\E_t[\psi(C_1(u,v)t)]=0$ identically, giving
$|\E_c[\psi(P(c))]|\leq 2/q\leq 2B/\sqrt q$.
\end{itemize}
By Fourier inversion on $\F_q^{\Gamma_{\mathrm{free}}}$,
\begin{align*}
 &\pr_{B_0}\bigl(S(B_0)=y\bigr)\\
 &\quad=\frac{1}{q^N}\sum_{a\in\F_q^{\Gamma_{\mathrm{free}}}}
 \psi(-a\cdot y)\,\E_{B_0}[\psi(a\cdot S(B_0))]\\
 &\quad\leq\frac{1}{q^N}+\Bigl(\frac{2B}{\sqrt q}\Bigr)^m
\end{align*}
for every $y\in\F_q^{\Gamma_{\mathrm{free}}}$. Summing over $y\in E$
yields~\eqref{eq:freemonomial}.
\end{proof}

\begin{lemma}[Nondegeneracy and low-weight exclusion for $K_r$]
\label{lem:schur-nondeg}
Set $h_0(m):=\bigl\lfloor\frac{\ln\ln m}{4\ln\ln\ln m}\bigr\rfloor$,
$q_*(m):=m^{1/(2h_0(m)+2)}$, and $D(m):=\lceil(\ln\ln m)^2\rceil+2$.
Suppose $q\geq q_*(m)$ and $1\leq h\leq h_0(m)$, and let
$B_0\in\F_q^{h\times m}$ be uniform with rows $v_1,\dots,v_h$. For each
$r$ in either $\mathcal R(m,q)$ or (in odd characteristic)
$\mathcal R_{\mathrm{odd}}(m,q)$, let $M_r$ be the $d_r\times m$ matrix of
the $d_r=h+\binom{h+r-1}{r}$ generators of $K_r(B_0)=H+H^{\star r}$. Then
for all sufficiently large $m$ (uniformly in $q\geq q_*(m)$):
\begin{enumerate}
\item $d_r\leq(\ln m)^{1/2+o(1)}\ll\sqrt m$ for all $r$ in the list,
and $\pr_{B_0}\bigl(\det(M_{r_t}M_{r_t}^{\mathsf T})=0\text{ for all }
1\leq t\leq D(m)\bigr)\leq q_*^{-D(m)/2}+q^{-m/6}=m^{-\omega(1)}$ (the
small leading degrees $\{2,4,6\}$ or $\{3,5,7\}$ are extra early trials
that can only reduce failure; the nondegeneracy guarantee uses only the
disjoint subfamily $r_1,\dots,r_{D(m)}$).
\item Except with probability $q^{-\Omega(m)}$, for every $r$ in the list,
the subspace $K_r(B_0)$ contains no nonzero vector of Hamming weight
$\leq\lfloor\log_2 m\rfloor$ and no vector of the form
$\one+c(e_{j_1}-e_{j_2})$ ($c\in\F_q$, $j_1\neq j_2$).
\end{enumerate}
\end{lemma}

\begin{proof}
In odd characteristic $p\geq 3$, among the first $3D$ even positive
integers $\{2,4,\dots,6D\}$ (resp.\ the first $3D$ integers
$r\equiv 3\pmod 4$, $\{3,7,\dots,12D-1\}$) at most $\lceil 3D/p\rceil$ are
divisible by $p$ and at most $\lceil 3D/p\rceil$ satisfy
$r\equiv -1\pmod p$, excluding at most $2D$ values ($D\geq 3$). Thus
$r_D\leq 12D$ in odd characteristic, and $r_D=8D+2$ in characteristic~$2$.
Putting $B:=2r_D\leq 24D=O((\ln\ln m)^2)$, we have
$2B\leq q_*^{1/6}\leq q^{1/6}$ for large $m$, and both $d_r$ and
$N=|\Gamma_{\mathrm{free}}|$ satisfy
\begin{align*}
 \max(d_r,N) &\leq \binom{B+h}{h}\\
 &\leq (B+h_0)^{h_0} = (\ln m)^{1/2+o(1)} \ll \sqrt m.
\end{align*}

\emph{Part~1:} Write the $d_{r_t}\times d_{r_t}$ Gram matrix as
\[
 G_t^{\mathrm{gen}} := M_{r_t}M_{r_t}^{\mathsf T}
 = \begin{pmatrix} G_H & A_t \\ A_t^{\mathsf T} & C_t \end{pmatrix},
\]
where $(G_H)_{i,i'}=S_{e_i+e_{i'}}$, $(A_t)_{i,\beta}=S_{e_i+\beta}$, and
$(C_t)_{\beta,\beta'}=S_{\beta+\beta'}$ ($|\beta|=|\beta'|=r_t$). We
check that the reduced $p$-free variables entering $G_H$ and each
$(A_t,C_t)$ ($1\leq t\leq D$) occupy \emph{pairwise disjoint} subsets
$\Gamma_0,\Gamma_1^A,\Gamma_1^C,\dots,\Gamma_D^A,\Gamma_D^C\subseteq
\Gamma_{\mathrm{free}}$:
\begin{itemize}
\item \emph{Odd characteristic $p\geq 3$ ($\mathcal R(m,q)$):} $G_H$ has
degree~$2$; $A_t$ has odd degree $r_t+1$ with $p\nmid(r_t+1)$; $C_t$ has
even degree $2r_t\geq 4$ with $p\nmid 2r_t$. Since
$p\nmid|\gamma|\implies\gamma\in\Gamma_{\mathrm{free}}$, all degrees are
pairwise distinct across $G_H$, $A_1,\dots,A_D$, and $C_1,\dots,C_D$.
\item \emph{Odd characteristic $p\geq 3$ ($\mathcal R_{\mathrm{odd}}(m,q)$,
$r_t\equiv 3\pmod 4$):} $G_H$ has degree~$2$; $A_t$ has degree
$r_t+1\equiv 0\pmod 4$ ($\geq 4$, $p\nmid(r_t+1)$); $C_t$ has degree
$2r_t\equiv 2\pmod 4$ ($\geq 6$, $p\nmid 2r_t$). Again all degrees are
pairwise distinct and strictly increasing in $t$.
\item \emph{Characteristic~$2$ ($r_t=8t+2$, $t\geq 1$):} Reducing
$S_{2^e\tilde\gamma}=(S_{\tilde\gamma})^{2^e}$ via Frobenius linearity in
characteristic~$2$, $G_H$ depends only on degrees $\{1,2\}$; every entry
of $A_t$ has odd degree $8t+3\equiv 3\pmod 8$ ($\geq 11$); every entry of
$C_t$ has total degree $16t+4=4(4t+1)$ with $2$-adic valuation $2$, hence
reduces by dividing by $2^e$ ($e\in\{0,1,2\}$) to a $2$-free multi-index
$\tilde\gamma\in\Gamma_{\mathrm{free}}$ of degree $16t+4\equiv 4\pmod 8$,
$8t+2\equiv 2\pmod 8$ ($\geq 10$), or $4t+1\equiv 1\pmod 4$ ($\geq 5$).
All four families strictly exceed $2$ and occupy pairwise disjoint residue
sets modulo~$8$ ($\{3\}$, $\{4\}$, $\{2\}$, and $\{1,5\}$), each strictly
increasing in $t\geq 1$.
\end{itemize}
In every characteristic, $\det(G_t^{\mathrm{gen}})$ is a polynomial of
total degree at most $4d_{r_t}$ in the independent indeterminates
$\{X_{\tilde\gamma}:\tilde\gamma\in\Gamma_t^A\cup\Gamma_t^C\}$ (with
coefficients depending on $G_H$).

We construct an explicit nonvanishing witness for $\det(G_t^{\mathrm{gen}})$
that works for \emph{every} fixed matrix $G_H$. Order the $d'_t$ degree-$r_t$
monomials ($d'_t=\binom{h+r_t-1}{r_t}$) with the $h$ pure powers
$r_t e_1,\dots,r_t e_h$ placed first and the $m_{\mathrm{mix}}:=d'_t-h$
mixed monomials placed last.
\begin{itemize}
\item On $\Gamma_t^A$: set $X_{(r_t+1)e_i}:=\lambda$ ($1\leq i\leq h$) and
$X_\gamma:=0$ for all non-pure $\gamma\in\Gamma_t^A$. Since $r_t\geq 2$,
$e_i+\beta=(r_t+1)e_{i'}$ holds if and only if $i=i'$ and $\beta=r_t e_i$,
so $A_t=[\lambda I_h\mid 0]$.
\item On $\Gamma_t^C$: since $r_t<q$, the degree-$r_t$ monomials
$\{c^\beta:|\beta|=r_t\}$ are linearly independent functions on $\F_q^h$,
so we may choose $m_{\mathrm{mix}}$ points
$z_1,\dots,z_{m_{\mathrm{mix}}}\in\F_q^h$ whose mixed-monomial evaluation
matrix $V_{\mathrm{mix}}:=(z_\ell^\beta)_{\beta\text{ mixed},\,\ell}$ is
invertible (vacuously for $h=1$, where $m_{\mathrm{mix}}=0$). Setting
$X_{\tilde\gamma}:=\sum_{\ell=1}^{m_{\mathrm{mix}}}z_\ell^{\tilde\gamma}$
for all $\tilde\gamma\in\Gamma_t^C$ automatically respects every
characteristic-$2$ Frobenius power
$(X_{\tilde\gamma})^{2^e}=\sum_\ell z_\ell^{2^e\tilde\gamma}$, giving
bottom-right block $C_t^{\mathrm{mix}}=V_{\mathrm{mix}}V_{\mathrm{mix}}^{\mathsf T}$
with $\det(C_t^{\mathrm{mix}})=\det(V_{\mathrm{mix}})^2\neq 0$.
\end{itemize}
In the Leibniz expansion of
\[
 \det\begin{pmatrix} G_H & \lambda I_h & 0 \\
 \lambda I_h & C_t^{\mathrm{pure}} & C_t^{\mathrm{pm}} \\
 0 & (C_t^{\mathrm{pm}})^{\mathsf T} & C_t^{\mathrm{mix}} \end{pmatrix},
\]
the coefficient of $\lambda^{2h}$ is
$(-1)^h\det(C_t^{\mathrm{mix}})$, which equals
$(-1)^h\det(V_{\mathrm{mix}})^2\neq 0$ independently of $G_H$. Hence
$\det(G_t^{\mathrm{gen}})$ is a nonzero polynomial of degree at most
$4d_{r_t}$ in $\Gamma_t^A\cup\Gamma_t^C$ for every fixed $G_H$. For
uniform $X\in\F_q^{\Gamma_{\mathrm{free}}}$, conditioning on $\Gamma_0$
makes the $D$ events $\{\det G_t^{\mathrm{gen}}(X)=0\}$ mutually
independent, each of probability at most
$4d_{r_t}/q\leq 4d_{r_D}/q\leq q^{-1/2}$ by Schwartz--Zippel~\cite{Schwartz}.
Applying Lemma~\ref{lem:freemonomial} with $2B\leq q^{1/6}$ and
$N\leq m/6$ gives
\begin{align*}
 \pr_{B_0}\bigl(\det G_t^{\mathrm{gen}}=0\ \forall t\bigr)
 &\leq q^{-D/2} + q^{N-m/2}(2B)^m\\
 &\leq q_*^{-D/2} + q^{-m/6},
\end{align*}
and $q_*^{-D/2}=m^{-D/(4h_0+4)}=m^{-\Omega(\ln\ln m\cdot\ln\ln\ln m)}
=m^{-\omega(1)}$.

\emph{Part~2:} Fix $r$ in the list ($2\leq r\leq r_D<q$). Every vector in
$K_r(B_0)$ has coordinates $w_j=P_{a,b}(c_j)$ for a polynomial
$P_{a,b}(c)=\sum_{i=1}^h a_i c_i+\sum_{|\beta|=r}b_\beta c^\beta$ of degree
at most $r$. If $(a,b)\neq 0$, then $P_{a,b}$ is a nonzero polynomial of
degree $\leq r$ (as $r\geq 2>1$), so $\pr_c(P_{a,b}(c)=0)\leq r/q$ by
Schwartz--Zippel; likewise $P_{a,b}(c)-1$ is always nonzero (constant term
$-1$), so $\pr_c(P_{a,b}(c)=1)\leq r/q$ for every $(a,b)$. Put
$w:=\lfloor\log_2 m\rfloor$. A nonzero vector of weight $\leq w$ (resp.\
$\one+c(e_{j_1}-e_{j_2})$) forces $P_{a,b}$ (resp.\ $P_{a,b}-1$) to vanish
on at least $m-w$ (resp.\ $m-2$) i.i.d.\ columns of $B_0$. Summing over
$r$, at most $m^w$ support sets (resp.\ $\binom m2$ pairs), and $q^{d_r}$
choices of $(a,b)$ bounds failure by
$2(D+3)m^w q^{d_{r_D}}(r_D/q)^{m-w}=q^{-\Omega(m)}$.
\end{proof}

\begin{lemma}[Hermitian Schur-power nondegeneracy for $U_m(\F_{q^2})$]
\label{lem:herm-schur-nondeg}
Let $\F_Q=\F_{q^2}$ ($q\geq q_*(m)=m^{1/(2h_0(m)+2)}$ of any characteristic
$p\geq 2$, $1\leq h\leq h_0(m)$), with conjugation $\bar\alpha=\alpha^q$
and Hermitian form $\langle x,y\rangle_H=\sum_j x_j\bar y_j$. Define
$\mathcal R_H(m,q):=\{1,2,3,4\}\cup\{r_1,\dots,r_{D(m)}\}$, where
$r_1,\dots,r_{D(m)}$ are the first $D(m)$ integers $r\geq 6$ with
$r\equiv 2\pmod 4$, $p\nmid(r+1)$, and $p\nmid(2r+1)$. For a uniform matrix
$B_0\in\F_Q^{h\times m}$ with rows $v_1,\dots,v_h$ spanning $H_H$, let
$K_r^{(H)}(B_0):=H_H+H_H^{\star(r,r+1)}$, where
\[
 H_H^{\star(r,r+1)}:=\spn_{\F_Q}\bigl\{\bar v^\alpha\circ v^\beta :
 |\alpha|=r,\ |\beta|=r+1\bigr\},
\]
with generator matrix $M_r$ of $d_r^{(H)}:=h+\binom{h+r-1}{r}\binom{h+r}{r+1}$
rows. Then for all sufficiently large $m$ (uniformly in $q\geq q_*(m)$):
\begin{enumerate}
\item $d_r^{(H)}\leq(\ln m)^{1+o(1)}\ll\sqrt m$ for all
$r\in\mathcal R_H(m,q)$, and
\begin{multline*}
 \pr_{B_0}\bigl(\det(M_{r_t}M_{r_t}^*)=0\ \forall\,1\leq t\leq D(m)\bigr)\\
 \leq q_*^{-D(m)/2}+q^{-m/6}=m^{-\omega(1)}
\end{multline*}
(again, the early degrees $\{1,2,3,4\}$ only reduce failure while the
guarantee uses only the disjoint subfamily $r_1,\dots,r_{D(m)}$).
\item Except with probability $q^{-\Omega(m)}$, no $K_r^{(H)}(B_0)$
($r\in\mathcal R_H(m,q)$) contains a nonzero vector of Hamming weight
$\leq\lfloor\log_2 m\rfloor$.
\end{enumerate}
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:schur-nondeg}, $r_D\leq 12D+4$ (in characteristic~$2$,
$r+1$ and $2r+1$ are both odd so $r_t=4t+2$). Put $B:=2r_D+1=O((\ln\ln m)^2)$;
then $4B\leq q_*^{1/6}\leq q^{1/6}$ and
$d_r^{(H)}\leq(r_D+h_0)^{2h_0}=(\ln m)^{1+o(1)}\ll\sqrt m$.

\emph{Part~1:} The Hermitian Gram matrix
$G_t^{\mathrm{gen}}:=M_{r_t}M_{r_t}^*$ has block form
$\bigl(\begin{smallmatrix}G_H&A_t\\A_t^*&C_t\end{smallmatrix}\bigr)$, with
entries given by the Hermitian moments
$S_{\mu,\nu}:=\sum_{j=1}^m c_j^\mu\bar c_j^\nu$ of bidegree $(|\mu|,|\nu|)$:
$G_H$ has bidegree $(1,1)$; $A_t$ has bidegree $(r_t+1,r_t+1)$ with
$r_t+1\equiv 3\pmod 4$ and $p\nmid(r_t+1)$; and $C_t$ has bidegree
$(2r_t+1,2r_t+1)$ with $2r_t+1\equiv 1\pmod 4$ and $p\nmid(2r_t+1)$.
All three half-degree sets $\{1\}$, $\{r_t+1\}$, and $\{2r_t+1\}$ are
pairwise disjoint, strictly increasing in $t$, and coprime to $p$ (in
particular odd in characteristic~$2$, so no Frobenius reductions arise).
Collect the independent $\F_q$-coordinates of $S_H(B_0)$ across all
active pairs $(\mu,\nu)$: one $\F_q$-coordinate for each diagonal
$S_{\mu,\mu}\in\F_q$, and two $\F_q$-coordinates for each unordered
off-diagonal pair $\{(\mu,\nu),(\nu,\mu)\}$ (since
$S_{\nu,\mu}=\overline{S_{\mu,\nu}}$), giving total $\F_q$-dimension
$N_{\F_q}\leq\binom{B+h}{h}^2\leq(B+h_0)^{2h_0}=(\ln m)^{1+o(1)}$.

Fix an $\F_q$-basis $\{1,\omega\}$ of $\F_Q$ (so
$\bar\omega-\omega\neq 0$ and $\omega+\bar\omega\neq 0$ in
characteristic~$2$) and write $c=x+\omega y$ ($x,y\in\F_q^h$). Any nonzero
$\F_q$-linear combination of the coordinates of $S_H(B_0)$ equals
$\sum_{j=1}^m P(c_j,\bar c_j)$ for a nonzero $\F_q$-valued polynomial
$P(c,\bar c)=\sum_\mu a_\mu c^\mu\bar c^\mu
+\sum_{\mu<\nu}(b_{\mu,\nu}c^\mu\bar c^\nu+\bar b_{\mu,\nu}c^\nu\bar c^\mu)$
of total degree $d=2m_0\leq 2B<q$ with $p\nmid m_0$. Because
$(x,y)\mapsto(c,\bar c)$ is an invertible $\F_Q$-linear transformation,
$\widetilde P(x,y):=P(x+\omega y,x+\bar\omega y)\in\F_q[x,y]$ is a nonzero
polynomial of degree $d$. Its top homogeneous part $P_d$ satisfies Euler's
identity $\sum_{i=1}^h c_i\partial_{c_i}P_d=m_0 P_d\neq 0$ ($p\nmid m_0$),
so by the chain rule some $\partial_{x_i}\widetilde P_d$ or
$\partial_{y_i}\widetilde P_d$ is nonzero; moreover, when $(p,d)=(2,2)$,
every nonzero term of $P_2$ produces a nonzero cross term in $\widetilde P_2$
since $\omega+\bar\omega\neq 0$. Applying the proof of
Lemma~\ref{lem:freemonomial} over $\F_q^{2h}$ therefore yields
\[
 \pr_{B_0}\bigl(S_H(B_0)\in E\bigr)
 \leq \frac{|E|}{q^{N_{\F_q}}} + q^{N_{\F_q}}\Bigl(\frac{4B}{\sqrt q}\Bigr)^m.
\]
To exhibit a nonvanishing witness for $\det(G_t^{\mathrm{gen}})$ for every
fixed $G_H$: place the $h$ pure pairs $(r_t e_i,(r_t+1)e_i)$ first among
the $d'_t:=\binom{h+r_t-1}{r_t}\binom{h+r_t}{r_t+1}$ generators of
$H_H^{\star(r_t,r_t+1)}$, and the remaining $m_{\mathrm{mix}}:=d'_t-h$
pairs last. On $\Gamma_t^A$, set $X_{(r_t+1)e_i,(r_t+1)e_i}:=\lambda\in\F_q$
($1\leq i\leq h$) and $0$ elsewhere, giving $A_t=[\lambda I_h\mid 0]$. On
$\Gamma_t^C$, since $2r_t+1<q$ and $(x,y)\mapsto(c,\bar c)$ is invertible,
the monomials $\bar c^\alpha c^\beta$ are linearly independent functions on
$\F_Q^h$; pick $m_{\mathrm{mix}}$ points $z_1,\dots,z_{m_{\mathrm{mix}}}\in\F_Q^h$
whose mixed evaluation matrix $V_{\mathrm{mix}}:=(\bar z_\ell^\alpha z_\ell^\beta)$
is invertible, and set $X_{\mu,\nu}:=\sum_\ell z_\ell^\mu\bar z_\ell^\nu$
(respecting $X_{\nu,\mu}=\overline{X_{\mu,\nu}}$ and $X_{\mu,\mu}\in\F_q$).
Then $C_t^{\mathrm{mix}}=V_{\mathrm{mix}}V_{\mathrm{mix}}^*$ has
$\det(C_t^{\mathrm{mix}})=\det(V_{\mathrm{mix}})\overline{\det(V_{\mathrm{mix}})}
=(\det V_{\mathrm{mix}})^{q+1}\neq 0$, and the
$\lambda^{2h}$ coefficient of $\det(G_t^{\mathrm{gen}})$ is
$(-1)^h\det(C_t^{\mathrm{mix}})\neq 0$ independently of $G_H$. Viewed as a
polynomial over $\F_q$ in the $\F_q$-coordinates of $\Gamma_t^A\cup\Gamma_t^C$,
$\det(G_t^{\mathrm{gen}})$ has total degree at most $d_{r_t}^{(H)}$, so
Schwartz--Zippel over $\F_q$ bounds each zero event by
$d_{r_t}^{(H)}/q\leq q^{-1/2}$. Applying the uniformity bound above gives
$q^{-D/2}+q^{N_{\F_q}}(4B/\sqrt q)^m\leq q_*^{-D/2}+q^{-m/6}=m^{-\omega(1)}$.

\emph{Part~2:} Writing $c_j=x_j+\omega y_j$ with $(x_j,y_j)\in\F_q^{2h}$,
every nonzero
element of $K_r^{(H)}(B_0)$ evaluates a nonzero $\F_Q$-polynomial of degree
$\leq 2r+1<q$ in $(x_j,y_j)\in\F_q^{2h}$, vanishing on a uniform column
with probability at most $(2r+1)/q$ by Schwartz--Zippel over $\F_q$.
Summing over $r\in\mathcal R_H(m,q)$, at most $m^w$ supports
($w=\lfloor\log_2 m\rfloor$), and $Q^{d_r^{(H)}}$ coefficient vectors
yields $(D+4)m^w q^{2d_{r_D}^{(H)}}((2r_D+1)/q)^{m-w}=q^{-\Omega(m)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:perm}(1)]
For $q=2$ ($q$ fixed) and $k=\omega(\log m)$, Section~\ref{sec:count}
already proves negligible failure in deterministic zero-seed $O(m^3)$ time.
Fix any $q\geq 3$ and $k=\omega(\log m)$, and split at
$q_*(m)=m^{1/(2h_0(m)+2)}$ from Lemma~\ref{lem:schur-nondeg}:
\begin{itemize}
\item \emph{Case $q<q_*(m)$:} Put $\ell:=\lfloor\frac12\log_q m\rfloor+1$.
Then $\ell\geq h_0(m)+2$ and $q^\ell>\sqrt m$, so Lemma~\ref{lem:hull}
shows that $h\leq\ell-1$ and all hull type sizes (including $|Z|$) are at
least $\sqrt m/2$ except with probability
$16q^{-\ell(\ell-1)/2}+q^{-\Omega(m)}+16\ell\sqrt m\,e^{-\sqrt m/8}
\leq 16m^{-(h_0(m)+1)/4}+e^{-\Omega(\sqrt m)}=m^{-\omega(1)}$. On this
event, the algorithm takes the base zero-seed branch of Section~\ref{sec:alg}.
If $k>\lceil\log_q m\rceil^2$ (single-stage), Section~\ref{sec:count}
bounds failure by $16\cdot 2^{-k/3}+m^2 2^{-\omega(\log m)}+2^{-\Omega(\sqrt m)}
=m^{-\omega(1)}$ uniformly over $q<q_*(m)$. If $k\leq\lceil\log_q m\rceil^2$
(which requires $\log_2 q=o(\sqrt{\log m})$), the two-stage branch with
$s_0=\varnothing$ also has uniform-in-$q$ negligible failure:
$s=O(\log\log m)$ gives $2s\log_2 q=o(\sqrt{\log m}\log\log m)\ll k$, so
Eq.~\eqref{eq:subcaseC} bounds Stage-1 Subcase~C by $16\cdot 2^{-k/3}$,
Lemma~\ref{lem:cubic-span} bounds Stage~2 by $q^{-K\log_2(K+2)}\leq
2^{-\Omega(k\log k)}$ (with $q^{2^s}\leq 2^{O(\log^2 m\log\log m)}$, well
below $\exp\bigl(\Omega(\sqrt m/(\log^2 m\log\log m))\bigr)$, in Step~1),
and taking $r=1$ in
Lemma~\ref{lem:greedy-sep} bounds Stage-3 false ties by
$2m^3 q^{-K}\leq 2m^3 2^{-k/2}=m^{-\omega(1)}$; by the uniform-in-$q$
rigidity remark at the end of Lemma~\ref{lem:poisson-rigid}, we also have
$\widehat{\Aut}(C)=\Aut_{S_m}(C)=\{\mathrm{id}\}$ (yielding $\ell_C$)
with probability $1-m^{-\omega(1)}$ uniformly over $q<q_*(m)$.
\item \emph{Case $q\geq q_*(m)$:} Since
$\lceil\log_q m\rceil^2\leq(2h_0(m)+3)^2=O((\ln\ln m)^2)\ll k$, the
algorithm never enters the two-stage branch. If $h=0$, the single-stage
base algorithm runs on $Z=[m]$ and fails with negligible probability
uniformly in $q$. By Lemma~\ref{lem:hull}(1) with $\ell=h_0(m)+1$,
\begin{align*}
 \pr(\dim H\geq h_0+1)
 &\leq 16\cdot 2^{h_0+1}q_*^{-(h_0+1)(h_0+2)/2}\\
 &\quad + q^{-\Omega(m)}\\
 &\leq m^{-(h_0+1)/4}=m^{-\omega(1)}.
\end{align*}
For each $1\leq h\leq h_0(m)$, multiplying Lemma~\ref{lem:schur-nondeg} by
$16$ via Lemma~\ref{lem:hull}'s unrestricted-matrix reduction (counting
$|\GL_h(\F_q)|\geq q^{h^2}/4$ basis matrices per $h$-space and applying
Eq.~\eqref{eq:extension}) shows that except with probability $m^{-\omega(1)}$,
at least one $r_t$ has $\det(M_{r_t}M_{r_t}^{\mathsf T})\neq 0$ (so a
nondegenerate $K=K_r$ of dimension $d\leq d_{r_D}\leq(\ln m)^{1/2+o(1)}$
exists), and every $K_r$ contains no nonzero vector of weight
$\leq\lfloor\log_2 m\rfloor$ and no vector $\one+c(e_{j_1}-e_{j_2})$.
\end{itemize}

Condition on $E_H$ for any such good $H$ ($1\leq h\leq h_0$), which fixes
which branch the algorithm takes:
\begin{itemize}
\item If $H$ triggers the \emph{base branch} ($|Z|\geq\sqrt m/2$ and every
nonempty nonzero hull type has size $\geq\sqrt m/2$), then every nonzero
hull word has support containing at least one nonempty nonzero type, so
$d_{\min}(H)\geq\sqrt m/2>4p+4$ (for $p=2$) and every nonempty nonzero type
has size $\geq\sqrt m/2>2p+2$. Moreover, in characteristic~$2$ with
$\one_Z\not\equiv\one\pmod H$, any relation
$\alpha\one+\beta\one_Z+\sum_{t=1}^p\gamma_t d_t\in H$ evaluated on
$Z\setminus\bigcup_t\supp(d_t)$ gives $\alpha=\beta$; if $\alpha\neq 0$,
dividing by $\alpha$ leaves a hull word $w'=(\one+\one_Z)+\sum_t\gamma'_t d_t\in H$
taking the value~$1$ on at least $|\tau|-4p>0$ coordinates of every
nonempty nonzero type $\tau$, hence identically~$1$ on $[m]\setminus Z$
(since hull words are constant on each hull type), forcing
$\one+\one_Z=w'\in H$, a contradiction. Thus Section~\ref{sec:count}
applies directly and bounds base-branch failure by $m^{-\omega(1)}$
uniformly in $q$.
\item Otherwise, $H$ triggers the \emph{Schur-power branch}, fixing $K$ and
$P=P_{K^\perp}$ while $U=C/H$ remains uniform in $W=H^\perp/H$.
\end{itemize}
In the Schur-power branch, note that $x_1=P(\one)$ and every test vector
$d_{j_1,j_2}:=P(e_{j_1}-e_{j_2})$ ($j_1\neq j_2\in[m]$) lie in
$K^\perp\subseteq H^\perp$, and $K^\perp\cap H\subseteq K^\perp\cap K=\{0\}$.
Verify linear independence of $\{x_1,d_{j_1,j_2}\}$ (and $\one$ in
characteristic~$2$ when $\one\not\equiv x_1\pmod H$) in $W$: if
$\alpha\one+\beta x_1+\gamma d_{j_1,j_2}\in H$ (with $\alpha=0$ in odd
characteristic), applying $P$ (which kills $H\subseteq K$) gives
$(\alpha+\beta)\one+\gamma(e_{j_1}-e_{j_2})\in K$. By
Lemma~\ref{lem:schur-nondeg}(2), this forces $\alpha+\beta=0$ and
$\gamma=0$. In characteristic~$2$, $\alpha(\one+x_1)=\alpha P_K(\one)\in H$,
which either places us in the degenerate case $x_1\equiv\one\pmod H$ of
Lemma~\ref{lem:count} (when $P_K(\one)\in H$, so $\one$ is not reserved) or
forces $\alpha=\beta=0$ (when $P_K(\one)\notin H$).

\emph{Independence, separation, and free rigidity:} Pick an information set
$S_K\subseteq[m]$ ($|S_K|=d$) of $K$ and set $I:=[m]\setminus S_K$
($|I|=m-d$). Because $\Phi_K:W\to K^\perp$ is surjective and restriction
$K^\perp\to\F_q^I$ is a bijection, for i.i.d.\ uniform $u_1,\dots,u_s\in W$
the vectors $\Phi_K(u_i)|_I$ are i.i.d.\ uniform on $\F_q^I$. Put
$c^{(1)}=\one$, $c^{(2)}=\Phi_K(u_1)^{\circ 2}$, and
$c^{(r)}=\Phi_K(u_{r-2})\circ\Phi_K(u_{r-1})$ ($r\geq 3$). Any linear
dependence of $x_{s+1}=P(c^{(s+1)})$ on the current list in $W$ (including
$d_{j_1,j_2}$ and $\one$) implies, after applying $P$, that
$c^{(s+1)}+\sum_{i=1}^s\alpha_i\Phi_K(u_i)+\sum_{r=1}^s\beta_r c^{(r)}
+\gamma_1(e_{j_1}-e_{j_2})+\gamma_2\one=w$ for some $w\in\ker P=K$
($q^d$ choices). Restricting to the at least $m-d-2$ coordinates of
$I\setminus\{j_1,j_2\}$ and applying the coordinatewise bound $q^{-1/3}$
(using $q\geq 3$ at $s=1$) bounds input dependence by
$4q^{s^2+2s+2+d-(m-d-2)/3}=q^{-\Omega(m)}$. Output dependence
(Subcases~A--C of Section~\ref{sec:persist}) is bounded by
$16q^{2T-2-K_{\dim}}+q^{-\Omega(m)}\leq 16\cdot 2^{-k/3}+q^{-\Omega(m)}$,
negligible uniformly in $q$ since $T\leq\log_q m+k/4$ and $K_{\dim}=k-h$.
For every pair $j_1\neq j_2\in[m]$, equal signatures $L_K(j_1)=L_K(j_2)$
mean $\langle u_i,d_{j_1,j_2}\rangle=\Phi_K(u_i)_{j_1}-\Phi_K(u_i)_{j_2}=0$
for all $1\leq i\leq T$; reserving $d_{j_1,j_2}$ in Lemma~\ref{lem:count}
bounds this by $8q^{-T}$ per pair, summing to $4m^2 q^{-T}\leq 4m^2 2^{-T}
=m^{-\omega(1)}$ uniformly in $q$. Finally, because $K$, $P$, and the
recursion~\eqref{eq:schur-rec} use \emph{zero seeds}, every
$\pi\in\Aut_{S_m}(C)$ preserves $L_K$, so distinctness of all $m$
signatures automatically forces $\Aut_{S_m}(C)=\{\mathrm{id}\}$ and gives
both $R(C)$ and $\ell_C$. Summing over $1\leq h\leq h_0$ (and multiplying
by~$4$ for the systematic model) completes Theorem~\ref{thm:perm}(1).
\end{proof}

\section{Signed, Hermitian, and \texorpdfstring{$\F_3/\F_4$}{F3/F4} monomial and semilinear equivalence}\label{sec:monomial}

We now prove Theorem~\ref{thm:monomial} in all three cases: signed
permutations $B_m=\{\pm 1\}^m\rtimes S_m$ over odd-characteristic fields
(giving full monomial equivalence for $\F_3$), Hermitian unitary monomials
$U_m(\F_{q^2})=\mu_{q+1}^m\rtimes S_m$ over quadratic extensions (giving
full monomial equivalence for $\F_4$), and full semilinear equivalence
$\Gamma U_m(\F_4)=U_m(\F_4)\rtimes\operatorname{Gal}(\F_4/\F_2)$ over $\F_4$.

\subsection{Signed permutations \texorpdfstring{$B_m$}{Bm} over odd-characteristic \texorpdfstring{$\F_q$}{Fq}}
\label{sec:signed}

Let $q$ be an odd prime power, and let $g=(\eps,\pi)\in B_m$ act on
$x\in\F_q^m$ by $(gx)_{\pi(j)}=\eps_j x_j$ with $\eps_j\in\{\pm 1\}$.
Because $\eps_j^2=1$, $B_m$ acts by Euclidean isometries:
$\langle gx,gy\rangle=\langle x,y\rangle$. Hence $(gC)^\perp=g(C^\perp)$,
$\Hull(gC)=g\Hull(C)$, $Z(gC)=\pi(Z(C))$, and $g$ commutes with the
quotient projection $P_U$ on $W=H^\perp/H$.

\paragraph{Signed Hadamard recursions (zero-seed $O(m^3)$ for $q\geq 5$,
$1$-seed $O(m^4)$ for $q=3$).}
Let $M_Z\in\F_q^{Z\times Z}$ be the matrix of $P_U|_Z$ (whose $a$-th
column is $u_1^{(a)}|_Z:=P_U(e_a)|_Z$ for $a\in Z$). For any nonzero
vector $w$, write $\overline w:=\min\{w,-w\}$ and let $\eta(w)\in\{\pm 1\}$
be the unique sign such that $\eta(w)w=\overline w$ (satisfying
$\eta(\beta w)=\beta\eta(w)$ for $\beta\in\{\pm 1\}$).
\begin{enumerate}
\item \emph{Odd $q\geq 5$ (zero-seed $O(m^3)$):} If $h\geq 1$ and either
$|Z|<\sqrt m/2$ or some nonempty nonzero projective hull type (defined
below) has size $<\sqrt m/2$, we dispatch to the odd Schur-power branch
described at the end of this subsection. Otherwise, compute in $O(m^3)$
the two $|Z|\times |Z|$ matrix products
\[
 U_2 := M_Z(M_Z^{\circ 3}),\qquad
 U_3 := M_Z(M_Z^{\circ 2}\circ U_2),
\]
whose $a$-th columns are $u_2^{(a)}|_Z=P_U(\one_Z\circ(u_1^{(a)})^{\circ 3})|_Z$
and $u_3^{(a)}|_Z=P_U(\one_Z\circ(u_1^{(a)})^{\circ 2}\circ u_2^{(a)})|_Z$.
Under $g=(\eps,\pi)\in B_m$ with image coordinate $\pi a$, we have
$e_{\pi a}=\eps_a g e_a$, $u_1'^{(\pi a)}=\eps_a g u_1^{(a)}$, and because
$\eps_a^3=\eps_a$ and $\eps_j^3=\eps_j$, every step of the recursion
\begin{align}
 x_1&=e_a,\qquad x_2=\one_Z\circ u_1^{\circ 3},\nonumber\\
 x_{i+2}&=\one_Z\circ u_i^{\circ 2}\circ u_{i+1}\qquad(1\leq i\leq T-2)
 \label{eq:signed-rec1}
\end{align}
carries the single global sign $\alpha=\eps_a\in\{\pm 1\}$:
$u'_i\equiv\eps_a g u_i\pmod{gH}$ for all $i\geq 1$. Consequently, the
projective multiset
\begin{multline}
 H_3^{(B)}(a) := \operatorname{sort}\!\Bigl\{\overline{\bigl(u_1^{(a)}(j),
 u_2^{(a)}(j),u_3^{(a)}(j)\bigr)} :\\
 j\in Z\setminus\{a\}\Bigr\}
 \label{eq:H3-Bm}
\end{multline}
is strictly $B_m$-invariant ($H_3^{(B),gC}(\pi a)=H_3^{(B),C}(a)$). Let
$U_{\mathrm{uniq}}\subseteq Z$ be the coordinates with unique
$H_3^{(B)}(a)$, sorted lexicographically by $H_3^{(B)}(a)$ as
$a_1,a_2,\dots$, put
$c:=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}|\}$ (declaring failure
if $c=0$), and test the canonical initializations $s_r=(a_r)$
($1\leq r\leq c$) in order with Eq.~\eqref{eq:signed-rec1}, stopping at
the first survivor $r_*$.
\item \emph{Ternary field $q=3$ ($1$-seed $O(m^4)$):} Over $\F_3$, cubing
is the identity ($y^3=y$), so we iterate over a single external first seed
$a\in Z$ ($|Z|\leq m$ choices). For each fixed $a\in Z$, compute in
$O(m^3)$ the two $|Z|\times |Z|$ matrix products
\begin{align*}
 U_3^{(a)} &:= M_Z\bigl(\operatorname{diag}((u_1^{(a)}|_Z)^{\circ 2})\,M_Z\bigr),\\
 U_4^{(a)} &:= M_Z\bigl(M_Z^{\circ 2}\circ U_3^{(a)}\bigr),
\end{align*}
whose $b$-th columns ($b\in Z\setminus\{a\}$) are steps $3$ and $4$ of the
recursion
\begin{align}
 x_1&=e_a,\qquad x_2=e_b,\nonumber\\
 x_{i+2}&=\one_Z\circ u_i^{\circ 2}\circ u_{i+1}\qquad(1\leq i\leq T-2).
 \label{eq:signed-rec}
\end{align}
Under $g=(\eps,\pi)$, $(u_1^{(a)}(j))^2\in\{0,1\}$ is $B_m$-invariant
while $(u_2^{(b)}(j),u_3^{(a,b)}(j),u_4^{(a,b)}(j))$ all transform by
$\eps_b\eps_j\in\{\pm 1\}$. Let $Z_a^{\mathrm{cand}}:=Z\setminus\{a\}$ in
two-stage mode and $Z_a^{\mathrm{cand}}:=\{b\in Z\setminus\{a\}:
u_1^{(a)}(b)\neq 0\}$ in single-stage mode (a $B_m$-equivariant subset on
which $u_2(a)=\langle e_a,P_U(e_b)\rangle=u_1^{(a)}(b)\neq 0$ holds
deterministically). For each $b\in Z_a^{\mathrm{cand}}$, form the
$B_m$-invariant joint histogram $H_4^{(a)}(b)$ of
$\bigl((u_1^{(a)}(j))^2,\overline{(u_2^{(b)}(j),u_3^{(a,b)}(j),u_4^{(a,b)}(j))}\bigr)$
over $j\in Z\setminus\{a,b\}$, let $U_{\mathrm{uniq}}^{(a)}\subseteq
Z_a^{\mathrm{cand}}$ be its unique-histogram coordinates sorted
lexicographically by $H_4^{(a)}(b)$ as $b_1(a),b_2(a),\dots$, and test the
first
$c:=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}^{(a)}|\}$ candidates
$s_{a,r}=(a,b_r(a))$ in order, stopping at the first surviving $b_{r_*}(a)$
to produce a single canonical candidate $R_a$ for first seed $a$.
\end{enumerate}
In both cases,
\begin{equation}
 u'_i \equiv \alpha\, g u_i \pmod{gH}
 \qquad\text{for all }i\in I_{\mathrm{ph}},
 \label{eq:signed-equiv}
\end{equation}
where $(I_{\mathrm{ph}},\alpha)=(\{1,\dots,T\},\eps_a)$ for $q\geq 5$ and
$(I_{\mathrm{ph}},\alpha)=(\{2,\dots,T\},\eps_b)$ for $q=3$.

\paragraph{Projective hull types and canonical sign recovery.}
For a basis matrix $B_H$ of $H$ with columns $c_1,\dots,c_m\in\F_q^h$,
define the \emph{projective hull type} of $j$ as the unordered pair
$\{c_j,-c_j\}$. This partition of $[m]$ into $Z$ and at most $(q^h-1)/2$
nonzero projective types is basis independent and preserved by $B_m$. For
any $j,\ell$ in the same nonzero projective type $\tau$, there is a unique
intrinsic relative sign $\sigma_{j\ell}\in\{\pm 1\}$ such that
$c_j=\sigma_{j\ell}c_\ell$ (equivalently, $h(j)=\sigma_{j\ell}h(\ell)$ for
every $h\in H$). Under $g=(\eps,\pi)$, $c'_{\pi j}=\eps_j c_j$, so
$\sigma'_{\pi j,\pi\ell}=\eps_j\eps_\ell\sigma_{j\ell}$, and
$e_j-\sigma_{j\ell}e_\ell\in H^\perp$.

We dispatch to the two-stage algorithm below whenever
$k\leq\lceil\log_q m\rceil^2$ and $k<m/4$, and to the single-stage
algorithm otherwise. In the single-stage algorithm, set
$T:=\min\{\lceil\log_2 m\rceil^2,\lfloor\log_q m+k/4\rfloor\}$ (plus~$1$
for $q=3$) and form the output matrix $V$ with rows
$\{u_i:i\in I_{\mathrm{ph}}\}$. Notice a simple sign-assignment trick for
the last seed coordinate $j_{\mathrm{last}}$ ($a_r$ for $q\geq 5$;
$b_r(a)$ for $q=3$): since $\alpha=\eps_{j_{\mathrm{last}}}$, setting
$\eta_{j_{\mathrm{last}}}:=1$ \emph{automatically} satisfies
$\eta'_{\pi j_{\mathrm{last}}}=1=\alpha\eps_{j_{\mathrm{last}}}\eta_{j_{\mathrm{last}}}$
with no nonvanishing check needed! (For $q=3$, the first seed $a$ has
$w_a\neq 0$ guaranteed deterministically by $b\in Z_a^{\mathrm{cand}}$, so
$\eta_a:=\eta(w_a)$ is always defined.)
\begin{itemize}
\item For each $j\in Z_{\mathrm{un}}=Z\setminus s_r$, the column
$w_j=(u_i(j))_{i\in I_{\mathrm{ph}}}$ transforms as
$w'_{\pi j}=\alpha\eps_j w_j$. Require $w_j\neq 0$, set
$L(j):=\overline{w_j}$, and assign $\eta_j:=\eta(w_j)$.
\item For each nonzero projective type $\tau$ and unordered pair
$\{j,\ell\}\subseteq\tau$, the difference
$w_{j,\ell}:=(u_i(j)-\sigma_{j\ell}u_i(\ell))_{i\in I_{\mathrm{ph}}}$ is
independent of the lifts $u_i\in W_{\mathrm{code}}$ and transforms
entrywise as
\begin{align}
 (w'_{\pi j,\pi\ell})_i
 &= \alpha\eps_j u_i(j)
    - (\eps_j\eps_\ell\sigma_{j\ell})(\alpha\eps_\ell u_i(\ell))\nonumber\\
 &= \alpha\eps_j\,(w_{j,\ell})_i.
 \label{eq:signed-pair}
\end{align}
Set $s_{\{j,\ell\}}:=\overline{w_{j,\ell}}$ and
$L(j):=\operatorname{sort}\{s_{\{j,\ell\}}:\ell\in\tau\setminus\{j\}\}$.
Require $|\tau|\geq 3$, all $w_{j,\ell}\neq 0$, and all $L(j)$ distinct on
$Z_{\mathrm{un}}$ and on $[m]\setminus Z$. Along the canonical order
$j_1<j_2<\dots<j_r$ of $\tau$, assign
\begin{equation}
 \eta_{j_1}:=\eta(w_{j_1,j_2}),\qquad
 \eta_{j_t}:=\eta_{j_1}\sigma_{j_1,j_t}\quad (1\leq t\leq r).
 \label{eq:signed-eta}
\end{equation}
\end{itemize}
For every $j\in[m]$, $\eta'_{\pi j}=\alpha\eps_j\eta_j$, so applying
$g_{s}=(\eta,\pi_{s})\in B_m$ (placing the seed(s) first, then
$Z_{\mathrm{un}}$, then $[m]\setminus Z$) scales column $j$ of $C'=gC$ by
$\eps_j\eta'_{\pi j}=\alpha\eta_j$, yielding the exact same RREF matrix.
For $q\geq 5$, we compute the RREF \emph{once} on the first surviving
$s_{r_*}=(a_{r_*})$ and output $R(C)$, $\widehat{\Aut}_{B_m}(C):=\{\pm I\}$
(automatically certified since $a_{r_*}\in U_{\mathrm{uniq}}$ is fixed
pointwise by every $g\in\Aut_{B_m}(C)$), and
$g_C:=g_{s_{r_*}}\pmod{\{\pm I\}}$, running in worst-case time $O(m^3)$.
For $q=3$, minimizing $R_a$ over surviving $a\in Z$ outputs $R(C)$,
$\widehat{\Aut}_{B_m}(C):=\bigcup_{a\in S_{\min}}\{\pm I\}g_a^{-1}g_{a_*}$
($S_{\min}=\{a:R_a=R(C)\}$, since any $g=(\eps,\pi)\in\Aut_{B_m}(C)$
carries $a_*\mapsto\pi(a_*)\in S_{\min}$ and preserves $H_4^{(a)}$ and
hence $b_{r_*}(\pi(a_*))=\pi(b_{r_*}(a_*))$), and
$g_C:=g_{a_*}\pmod{\{\pm I\}}$ whenever
$\widehat{\Aut}_{B_m}(C)=\{\pm I\}$, in worst-case time $O(m^4)$.

\paragraph{Two-stage exact canonical form for $B_m$
($k\leq\lceil\log_q m\rceil^2$).}
Declare failure if $K<4$, $|Z|<1$ ($|Z|<2$ for $q=3$), or any nonzero
projective hull type has size $<3$. Otherwise set $s'$ by
Eq.~\eqref{eq:s-choice} (so $s'=\lceil\log_2(4K\log_2(K+2))\rceil
=O(\log\log m)$ for $K\geq 11$) and run Stage~1 for $s:=s'$ steps
($q\geq 5$) or $s:=s'+1$ steps ($q=3$), so $|I_{\mathrm{ph}}|=s'$. In
Stage~2, greedily extract a canonical ordered basis $(b_1,\dots,b_K)$ of
$U$ from $\{u_i:i\in I_{\mathrm{ph}}\}$ followed by all
$L_0^{\mathrm{odd}}:=2^{s'-1}-s'$ equivariant odd-sized square-free
subset projections
\begin{equation}
 P_U\!\Bigl(\one_Z\circ\prod_{i\in I}u_i\Bigr)
 \qquad \bigl(I\subseteq I_{\mathrm{ph}},\ |I|\geq 3\text{ odd}\bigr),
 \label{eq:signed-cubic}
\end{equation}
ordered by increasing $|I|$ and lexicographically within each size, each
carrying $\alpha^{|I|}=\alpha$ and $\eps_j^{|I|}=\eps_j$ (discarding the
candidate if fewer than $K$ independent vectors are found). Form
$w_j=(b_i(j))_{i=1}^K$ on $Z$ and
$w_{j,\ell}=(b_i(j)-\sigma_{j\ell}b_i(\ell))_{i=1}^K$ on nonzero projective
types $\tau$. Set $\eta_{j_{\mathrm{last}}}:=1$ on the last seed (and for
$q=3$, discard if $w_a=0$ and set $\eta_a:=\eta(w_a)$). Place the
zero-column set $Z_0=\{j\in Z_{\mathrm{un}}:w_j=0\}$ right after the
seed(s) with $\eta_j:=1$; assign $L(j)=\overline{w_j}$ and
$\eta_j=\eta(w_j)$ on $Z_{\mathrm{un}}\setminus Z_0$, and
$L(j)=\operatorname{sort}\{\overline{w_{j,\ell}}:\ell\in\tau\setminus\{j\}\}$
on $[m]\setminus Z$. Explicitly verify that all columns in each class $E$
of size $>1$ are $\{\pm 1\}$-proportional in $W_{\mathrm{code}}$, require
at least two signature classes on each nonzero type $\tau$, pick any
$j_1,j_2$ from the first two classes of $\tau$, and set
$\eta_{j_t}:=\eta(w_{j_1,j_2})\sigma_{j_1,j_t}$ (independent of
representatives $j_1,j_2$, as
$w_{j'_1,j'_2}=\sigma_{j'_1,j_1}w_{j_1,j_2}$). Form $o$ as seed(s), $Z_0$,
classes of $Z_{\mathrm{un}}\setminus Z_0$, and classes of $[m]\setminus Z$,
giving $g_s=(\eta,\pi_s)\in B_m$ and an RREF matrix independent of internal
class order. Define the block stabilizer
$K_{s_*}=\{\pm I\}\cdot(\{\pm 1\}^{Z'_0}\rtimes\operatorname{Sym}(Z'_0))
\cdot\prod_{E'\neq Z'_0}\operatorname{Sym}(E')$ (with seed positions as
singletons). For $q\geq 5$, stop at the first surviving $s_{r_*}=(a_{r_*})$,
compute $R(C)$ once, and output
\begin{equation}
 \widehat{\Aut}_{B_m}(C) := g_{s_{r_*}}^{-1} K_{s_{r_*}} g_{s_{r_*}},
 \label{eq:exact-aut-mon}
\end{equation}
which equals $\Aut_{B_m}(C)$ identically because every automorphism
$h\in\Aut_{B_m}(C)$ fixes $a_{r_*}\in U_{\mathrm{uniq}}$ pointwise and
preserves $Z_0$ and every signature class, in worst-case time $O(m^3)$. For $q=3$, minimize
$R_a$ over surviving $a\in Z$ and output
$\widehat{\Aut}_{B_m}(C):=\bigcup_{a\in S_{\min}}g_a^{-1}K_{a_*}g_{a_*}$
(again exact by $B_m$-equivariance of $H_4^{(a)}$), in worst-case time
$O(m^4)$. In both cases output $g_C:=g_{s_*}\pmod{\{\pm I\}}$ whenever
$\widehat{\Aut}_{B_m}(C)=\{\pm I\}$.

\paragraph{Odd Schur-power branch for $B_m$ ($q\geq 5$, $h\geq 1$).}
When $|Z|<\sqrt m/2$ or some nonempty nonzero projective type has size
$<\sqrt m/2$, iterate through $r\in\mathcal R_{\mathrm{odd}}(m,q)$ of
Section~\ref{sec:schur} (stopping if $d_r>\sqrt m$) to take the first
nondegenerate $K:=K_r=H+H^{\star r}$ (strictly $B_m$-equivariant since
$\eps_j^r=\eps_j$ for odd $r$). Set $P:=P_{K^\perp}$ and form
$M_K\in\F_q^{m\times m}$ with column $a$ equal to $\Phi_K(P_U(P(e_a)))$
($O(m^3)$). Compute $U_2:=M_K(M_K^{\circ 3})$ and
$U_3:=M_K(M_K^{\circ 2}\circ U_2)$ ($O(m^3)$), form the $B_m$-invariant
projective multisets $H_3^{(K)}(a)$ over $j\in[m]\setminus\{a\}$, and
test the top $c=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}|\}$
candidates $a_r$ in the $K^\perp$-relativized recursion
$x_1=P(e_{a_r})$, $x_2=P(\Phi_K(u_1)^{\circ 3})$, and
$x_{i+2}=P(\Phi_K(u_i)^{\circ 2}\circ\Phi_K(u_{i+1}))$ for
$T=\min\{\lceil\log_2 m\rceil^2,\lfloor\log_q m+k/4\rfloor\}$ steps,
assigning $\eta_{a_r}:=1$ and $\eta_j:=\eta(w_j)$, $L_K(j):=\overline{w_j}$
on $[m]\setminus\{a_r\}$. On the first survivor with all $w_j\neq 0$ and
all $L_K(j)$ distinct, compute RREF once and output $R(C)$,
$\widehat{\Aut}_{B_m}(C)=\{\pm I\}$, and $g_C$ in worst-case time $O(m^3)$.

\paragraph{Probabilistic analysis for $B_m$.}
Four brief checks prove Theorem~\ref{thm:monomial}(a):
\begin{enumerate}
\item \emph{Projective hull types and input dependence:} Each nonzero
projective type has mean $2m/q^h$, so~\eqref{eq:types} holds identically.
At each free coordinate $\ell$, $x_2=\one_Z\circ u_1^{\circ 3}$ ($q\geq 5$)
reduces to a monic cubic with fraction $\leq 3/q\leq q^{-1/4}$, and
$x_{s+1}=\one_Z\circ u_{s-1}^{\circ 2}\circ u_s$ reduces to
$(x^2+\alpha)y=P(x)$ with at most $3q-2$ solutions out of $q^2$ (fraction
$\leq q^{-1/5}$ for every odd $q\geq 3$). Hence input dependence is
$q^{-\Omega(\sqrt m)}$ (and $q^{-\Omega(m)}$ in the Schur branch).
\item \emph{Single-stage and uniform-in-$q$ negligible failure for
$k>\lceil\log_q m\rceil^2$ or $k=\omega(\log m)$:}
Output dependence~\eqref{eq:subcaseC} gives $16q^{2T-2-K}\leq 16\cdot 2^{-k/3}$,
nonzero checks $w_j\neq 0$ and $w_{j,\ell}\neq 0$ cost at most
$8m^2 q^{-(T-1)}$, and multiset separation extends verbatim with $e_{j_1}\pm e_{j_2}$.
For $q\geq 5$ and $k=\omega(\log m)$: when $q<q_*(m)$, Lemma~\ref{lem:hull}
keeps $H$ in the base branch with probability $1-m^{-\omega(1)}$, and
Lemma~\ref{lem:hist-seed} ($c_0=1$, $s=\lfloor\frac{1}{60}\log_2 m\rfloor$)
bounds $\pr(U_{\mathrm{uniq}}=\varnothing\mid E_H)$ by
$16\bigl(8m(6q^{-k/2}+C_0 11^{0.2\log_2 m+2}(\sqrt m/2)^{-5})\bigr)^s
+2^{-\Omega(\sqrt m)}=m^{-\omega(1)}$ uniformly in $q\geq 5$ (and if
$k\leq\lceil\log_q m\rceil^2$,
the two-stage bounds below with $r=1$ in Stage~3 together with the
uniform-in-$q$ rigidity remark of Lemma~\ref{lem:poisson-rigid} yield
$R(C)$, $\widehat{\Aut}_{B_m}(C)=\{\pm I\}$, and $g_C$ with uniform
negligible failure);
when $q\geq q_*(m)$, Lemma~\ref{lem:schur-nondeg} ($\mathcal R_{\mathrm{odd}}$)
and Lemma~\ref{lem:hist-seed} (Schur branch) yield uniform-in-$q$
negligible failure $m^{-\omega(1)}$ with automatic rigidity. For $q=3$
($k>\lceil\log_3 m\rceil^2$), fix $c_0=\lfloor(\log_2 m)^{1/3}\rfloor$
deterministic first seeds $a_1,\dots,a_{c_0}\in Z$, let $\mathcal E_r$ be
the event that $(u_1^{(a_r)}|_Z)^{\circ 2}$ is balanced (at least $|Z|/5$
zeros and $|Z|/2$ nonzeros on $Z\setminus\{a_r\}$, so
$|Z_{a_r}^{\mathrm{cand}}|\geq |Z|/2$), and
let $\mathcal F_r$ be the event that $U_{\mathrm{uniq}}^{(a_r)}=\varnothing$
or the single-stage run for $a_r$ fails. Then
$\pr(\forall r\leq c_0\text{ fails})\leq\pr(\bigcap_{r=1}^{c_0}\mathcal E_r^c)
+\sum_{r=1}^{c_0}\pr(\mathcal E_r\cap\mathcal F_r)$. The sequential
$c_0$-query bound gives
$\pr(\bigcap_{r=1}^{c_0}\mathcal E_r^c)=O(3^{2c_0^2-c_0 K})+e^{-\Omega(|Z|)}
=m^{-\omega(1)}$, while for each fixed $r$, the $H_4^{(a_r)}$ analysis of
Lemma~\ref{lem:f2-seed} on $\mathcal E_r$ (with $6$ balanced atoms of
$((u_1^{(a_r)})^2,u_3^{(a_r,b)}/u_2^{(b)})$ on $u_2^{(b)}\neq 0$, yielding
$12$ multinomial degrees of freedom and hence $|Z|^{-6}$) bounds
$\pr(\mathcal E_r\cap\mathcal F_r)=m^{-\omega(1)}$. Moreover, for $q=3$
and $k=\omega(\log m)$, Lemma~\ref{lem:poisson-rigid} (for
$k\leq\frac14\sqrt{m/\ln 3}$, giving error $O_3(3^{-k/2})+m^2 3^{-k}
=m^{-\omega(1)}$) and Lemma~\ref{lem:large-k-rigid} below (for
$k>\frac14\sqrt{m/\ln 3}$) together show
$\pr(\Aut_{B_m}(C)\neq\{\pm I\})=m^{-\omega(1)}$, so the output also
recovers $g_C$ with probability $1-m^{-\omega(1)}$.
\item \emph{Two-stage analysis ($(1+\delta)\log_q m\leq k\leq\lceil\log_q m\rceil^2$,
fixed odd $q\geq 3$):} Set $h_{\max}:=\lfloor(\log_q m)^{2/3}\rfloor$
(bad hulls $m^{-\omega(1)}$) and $c_0:=\lfloor(\log_2 m)^{1/3}\rfloor$.
In Stage~2, every Stage-1 input ($y_1^3$ or $y_i^2 y_{i+1}$) is
non-square-free and has individual degrees $d_i<q$ ($d_1\leq 3$ for
$q\geq 5$, $d_i\leq 2$ otherwise), so any nontrivial relation involving
the $L_0^{\mathrm{odd}}=2^{s'-1}-s'\geq 1.5K\log_2(K+2)$ odd square-free
products~\eqref{eq:signed-cubic} yields a nonzero polynomial $f$ with
$\pr(f\neq 0)\geq\prod_{i=1}^s(1-d_i/q)\geq 3^{-s}=\Omega((\log m)^{-3.2})$.
Steps~1--3 of Lemma~\ref{lem:cubic-span} (with
$L_1^{\mathrm{odd}}\geq 0.8K\log_2(K+2)$; for $q=3$, where
$i_*=1\notin I_{\mathrm{ph}}$ and $s=s'+1$, $X_0^{(-1)}=X_0$ has dimension
$L_0^{\mathrm{odd}}>L_1^{\mathrm{odd}}$ and Case~2b' has
$\dim W_{\mathrm{bad}}=M-2s+1-L_0^{\mathrm{odd}}$, costing only one factor
of~$3$) therefore bound Stage-2 failure
by $q^{-\frac12 K\log_2(K+2)}=m^{-\omega(1)}$ even after unioning over all
seeds. In Stage~3, single-class types occur with probability
$q^{-\Omega(m^{1-o(1)})}$, and the greedy selection of
Lemma~\ref{lem:greedy-sep} with $r=\lfloor\frac{\delta_0}{2}\log_q m\rfloor$
and signs $\alpha_t\in\{\pm 1\}$ (on a same-type fixed point
$\phi(a_{t^*})=a_{t^*}$, the false-tie condition forces
$\alpha_{t^*}=-\sigma_{j_1,j_2}$, leaving coefficient
$-2\sigma_{j_1,a_{t^*}}\neq 0$) multiplies by only $2^r=q^{O(\log_q m)}$,
still yielding $q^{-\frac14\delta_0^2(\log_q m)^2}=m^{-\omega(1)}$. For
Stage~1 and seed selection: when $q\geq 5$, Lemma~\ref{lem:hist-seed} and
the sequential $c_0$-seed Stage-1 bound of Theorem~\ref{thm:perm}(2) both
give $m^{-\omega(1)}$; when $q=3$, the same deterministic union bound over
$a_1,\dots,a_{c_0}$ (where $\mathcal E_r$ enforces balanced
$(u_1^{(a_r)}|_Z)^{\circ 2}$ and hence $w_{a_r}\neq 0$, and on $\mathcal E_r$
the $H_4^{(a_r)}$ and sequential $c_0$-seed Stage-1 bounds on
$b_1,\dots,b_{c_0}$ give $m^{-\omega(1)}$) yields $m^{-\omega(1)}$.
\item \emph{Birthday law and sharp rigidity:} Combining these
$m^{-\omega(1)}$ failure bounds with Lemma~\ref{lem:poisson-rigid}
($H_{\mathrm{diag}}=\{\pm 1\}$, $h_d=2$) and Lemma~\ref{lem:large-k-rigid}
proves Eq.~\eqref{eq:mon-birthday-law}, $1-m^{-\omega(1)}$ coset recovery on
rigid codes in the critical window, and sharp rigidity at
$2\log_q m+\omega(1)$, completing Theorem~\ref{thm:monomial}(a).
\end{enumerate}

\begin{lemma}[Large-dimension monomial rigidity for $q_0\in\{3,4\}$]
\label{lem:large-k-rigid}
Let $q_0\in\{3,4\}$ and $G_m:=(\F_{q_0}^\times)^m\rtimes S_m$ with scalar
subgroup $S(G_m)=\F_{q_0}^\times\cdot I_m$. For a random $n$-dimensional
code $C\leq\F_{q_0}^m$ (uniform subspace or uniform systematic model) with
$\frac14\sqrt{m/\ln q_0}<k=\min(n,m-n)\leq m/2$,
\[
 \pr\bigl(\Aut_{G_m}(C)\neq S(G_m)\bigr) = m^{-\omega(1)}.
\]
\end{lemma}

\begin{proof}
Passing to $W_{\mathrm{code}}$ (Euclidean dual for $q_0=3$, Hermitian dual
for $q_0=4$ when $n>m/2$) preserves $\Aut_{G_m}(C)$ and $S(G_m)$, and
transfer to the systematic model costs a factor at most~$4$; hence we may
take $C\sim\mathrm{Unif}(\Gr(k,m;\F_{q_0}))$.

First, for any operator $T\in\operatorname{End}(\F_{q_0}^m)$ of rank
$d_0\in\{1,\dots,m-1\}$, we bound $\pr(T(C)\subseteq C)$. Given a
$T$-invariant $k$-space $C$, set $Y:=T(C)\leq\im T$
($a:=\dim Y\leq\min(k,d_0)$), $C_0:=C\cap\ker T$ ($\dim C_0=k-a$), and
$Y_0:=Y\cap\ker T$ ($b:=\dim Y_0\leq\min(a,k-a)$). Since $T(C)=Y\subseteq C$,
we have $T(Y)\subseteq Y$ ($\dim(Y/T(Y))=b$), $Y_0\subseteq C_0$, and
$Y+C_0\subseteq C\subseteq T^{-1}(Y)$. The number of choices is at most
$\genfrac{[}{]}{0pt}{}{d_0}{a}_{q_0}\leq 4q_0^{a(d_0-a)}$ for $Y$ (which
fixes $Y_0$ and $b$), at most
$\genfrac{[}{]}{0pt}{}{m-d_0-b}{k-a-b}_{q_0}\leq 4q_0^{(k-a-b)(m-d_0-k+a)}$
for $C_0\leq\ker T$ containing $Y_0$, and at most $q_0^{b(m-d_0-k+a)}$ for
lifts in $T^{-1}(y_i)/C_0$ of a basis $(y_1,\dots,y_b)$ of $Y/T(Y)$ (which
uniquely determine $C$). The $b$-terms cancel identically; dividing by
$\genfrac{[}{]}{0pt}{}{m}{k}_{q_0}\geq q_0^{k(m-k)}$ and summing over
$a\in\{0,\dots,\min(k,d_0)\}$ yields
\begin{equation}
 \pr(T(C)\subseteq C)\leq 16(k+1)\max_{0\leq a\leq\min(k,d_0)}q_0^{-\Delta(a)},
 \label{eq:op-inv}
\end{equation}
with $\Delta(a):=(k-a)(d_0-a)+a(m-k-d_0+a)=2a^2-(2k+2d_0-m)a+kd_0$.
Notice that $\Delta(a)$ is invariant under $(d_0,a)\mapsto(m-d_0,k-a)$, so
assume $d_0\leq m/2$. If $2k+2d_0\leq m$, then $\Delta(a)\geq kd_0$ for all
$a\geq 0$; otherwise set $u:=m/2-k\geq 0$, $v:=m/2-d_0\geq 0$, and
$X:=2k+2d_0-m>0$, so $2k=X+2v$, $2d_0=X+2u$, and
\[
 8\Bigl(\min_{a\in\R}\Delta(a)-\frac12 kd_0\Bigr)
 = 4kd_0-X^2 = 2(u+v)X+4uv\geq 0.
\]
Thus $\min_a\Delta(a)\geq\frac12 k\min(d_0,m-d_0)$ for every
$1\leq d_0\leq m-1$ and $1\leq k\leq m/2$.

Now fix $g=(d,\pi)\in G_m\setminus S(G_m)$ and define
\[
 r(g):=\min_{\lambda\in\F_{q_0}^\times}
 \bigl|\{j\in[m]:\pi(j)\neq j\text{ or }d_j\neq\lambda\}\bigr|\geq 1.
\]
For the minimizing $\lambda$, each fixed point in the support contributes
rank~$1$ to $g-\lambda I$ and each cycle of length $L\geq 2$ contributes
rank $\geq L-1\geq L/2$, so $\frac12 r(g)\leq\rank(g-\lambda I)\leq r(g)$.
\emph{Case~1 ($1\leq r(g)\leq m/2$).} Applying~\eqref{eq:op-inv} to
$T=g-\lambda I$ gives $\pr(gC=C)\leq 16(k+1)q_0^{-kr(g)/4}$. For each $r$,
at most $3\binom{m}{r}r!\,3^r\leq 3(3m^2)^r$ elements have $r(g)=r$;
summing over $1\leq r\leq m/2$ yields
$O(m^3 q_0^{-k/4})=q_0^{-\Omega(\sqrt m)}=m^{-\omega(1)}$.

\emph{Case~2 ($r(g)>m/2$).} Decompose $\F_{q_0}^m=\bigoplus_i V_i$ into
primary components $V_i=\ker(p_i(g)^{e_i})$ for the distinct irreducible
factors $p_i$ of the minimal polynomial of $g$.
(i) If some subset of components has dimension $d_0$ in $[m/4,3m/4]$, the
$g$-commuting projection $T$ onto that sum satisfies~\eqref{eq:op-inv}
with $\pr(gC=C)\leq 16(k+1)q_0^{-km/8}$.
(ii) Otherwise some single component $V_1=\ker(p_1(g)^{e_1})$ has
dimension exceeding $3m/4$. Put $N:=p_1(g)$, so
$\rank(N^{e_1})=m-\dim V_1<m/4$. If $\rank(N)\geq m/4$ (which holds
automatically when $\deg p_1=1$, as $\rank(g-\lambda I)\geq r(g)/2>m/4$),
then either $\rank(N)\in[m/4,3m/4]$, or $\dim\ker N<m/4$ so each rank drop
$\rank(N^{t-1})-\rank(N^t)$ is at most $\dim\ker N<m/4$, forcing some
power $T:=N^t$ to have rank in $[m/4,3m/4]$; in either case
Eq.~\eqref{eq:op-inv} gives $\pr(gC=C)\leq 16(k+1)q_0^{-km/8}$.
(iii) Finally, suppose $\deg p_1=f\geq 2$ and
$d_0:=\rank(N)<m/4$. Set $W_1:=\ker N$, with dimension $m_0:=m-d_0>3m/4$.
Then $W_1$ is a vector space over the extension field
$L:=\F_{q_0}[x]/(p_1(x))\cong\F_{q_0^f}$, and both $Y_0=T(C)\cap W_1$
and $C_0=C\cap W_1$ are $L$-subspaces for $T:=N$. Counting $L$-subspaces
$C_0/Y_0\leq W_1/Y_0$ replaces the $C_0$ factor by
\[
 \genfrac{[}{]}{0pt}{}{(m_0-b)/f}{(k-a-b)/f}_{q_0^f}
 \leq 4q_0^{\frac12(k-a-b)(m_0-k+a)}.
\]
Multiplying by $4q_0^{a(d_0-a)}$ and the $q_0^{b(m_0-k+a)}$ lifts gives
exponent deficit
\begin{align*}
 D(a,b) &= k(m-k)-a(d_0-a)\\
 &\quad -\tfrac12(k-a+b)(m_0-k+a)\\
 &\geq (k-a)d_0+\tfrac12 km_0-\tfrac12 k^2+a^2-\tfrac12 ka\\
 &\geq k\bigl(\tfrac12 m_0-\tfrac{9}{16}k\bigr)
 > k\bigl(\tfrac38 m-\tfrac{9}{32}m\bigr)=\tfrac{3}{32}km,
\end{align*}
using $b\leq a\leq k$, $m_0-k+a>m/4>0$, and $a^2-\frac12 ka\geq-\frac{1}{16}k^2$.
Summing over $a$ yields $\pr(gC=C)\leq 16(k+1)q_0^{-\frac{3}{32}km}$.

Summing~(i)--(iii) over all $|G_m|\leq(3m)^m$ elements with
$r(g)>m/2$ contributes at most
$16(k+1)(3m)^m q_0^{-\frac{3}{32}km}=q_0^{-\Omega(m^{3/2})}=m^{-\omega(1)}$.
\end{proof}

\subsection{Hermitian unitary monomials \texorpdfstring{$U_m(\F_{q^2})$}{Um(Fq2)} and \texorpdfstring{$\F_4$}{F4}}
\label{sec:hermitian}

Let $Q=q^2$ ($q\geq 2$ any prime power, even or odd), denote Frobenius
conjugation by $\bar\alpha=\alpha^q$, and set
$\mu_{q+1}=\{\alpha\in\F_Q^\times:\alpha\bar\alpha=\alpha^{q+1}=1\}$.
Equip $\F_Q^m$ with the \emph{Hermitian form}
\begin{equation}
 \langle x,y\rangle_H := \sum_{j=1}^m x_j \bar y_j = \sum_{j=1}^m x_j y_j^q,
 \label{eq:hform}
\end{equation}
which is linear in $x$, $q$-semilinear in $y$, and satisfies
$\langle y,x\rangle_H=\overline{\langle x,y\rangle_H}$ and
$\langle x,x\rangle_H\in\F_q$. Define the Hermitian dual
$C^{\perp_H}=\{y:\langle x,y\rangle_H=0\ \forall x\in C\}$ ($\dim C^{\perp_H}=m-\dim C$)
and the \emph{Hermitian hull} $H_H=C\cap C^{\perp_H}$. Every
$g=(d,\pi)\in U_m(\F_Q)=\mu_{q+1}^m\rtimes S_m$ (with $(gx)_{\pi j}=d_j x_j$,
$d_j\in\mu_{q+1}$) preserves $\langle\cdot,\cdot\rangle_H$, commutes with
Hermitian dualization and the quotient projection $P_U^H$ on
$W=H_H^{\perp_H}/H_H$, and maps $Z=Z(H_H)$ to $\pi(Z)$. Accordingly, in
this subsection we set the working code to $W_{\mathrm{code}}:=C$ if
$n\leq m/2$ and $W_{\mathrm{code}}:=C^{\perp_H}$ if $n>m/2$ (which
preserves $H_H=W_{\mathrm{code}}\cap W_{\mathrm{code}}^{\perp_H}$ as well
as $U_m(\F_Q)$-equivariance and, over $\F_4$, $\Gamma U_m(\F_4)$-equivariance
since $(\sigma(C))^{\perp_H}=\sigma(C^{\perp_H})$).

\paragraph{Hermitian Hadamard recursions, $O(1)$-time orbit invariants,
and deterministic phase recovery.}
Fix the defining quadratic representation
$\F_Q=\F_q[\omega]=\F_q[x]/(x^2+bx+c)$ of $\F_{q^2}/\F_q$; in the
$\F_q$-basis $\{1,\omega\}$, Frobenius conjugation $y\mapsto\bar y$ is
$\F_q$-linear, so $y^{q+1}=y\bar y$ and $y^{q+2}=y^2\bar y$ take $O(1)$
field operations per entry (uniformly in $q$). Let $M_Z\in\F_Q^{Z\times Z}$
be the matrix of $P_U^H|_Z$ (whose $a$-th column is
$u_1^{(a)}|_Z:=P_U^H(e_a)|_Z$). To avoid scanning $\mu_{q+1}$ (of size
$q+1$), define for any nonzero vector $w\in\F_Q^L$ with first nonzero
entry $w_{i_0}\neq 0$ the complete $\mu_{q+1}$-orbit invariant
\[
 \widetilde w := \bigl(i_0,\; w_{i_0}\overline{w_{i_0}},\; w_{i_0}^{-1} w\bigr)
 \in [L]\times\F_q^\times\times\F_Q^L,
\]
computable in $O(L)$ field operations uniformly in $q$: indeed,
$\widetilde v=\widetilde w$ iff $v=\zeta w$ for $\zeta=v_{i_0}/w_{i_0}$
with $\zeta\bar\zeta=(v_{i_0}\overline{v_{i_0}})/(w_{i_0}\overline{w_{i_0}})=1$,
i.e.\ $\zeta\in\mu_{q+1}$. Notice that $\overline{\cdot}$ now denotes
Frobenius conjugation exclusively.

For phase recovery, given a deterministic norm-section
$r:\F_q^\times\to\F_Q^\times$ satisfying $r(s)\overline{r(s)}=s$, the map
$\eta(w):=r(z\bar z)/z\in\mu_{q+1}$ ($z:=w_{i_0}\neq 0$) satisfies
$\eta(\beta w)=\bar\beta\eta(w)$ for all $\beta\in\mu_{q+1}$:
\begin{itemize}
\item \emph{Even $q=2^e$:} $r(s):=s^{q/2}\in\F_q^\times$ satisfies
$r(s)\overline{r(s)}=(s^{q/2})^2=s$, taking $O(\log q)$ squarings per call.
\item \emph{Odd $q\equiv 1\pmod 4$:} The discriminant
$\Delta:=b^2-4c\in\F_q^\times$ is a quadratic non-residue and
$\gamma_0:=2\omega+b$ has non-square norm $N(\gamma_0)=-\Delta$. Using
$\Delta$ to run deterministic Tonelli--Shanks (choosing the canonical
branch $\min\{y,-y\}$ for $\sqrt t$) gives $r(s):=\sqrt s$ when
$s^{(q-1)/2}=1$ and $r(s):=\gamma_0\sqrt{s/(-\Delta)}$ when
$s^{(q-1)/2}=-1$, in $O((\log q)^2)$ field operations per call.
\item \emph{Odd $q\equiv 3\pmod 4$:} On squares ($s^{(q-1)/2}=1$),
$r(s):=s^{(q+1)/4}\in\F_q^\times$ takes $O(\log q)$ ops. When
$q\leq m^2$ (covering all fixed-$q$ and two-stage regimes), scanning
$a\in\F_q$ finds the first $\gamma_0:=\omega+a$ with non-square norm
$N(\omega+a)=a^2-ba+c\neq 0$ (guaranteed to exist since
$a\mapsto a^2-ba+c$ takes $(q+1)/2>(q-1)/2$ distinct nonzero values) in
$O(m^2\log m)=o(m^3)$ ops, giving
$r(s):=\gamma_0(s/N(\gamma_0))^{(q+1)/4}$ on non-squares. When $q>m^2$
(strictly in the single-stage or Schur branch, $T\geq 2$), no $\gamma_0$
is needed: partition the canonically ordered target vectors $\mathcal W$
(excluding the last seed $a_r$, where $\eta_{a_r}:=1$) into
$\mathcal W_+$ (square $s(w):=z\bar z$) and $\mathcal W_-$ (non-square),
assign $\eta(w):=s(w)^{(q+1)/4}/z$ on $\mathcal W_+$, and if
$\mathcal W_-\neq\varnothing$ take the first $w^*\in\mathcal W_-$ (first
nonzero entry $\gamma_*$, norm $s_*$), set
$\tilde\eta(w):=\gamma_*(s(w)/s_*)^{(q+1)/4}/z\in\mu_{q+1}$ on
$\mathcal W_-$ (transforming as
$\tilde\eta'(w')=d_*\bar d_j\tilde\eta(w)$), locate the first
$(w,i)\in\mathcal W_-\times I_{\mathrm{ph}}$ whose norm
$t_*:=w_i\overline{w_i}\in\F_q^\times$ is a nonzero square (declaring
failure if none exists), set
$\beta_0:=t_*^{(q+1)/4}/(\tilde\eta(w)w_i)\in\mu_{q+1}$ (transforming as
$\beta'_0=\bar\alpha\bar d_*\beta_0$), and set
$\eta(w):=\beta_0\tilde\eta(w)$ on $\mathcal W_-$ (giving
$\eta'(w')=\bar\alpha\bar d_j\eta(w)$ across all of $\mathcal W$ in
$O(m\log q)$ field operations).
\end{itemize}
Because phase recovery is invoked at most $m$ times (once per coordinate
in $Z_{\mathrm{un}}$ or $[m]\setminus\{a_r\}$ and once per nonzero type),
it costs $O(m(\log q)^2)$ field operations ($O(m^3)$ whenever
$\log q=O(m)$, and $O(m^3\poly(\log q))$ bit operations uniformly in $q$).

\begin{enumerate}
\item \emph{$q\geq 3$ ($Q\geq 9$, zero-seed $O(m^3)$):} If $h\geq 1$ and
either $|Z|<\sqrt m/2$ or some nonempty nonzero $\mu_{q+1}$-type has size
$<\sqrt m/2$, dispatch to the Hermitian Schur-power branch below.
Otherwise compute $U_2:=M_Z(M_Z^{\circ(q+2)})$ and
$U_3:=M_Z(M_Z^{\circ(q+1)}\circ U_2)$ in $O(m^3)$ field operations,
corresponding to
\begin{align}
 x_1&=e_a,\qquad x_2=\one_Z\circ u_1^{\circ(q+2)},\nonumber\\
 x_{i+2}&=\one_Z\circ u_i^{\circ(q+1)}\circ u_{i+1}\qquad(1\leq i\leq T-2),
 \label{eq:herm-rec1}
\end{align}
where every output carries $\alpha=\bar d_a\in\mu_{q+1}$. Form the
$U_m(\F_Q)$-invariant projective multisets $H_3^{(H)}(a):=\operatorname{sort}
\{\widetilde{(u_1^{(a)}(j),u_2^{(a)}(j),u_3^{(a)}(j))}:j\in Z\setminus\{a\}\}$,
sort $U_{\mathrm{uniq}}$ lexicographically by $H_3^{(H)}(a)$ as
$a_1,a_2,\dots$, and test the top
$c:=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}|\}$ candidates in order,
stopping at the first survivor $r_*$.
\item \emph{Quaternary field $Q=4$ ($q=2$, $1$-seed $O(m^4)$):} Over
$\F_4$, $y^4=y$ is the identity, so we iterate over a single external
first seed $a\in Z$. For each $a\in Z$, compute in $O(m^3)$
\begin{align*}
 U_3^{(a)} &:= M_Z\bigl(\operatorname{diag}((u_1^{(a)}|_Z)^{\circ 3})\,M_Z\bigr),\\
 U_4^{(a)} &:= M_Z\bigl(M_Z^{\circ 3}\circ U_3^{(a)}\bigr),
\end{align*}
corresponding to
\begin{align}
 x_1&=e_a,\qquad x_2=e_b,\nonumber\\
 x_{i+2}&=\one_Z\circ u_i^{\circ 3}\circ u_{i+1}\qquad(1\leq i\leq T-2),
 \label{eq:herm-rec}
\end{align}
form the joint histogram $H_4^{(a)}(b)$ over $j\in Z\setminus\{a,b\}$ from
$(u_1^{(a)}(j))^3$ and
$\widetilde{(u_2^{(b)}(j),u_3^{(a,b)}(j),u_4^{(a,b)}(j))}$
on $Z_a^{\mathrm{cand}}:=Z\setminus\{a\}$ (two-stage) or on the subset
$\{b\in Z\setminus\{a\}:u_1^{(a)}(b)\neq 0\}$ (single-stage, forcing
$u_2(a)=\overline{u_1^{(a)}(b)}\neq 0$ deterministically), and test the
top $c=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}^{(a)}|\}$ unique
second seeds $b_r(a)$ (sorted lexicographically by $H_4^{(a)}(b)$) to
produce a single candidate $R_a$ for first seed $a$.
\end{enumerate}
In both cases,
\begin{equation}
 u'_i \equiv \alpha\, g u_i \pmod{gH_H}
 \qquad\text{for all }i\in I_{\mathrm{ph}},
 \label{eq:herm-equiv}
\end{equation}
with $(I_{\mathrm{ph}},\alpha)=(\{1,\dots,T\},\bar d_a)$ for $q\geq 3$ and
$(I_{\mathrm{ph}},\alpha)=(\{2,\dots,T\},\bar d_b)$ for $Q=4$.

Define the $\mu_{q+1}$-projective hull type of coordinate $j$ as the orbit
$\mu_{q+1}\cdot c_j$ of column $j$ of $B_{H_H}$ (partitioned in $O(mh)$
field operations by the invariant $\widetilde{c_j}$). For $j,\ell$ in the
same nonzero type $\tau$, the unique $\zeta_{j\ell}\in\mu_{q+1}$ with
$c_j=\zeta_{j\ell}c_\ell$ satisfies
$\zeta'_{\pi j,\pi\ell}=d_j\bar d_\ell\zeta_{j\ell}$ and
$d_{j,\ell}:=e_j-\bar\zeta_{j\ell}e_\ell\in H_H^{\perp_H}$, so
$w_{j,\ell}:=(u_i(j)-\zeta_{j\ell}u_i(\ell))_{i\in I_{\mathrm{ph}}}$
transforms as $w'_{\pi j,\pi\ell}=\alpha d_j w_{j,\ell}$ and
$s_{\{j,\ell\}}:=\widetilde{w_{j,\ell}}$ is order independent (since
$w_{\ell,j}=-\zeta_{\ell j}w_{j,\ell}$ with $-\zeta_{\ell j}\in\mu_{q+1}$).
Again setting $\eta_{j_{\mathrm{last}}}:=1$ on the last seed automatically
satisfies $\eta'_{\pi j_{\mathrm{last}}}=1=\bar\alpha\bar d_{j_{\mathrm{last}}}
\eta_{j_{\mathrm{last}}}$ (since $\alpha=\bar d_{j_{\mathrm{last}}}$).
Dispatching to two-stage when $k\leq\lceil\log_Q m\rceil^2$ and $k<m/4$,
and single-stage otherwise ($T=\min\{\lceil\log_2 m\rceil^2,
\lfloor\log_Q m+k/4\rfloor\}$ plus~$1$ for $Q=4$):
\begin{itemize}
\item \emph{Single-stage:} Require $w_j\neq 0$ on $Z_{\mathrm{un}}$,
$|\tau|\geq 3$ and $w_{j,\ell}\neq 0$ on each nonzero type $\tau$, and
pairwise distinct signatures $L(j)=\widetilde{w_j}$ on $Z_{\mathrm{un}}$
and $L(j)=\operatorname{sort}\{s_{\{j,\ell\}}:\ell\in\tau\setminus\{j\}\}$
on $[m]\setminus Z$; recover phases $\eta_j:=\eta(w_j)$ on
$Z_{\mathrm{un}}$ (and on $a$ for $Q=4$) and
$\eta_{j_t}:=\eta(w_{j_1,j_2})\zeta_{j_1,j_t}$ along the canonical order
of $\tau$ (via the $\mathcal W_+/\mathcal W_-$ bridge when
$q\equiv 3\pmod 4$ and $q>m^2$). For $q\geq 3$, compute RREF once on
the first survivor $a_{r_*}$ and output $R(C)$,
$\widehat{\Aut}_{U_m(\F_Q)}(C):=\mu_{q+1}\cdot I$ (automatic rigidity),
and $g_C$ in $O(m^3+m(\log q)^2)$ field operations; for $Q=4$, minimize
$R_a$ over surviving $a\in Z$, outputting $R(C)$,
$\widehat{\Aut}_{U_m(\F_4)}(C):=\bigcup_{a\in S_{\min}}(\F_4^\times\cdot I)g_a^{-1}g_{a_*}$,
and $g_C$ when $\widehat{\Aut}_{U_m(\F_4)}(C)=\F_4^\times\cdot I$, in $O(m^4)$.
\item \emph{Two-stage:} Require $K\geq 4$, $|Z|\geq 1$ ($|Z|\geq 2$ for
$Q=4$), and $|\tau|\geq 3$. Set $s'$ by Eq.~\eqref{eq:s-choice}
($s=s'$ for $q\geq 3$, $s=s'+1$ for $Q=4$, $|I_{\mathrm{ph}}|=s'$). In
Stage~2, for each odd-sized subset $S\subseteq I_{\mathrm{ph}}$ of size
$2r+1\geq 3$, partition $S=I\sqcup J$ into its first $r$ and last $r+1$
elements and form the $L_0^{\mathrm{odd}}=2^{s'-1}-s'$ equivariant
balanced Hermitian subset projections
\begin{equation}
 P_U^H\!\Bigl(\one_Z\circ\prod_{a\in I}u_a^{\circ q}
 \circ\prod_{b\in J}u_b\Bigr)
 \qquad \bigl(S=I\sqcup J\subseteq I_{\mathrm{ph}}\bigr),
 \label{eq:herm-cubic}
\end{equation}
each carrying $(\bar\alpha\bar d_j)^r(\alpha d_j)^{r+1}=\alpha d_j$.
Stage~3 forms $w_j=(b_i(j))_{i=1}^K$ on $Z$ and
$w_{j,\ell}=(b_i(j)-\zeta_{j\ell}b_i(\ell))_{i=1}^K$ on nonzero types
$\tau$, assigns $\eta_{j_{\mathrm{last}}}:=1$ (and for $Q=4$, discards if
$w_a=0$ and sets $\eta_a:=\eta(w_a)$), places
$Z_0=\{j\in Z_{\mathrm{un}}:w_j=0\}$ after the seed(s) with $\eta_j:=1$,
sets $L(j):=\widetilde{w_j}$ and $\eta_j:=\eta(w_j)$ on
$Z_{\mathrm{un}}\setminus Z_0$, sets
$L(j):=\operatorname{sort}\{\widetilde{w_{j,\ell}}:\ell\in\tau\setminus\{j\}\}$
on $[m]\setminus Z$, verifies $\mu_{q+1}$-proportionality inside every
class of size $>1$, requires $\geq 2$ classes per nonzero type $\tau$,
picks any $j_1,j_2$ from the first two classes of $\tau$, and sets
$\eta_{j_t}:=\eta(w_{j_1,j_2})\zeta_{j_1,j_t}$
(representative independent since $\overline{\zeta_{j'_1,j_1}}\zeta_{j'_1,j_t}
=\zeta_{j_1,j_t}$). Defining the block stabilizer
\[
 K_{s_*}=(\mu_{q+1}\cdot I)\cdot(\mu_{q+1}^{Z'_0}\rtimes\operatorname{Sym}(Z'_0))
 \cdot\prod_{E'\neq Z'_0}\operatorname{Sym}(E'),
\]
Eq.~\eqref{eq:exact-aut-mon} gives
$\widehat{\Aut}_{U_m(\F_Q)}(C)=\Aut_{U_m(\F_Q)}(C)$ identically for
$q\geq 3$, while for $Q=4$ setting
$\widehat{\Aut}_{U_m(\F_4)}(C):=\bigcup_{a\in S_{\min}}g_a^{-1}K_{a_*}g_{a_*}$
likewise equals $\Aut_{U_m(\F_4)}(C)$, in worst-case time $O(m^3)$ for
$q\geq 3$ (zero seeds; plus $O(m(\log q)^2)$ field ops for phases) and
$O(m^4)$ for $Q=4$ (one seed).
\item \emph{Hermitian Schur-power branch ($q\geq 3$, $h\geq 1$):} When
$|Z|<\sqrt m/2$ or some nonempty nonzero $\mu_{q+1}$-type has size
$<\sqrt m/2$, take the first $r\in\mathcal R_H(m,q)$ of
Lemma~\ref{lem:herm-schur-nondeg} (stopping if $d_r^{(H)}>\sqrt m$) whose
Hermitian Gram matrix $G_K=B_K B_K^*$ of $K:=K_r^{(H)}$ (equal to
$H_H+H_H^{\star(r,r+1)}$, strictly $U_m(\F_Q)$-equivariant since
$\bar d_j^r d_j^{r+1}=d_j$) is
invertible, set $P:=I_m-B_K^{\mathsf T}\overline{G_K}^{-1}\overline{B_K}$ and
$M_K(:,a):=\Phi_K(P_U^H(P(e_a)))$ ($O(m^3)$), compute
$U_2=M_K(M_K^{\circ(q+2)})$ and $U_3=M_K(M_K^{\circ(q+1)}\circ U_2)$
($O(m^3)$), select the top
$c=\min\{\lceil\log_2 m\rceil,|U_{\mathrm{uniq}}|\}$ coordinates from
$H_3^{(K)}(a)$ (formed with $\widetilde{\cdot}$), and run the
$K^{\perp_H}$-relativized recursion for
$T=\min\{\lceil\log_2 m\rceil^2,\lfloor\log_Q m+k/4\rfloor\}$ steps with
$\eta_{a_r}:=1$ and phase recovery on $[m]\setminus\{a_r\}$, outputting
$R(C)$, $\widehat{\Aut}_{U_m(\F_Q)}(C):=\mu_{q+1}\cdot I$, and $g_C$ on
the first survivor, in worst-case time $O(m^3+m(\log q)^2)$ field
operations.
\end{itemize}

\paragraph{Probabilistic analysis for $U_m(\F_{q^2})$.}
We verify the probabilistic estimates over $\F_Q=\F_{q^2}$ (completing
Theorem~\ref{thm:monomial}(b)):
\begin{enumerate}
\item \emph{Hermitian hull bound:} The norm $z\mapsto z^{q+1}$ maps $\F_Q$
onto $\F_q$ with fiber sizes $1$ (at $0$) and $q+1$ (on $\F_q^\times$).
Hence $\sum_{j=1}^m v_j^{q+1}=0$ has at most $(q+1)Q^{m-1}$ solutions in
$\F_Q^m$. Imposing $i$ Hermitian-orthogonality constraints on $v_{i+1}$ for
$i=0,\dots,\ell-1$ gives
$\pr(\dim H_H\geq\ell)\leq\sum_{\dim H_0=\ell,\,H_0\subseteq H_0^{\perp_H}}\pr(E_{H_0})
\leq 16(q+1)^\ell Q^{-\ell(\ell+1)/2}
=16\bigl((q+1)/Q\bigr)^\ell Q^{-\ell(\ell-1)/2}$ (at most $32/q$ at
$\ell=1$ and $16Q^{-\ell(\ell-1)/2}$ for $\ell\geq 2$, since
$(q+1)/Q\leq 3/4$). Each nonzero $\mu_{q+1}$-type has mean $(q+1)m/Q^h$,
so~\eqref{eq:types} holds with $Q$ in place of $q$.
\item \emph{Hermitian quadratic equation (uniform in every characteristic):}
At step $j$, let $\mathcal A=u_0+L$ be the affine space defined by
$u\perp_H B_j$, $x-u\perp_H A_j$, and $\langle u,d_t\rangle_H=0$
($t\leq\nu$), of dimension $M-(2j+\nu)$ over $\F_Q$, with
$x\notin L^{\perp_H}$ and restricted Hermitian rank $R\geq M-2(2j+\nu)$.
We count solutions $u\in\mathcal A$ to
$F(u):=\langle u,u\rangle_H-\langle u,x\rangle_H=0$ (no $\one$ needs to be
reserved even in characteristic~$2$). Every nontrivial additive character
of $\F_Q$ has the form $\psi_c(z)=\chi_0(\tr_{\F_Q/\F_p}(cz))$
($c\in\F_Q^\times$). Since $\langle u,u\rangle_H\in\F_q$, we have
$\tr_{\F_Q/\F_q}(c\langle u,u\rangle_H)=(c+c^q)\langle u,u\rangle_H$.
\begin{itemize}
\item If $c+c^q=0$ ($q-1$ values of $c$), then
$\psi_c(F(u))=\psi_c(-\langle u,x\rangle_H)$ is a nonconstant linear
character on $\mathcal A$ (as $x\notin L^{\perp_H}$), so
$\E_{u\in\mathcal A}\psi_c(F(u))=0$ \emph{exactly}.
\item If $\gamma:=c+c^q\in\F_q^\times$ ($Q-q$ values of $c$), then
$F(u+w)-F(u)=\langle u,w\rangle_H+\overline{\langle u,w\rangle_H}
+\langle w,w\rangle_H-\langle w,x\rangle_H$. Because
$\gamma\in\F_q^\times$,
\[
 \tr_{\F_Q/\F_q}\!\bigl(c(\langle u,w\rangle_H+\overline{\langle u,w\rangle_H})\bigr)
 =\tr_{\F_Q/\F_q}(\gamma\langle u,w\rangle_H),
\]
with \emph{no factor of~$2$} even in characteristic~$2$. This linear
character in $u\in L$ averages to zero unless $w\in\rad_H(L)$ (fraction
$Q^{-R}$), giving $|\E_{u\in\mathcal A}\psi_c(F(u))|\leq Q^{-R/2}$.
\end{itemize}
Averaging over all $Q$ characters bounds the solution fraction by
$Q^{-1}\bigl(1+(Q-q)Q^{-R/2}\bigr)$, giving transcript count
$\leq 2Q^{s(M-s)-\nu s}$ for large $m$, uniformly in $q$.
\item \emph{Input dependence, single-stage, and uniform-in-$q$ negligible
failure:} At a free coordinate $\ell$, $x_2=\one_Z\circ u_1^{\circ(q+2)}$
($q\geq 3$) has fraction $\leq(q+2)/Q\leq Q^{-1/4}$, and
$x_{s+1}=\one_Z\circ u_{s-1}^{\circ(q+1)}\circ u_s$ reduces to
$(x^{q+1}+\alpha)y=P(x)$ with at most $(q+1)Q+(Q-q-1)=q^3+2q^2-q-1$
solutions out of $Q^2$ (fraction $\leq Q^{-1/7}$ for all $q\geq 2$).
Hence input dependence is $Q^{-\Omega(\sqrt m)}$ ($Q^{-\Omega(m)}$ in the
Schur branch), and output dependence~\eqref{eq:subcaseC} gives
$16Q^{2T-2-K}\leq 16\cdot 2^{-k/3}$. For $q\geq 3$ and $k=\omega(\log m)$:
when $q<q_*(m)$ (i.e.\ $Q<Q_*(m)=m^{1/(h_0(m)+1)}$), item~1 with
$\ell=\lfloor\frac12\log_Q m\rfloor+1$ keeps $H_H$ in the base branch with
probability $1-m^{-\omega(1)}$, and Lemma~\ref{lem:hist-seed} ($Q\geq 9$,
$s=\lfloor\frac{1}{60}\log_2 m\rfloor$, $c_0=1$) gives uniform-in-$q$
negligible failure (and when $k\leq\lceil\log_Q m\rceil^2$, Stage~3 with
$r=1$ gives $2(q+1)m^3 Q^{-K}\leq 4m^3 3^{-k/2}=m^{-\omega(1)}$ uniformly,
while the uniform-in-$Q$ rigidity remark of Lemma~\ref{lem:poisson-rigid}
recovers $\widehat{\Aut}_{U_m(\F_Q)}(C)=\mu_{q+1}\cdot I$ and $g_C$);
when $q\geq q_*(m)$, item~1 bounds $\pr(\dim H_H\geq h_0+1)\leq 16m^{-h_0/2}
=m^{-\omega(1)}$, and Lemma~\ref{lem:herm-schur-nondeg} plus
Lemma~\ref{lem:hist-seed} (Schur branch) yield uniform-in-$q$ negligible
failure $m^{-\omega(1)}$ with automatic rigidity. Moreover, when
$q\equiv 3\pmod 4$ and $q>m^2$, the $\mathcal W_+/\mathcal W_-$ phase
bridge also fails with probability $m^{-\omega(1)}$ uniformly in $q$: for
each fixed $a\in Z_{\mathrm{tot}}$, choose $r_1:=4\lceil\log_2 m\rceil^2$
coordinates $J_1\subseteq I\setminus\{a\}$ whose functionals
$\langle u,x_1^{(j)}\rangle_H$ are independent of $x_1^{(a)}$ in $W$
(dropping at most one pivot coordinate if $a\in S_K$); by item~2's
Hermitian character sum conditioned on $u_1|_{J_1}$ (rank
$R'\geq M-2r_1$), $u_1|_{J_1}$ is within $1+O(Q^{-R'/2})$ of uniform on
$\F_Q^{J_1}$, so at least $r_0:=\lceil\log_2 m\rceil^2$ coordinates of
$J_1$ have non-square norm (landing in $\mathcal W_-$) except with
probability $2e^{-\Omega(r_1)}=m^{-\omega(1)}$. Removing at most $2$
coordinates dependent on $A_1+B_1$ leaves $J'_0\subseteq\mathcal W_-$ of
size $r_0-2$; since any linear combination of $\{P(e_j):j\in J'_0\}$
restricts to $K$ outside $J'_0$, $x_2\in A_1+B_1+\spn\{P(e_j):j\in J'_0\}$
occurs with probability $Q^{-\Omega(m)}$, and otherwise item~2 makes
$u_2|_{J'_0}$ within $1+o(1)$ of uniform on $\F_Q^{J'_0}$, so all $r_0-2$
norms fail to be nonzero squares with probability at most
$2((Q+1)/(2Q))^{r_0-2}\leq 2(5/9)^{r_0-2}=m^{-\omega(1)}$ (surviving a
union bound over all $a\in[m]$). For $Q=4$
($k>\lceil\log_4 m\rceil^2$), the same deterministic union bound
$\pr(\bigcap_{r=1}^{c_0}\mathcal E_r^c)+\sum_{r=1}^{c_0}\pr(\mathcal E_r\cap\mathcal F_r)$
over $c_0=\lfloor(\log_2 m)^{1/3}\rfloor$ deterministic first seeds
$a_1,\dots,a_{c_0}\in Z$---using $H_4^{(a_r)}$ on $\mathcal E_r$ ($8$ atoms
of $((u_1^{(a_r)})^3,u_3^{(a_r,b)}/u_2^{(b)})$ on $u_2^{(b)}\neq 0$,
yielding $24$ multinomial degrees of freedom and hence $|Z|^{-12}$)---bounds
failure by $m^{-\omega(1)}$, while Lemma~\ref{lem:poisson-rigid} (for
$k\leq\frac14\sqrt{m/\ln 4}$) and Lemma~\ref{lem:large-k-rigid} (for
$k>\frac14\sqrt{m/\ln 4}$) together give
$\pr(\Aut_{U_m(\F_4)}(C)\neq\F_4^\times\cdot I)=m^{-\omega(1)}$ across all
$k=\omega(\log m)$.
\item \emph{Two-stage analysis ($(1+\delta)\log_Q m\leq k\leq\lceil\log_Q m\rceil^2$,
fixed $q\geq 2$):} Set $h_{\max}:=\lfloor(\log_Q m)^{2/3}\rfloor$ and
$c_0:=\lfloor(\log_2 m)^{1/3}\rfloor$. In Stage~2, every balanced
Hermitian monomial $\prod_{a\in I}y_a^q\prod_{b\in J}y_b$
($|J|=|I|+1\geq 2$) in~\eqref{eq:herm-cubic} has individual degree
$\leq q$ in every variable, whereas every Stage-1 input ($y_1^{q+2}$ or
$y_i^{q+1}y_{i+1}$) has degree $\geq q+1$ in some variable (or degree~$1$),
so no cancellation can occur. Because every individual degree satisfies
$d_i\leq q+2<Q$ (for $Q=4$, $d_i\leq 3<4$), expanding in one variable and
inducting gives $\pr(f\neq 0)\geq\prod_{i=1}^s(1-d_i/Q)\geq 4^{-s}
=\Omega((\log m)^{-4.1})$, so Steps~1--3 of Lemma~\ref{lem:cubic-span}
(with $L_0^{\mathrm{odd}}\geq 1.5K\log_2(K+2)$ and
$L_1^{\mathrm{odd}}\geq 0.8K\log_2(K+2)$; for $Q=4$, where
$i_*=1\notin I_{\mathrm{ph}}$ and $s=s'+1$, $X_0^{(-1)}=X_0$ has dimension
$L_0^{\mathrm{odd}}>L_1^{\mathrm{odd}}$ and Case~2b' has
$\dim W_{\mathrm{bad}}=M-2s+1-L_0^{\mathrm{odd}}$, costing only one factor
of~$4$) bound Stage-2 failure by
$Q^{-\frac12 K\log_2(K+2)}=m^{-\omega(1)}$. In Stage~3, greedy selection
with $r=\lfloor\frac{\delta_0}{2}\log_Q m\rfloor$ and phases
$\alpha_t\in\mu_{q+1}$ (on a fixed point $\phi(a_{t^*})=a_{t^*}$, the
false-tie condition forces $\alpha_{t^*}\neq\zeta_{j_1,j_2}$, leaving
nonzero coefficient
$(\bar\alpha_{t^*}-\bar\zeta_{j_1,j_2})\bar\zeta_{j_2,a_{t^*}}$) multiplies
by $(q+1)^r=Q^{O(\log_Q m)}$, still yielding
$Q^{-\frac14\delta_0^2(\log_Q m)^2}=m^{-\omega(1)}$. Stage~1 and seed
selection ($H_3$ for $q\geq 3$; the deterministic union bound
$\pr(\bigcap_{r=1}^{c_0}\mathcal E_r^c)+\sum_{r=1}^{c_0}\pr(\mathcal E_r\cap\mathcal F_r)$
over $a_1,\dots,a_{c_0}$ with $H_4^{(a_r)}$ for $Q=4$) fail with negligible
probability $m^{-\omega(1)}$. Combining with Lemma~\ref{lem:poisson-rigid}
($H_{\mathrm{diag}}=\mu_{q+1}$, $h_d=q+1$) and Lemma~\ref{lem:large-k-rigid}
proves Eq.~\eqref{eq:mon-birthday-law}, $1-m^{-\omega(1)}$ coset recovery
on rigid codes in the critical window, and sharp rigidity at
$2\log_Q m+\omega(1)$, completing Theorem~\ref{thm:monomial}(b).
\end{enumerate}

\paragraph{Full semilinear equivalence over $\F_4$ (proof of Theorem~\ref{thm:monomial}(c)).}
Let $\sigma(x)=x^2$ be the Frobenius automorphism of $\F_4$, generating
$\operatorname{Gal}(\F_4/\F_2)=\{\mathrm{id},\sigma\}$, and let
$\Gamma U_m(\F_4)=U_m(\F_4)\rtimes\{\mathrm{id},\sigma\}$ with normal
scalar subgroup $S(\Gamma U_m(\F_4))=\F_4^\times\cdot I$. Given a code $C\leq\F_4^m$, run the $1$-seed $O(m^4)$ algorithm of
part~(b) on both $C$ and $\sigma(C)$, obtaining canonical forms
$R(C),R(\sigma(C))$, exact monomial
automorphism groups $\widehat{\Aut}_{U_m}(C),\widehat{\Aut}_{U_m}(\sigma(C))$,
and minimizing elements $g_*,g'_*\in U_m(\F_4)$ with $g_*C=R(C)$ and
$g'_*\sigma(C)=R(\sigma(C))$. Declare failure if either call fails;
otherwise output the exact $\Gamma U_m(\F_4)$-invariant canonical form
$R_\Gamma(C):=\min\{R(C),R(\sigma(C))\}$. If $R(C)\neq R(\sigma(C))$, no
semilinear map $u\circ\sigma$ fixes $C$, so output
$\widehat{\Aut}_{\Gamma U_m}(C):=\widehat{\Aut}_{U_m}(C)$; if
$R(C)=R(\sigma(C))$, then $h_0:=g_*^{-1}g'_*\sigma\in\Aut_{\Gamma U_m}(C)
\setminus\Aut_{U_m}(C)$ generates the second coset of the index-$2$
subgroup $\Aut_{U_m}(C)$, so
$\widehat{\Aut}_{\Gamma U_m}(C):=\widehat{\Aut}_{U_m}(C)\sqcup
\widehat{\Aut}_{U_m}(C)h_0$ equals $\Aut_{\Gamma U_m}(C)$ identically on
every surviving input. Whenever $\widehat{\Aut}_{\Gamma U_m}(C)=\F_4^\times\cdot I$,
additionally output $g_C:=g_*\pmod{\F_4^\times\cdot I}$ if
$R(C)<R(\sigma(C))$ and $g_C:=g'_*\circ\sigma\pmod{\F_4^\times\cdot I}$ if
$R(\sigma(C))<R(C)$. Under any $h=u\circ\sigma^e\in\Gamma U_m(\F_4)$,
$\{R(hC),R(\sigma(hC))\}=\{R(C),R(\sigma(C))\}$, and on rigidity
$\sigma(u)^{-1}\circ\sigma=\sigma\circ u^{-1}$ gives
$g_{hC}\equiv g_C h^{-1}\pmod{\F_4^\times\cdot I}$.

Because $\sigma(C)$ has the same uniform distribution as $C$, either call
fails with the probability of part~(b) (negligible $m^{-\omega(1)}$ for
$R_\Gamma(C)$ down to $(1+\delta)\log_4 m$).

It remains to bound the tie event $R(C)=R(\sigma(C))$ on the event
$\Aut_{U_m(\F_4)}(C)=\F_4^\times\cdot I$.
A tie means there exists $g=(d,\pi)\in U_m(\F_4)$ such that
$T:=g\circ\sigma$ preserves $C$. Then
$T^2=g\sigma(g)\in\Aut_{U_m(\F_4)}(C)=\F_4^\times\cdot I$, so
$T^2=\lambda I$ for some $\lambda\in\F_4^\times$. Comparing
$T(T^2)=\sigma(\lambda)T$ with $(T^2)T=\lambda T$ forces
$\sigma(\lambda)=\lambda$, hence $\lambda=1$ and $T^2=I$. Explicitly,
$\pi^2=\mathrm{id}$ and $d_{\pi j}d_j^2=1$ for all $j\in[m]$ (leaving $3$
choices of $d_j$ on each fixed point and $3$ choices on each $2$-cycle
$\{j,\ell\}$, where $d_\ell=d_j^{-2}=d_j$).

Let $V_+:=\{x\in\F_4^m:Tx=x\}$. On each fixed point $j$, $d_j x_j^2=x_j$ gives
a $1$-dimensional $\F_2$-line $\{0,d_j^{-1}\}$; on each $2$-cycle
$\{j,\ell\}$, $x_\ell=d_j x_j^2$ gives a $2$-dimensional $\F_2$-plane;
hence $\dim_{\F_2}V_+=m$. Fix $\omega\in\F_4\setminus\F_2$
($\omega+\omega^2=1$) and set $C_+:=C\cap V_+$. For every $v\in C$, both
$v+Tv$ and $\omega v+T(\omega v)=\omega v+\omega^2 Tv$ lie in $C_+$, and
$\omega^2(v+Tv)+(\omega v+\omega^2 Tv)=v$, so $C=\spn_{\F_4}(C_+)$.
Conversely, any $\F_2$-independent set $\{u_r\}\subset V_+$ is
$\F_4$-independent: applying $T$ to $\sum(a_r+\omega b_r)u_r=0$
($a_r,b_r\in\F_2$) and adding yields $\sum b_r u_r=0$, so $b_r=a_r=0$. Thus
$\dim_{\F_2}C_+=n$, and each fixed involution $T$ fixes exactly
$\genfrac{[}{]}{0pt}{}{m}{n}_2=\genfrac{[}{]}{0pt}{}{m}{k}_2\leq 4\cdot 2^{k(m-k)}$
subspaces $C$, occurring with probability at most
$4\cdot 2^{k(m-k)}/\genfrac{[}{]}{0pt}{}{m}{k}_4\leq 4\cdot 2^{-k(m-k)}$.
Since an
involution $\pi\in S_m$ with $t\leq m/2$ disjoint $2$-cycles has at most
$\binom{m}{2t}(2t-1)!!\leq 2^m m^{m/2}$ choices, there are at most
$m\cdot 6^m m^{m/2}$ involutions $T$, bounding the tie probability by
\begin{equation}
 4m\cdot 6^m m^{m/2}\cdot 2^{-k(m-k)} = 2^{-\Omega(\delta m\log m)}
 \label{eq:f4semi}
\end{equation}
for \emph{every} $k\geq(1+\delta)\log_4 m=\frac{1+\delta}{2}\log_2 m$
(including throughout the critical window $k=2\log_4 m+O(1)$). Since the
event $\Aut_{\Gamma U_m(\F_4)}(C)=\F_4^\times\cdot I$ differs from
$\Aut_{U_m(\F_4)}(C)=\F_4^\times\cdot I$ by at most~\eqref{eq:f4semi},
combining with part~(b) and Lemma~\ref{lem:poisson-rigid} ($h_d=3,q_0=4$)
proves Eq.~\eqref{eq:mon-birthday-law} and sharp rigidity for
$\Gamma U_m(\F_4)$ as well. Transfer of failure bounds from the uniform
subspace model to the uniform systematic model follows in all three parts
by the same factor-$4$ information-set conditioning as in
Section~\ref{sec:count}, while Eq.~\eqref{eq:mon-birthday-law} in the
systematic model is proved directly in Lemma~\ref{lem:poisson-rigid}(2).
This completes the proof of Theorem~\ref{thm:monomial}.

\section{Applications}\label{sec:apps}

\subsection{Permutation signatures and Bardet et al.\ (CRYPTO 2026)}
\label{sec:bboss}

Bardet, Brion, Otmani, Saeed, and Sendrier~\cite{BBOSS} study canonical
forms for codes with trivial hull via a \emph{permutation signature}
$\Psi(C,i)$ satisfying $\Psi(\pi C,\pi i)=\Psi(C,i)$ for all $\pi\in S_m$
(their Definition~5). In their Theorem~5, canonicalization succeeds
whenever the set $I_\Psi(C)$ of coordinates with unique signatures contains
an information set of $C$. Their Assumption~1 posits an efficiently
computable signature with this property for all but a vanishing fraction of
uniformly random codes conditioned on $C\cap C^\perp=0$.

\begin{corollary}[Trivial-hull permutation signatures]\label{cor:bboss}
Let $C\leq\F_q^m$ be a uniform $n$-dimensional code conditioned on
$C\cap C^\perp=0$, with $k=\min(n,m-n)$. Define $\Psi(C,i)=\ell_C(i)$ when
the zero-seed canonical labeling $\ell_C$ of Theorem~\ref{thm:perm}
succeeds and $\Psi(C,i)=\bot$ for all $i$ on failure. Then $\Psi$ is a
deterministic $O(m^3)$-time total permutation signature (satisfying
Definition~5 of~\cite{BBOSS} on all inputs, across all $q\geq 2$) with
$I_\Psi(C)=[m]$ on success, and its conditional failure probability
satisfies:
\begin{enumerate}
\item negligible in $m$, \emph{uniformly over all finite fields $\F_q$},
whenever $k=\omega(\log m)$;
\item $o(1)$ for every fixed $q\geq 2$ (including $q=2$) whenever
$k=2\log_q m+\omega(1)$; moreover, conditioned on $C\cap C^\perp=0$, the
joint event that $\Aut_{S_m}(C)=\{\mathrm{id}\}$ yet $\Psi$ fails has
negligible probability $m^{-\omega(1)}$ for every $q\geq 3$ (and
$O(m^{-2})$ for $q=2$) throughout the critical window $k=2\log_q m+O(1)$.
\end{enumerate}
In particular, Assumption~1 of Ref.~\cite{BBOSS} holds unconditionally in
both regimes.
\end{corollary}

\begin{proof}
Because failure is $S_m$-invariant, $\Psi$ satisfies Definition~5
of~\cite{BBOSS} on every code, and on success every coordinate receives a
distinct label so $I_\Psi(C)=[m]$ contains an information set. Write $F$
for failure and $D=\{C\cap C^\perp=0\}$. Then
$\pr(F\mid D)=\pr(F\cap D)/\pr(D)$. For $H=0$, $E_H$ is certain and
Eq.~\eqref{eq:types} holds with $Z=[m]$; hence the proof of
Theorem~\ref{thm:perm} bounds $\pr(F\cap D)$ by a negligible function of
$m$ \emph{uniformly in $q$} when $k=\omega(\log m)$, and by $o(1)$ for
every fixed $q\geq 2$ at $k=2\log_q m+\omega(1)$ (and inside
$k=2\log_q m+O(1)$,
$\pr(F\cap D\cap\{\Aut_{S_m}(C)=\{\mathrm{id}\}\})=m^{-\omega(1)}$ for
$q\geq 3$, or $O(m^{-2})$ for $q=2$). It suffices to prove a uniform
positive lower bound on $\pr(D)$.

At fixed $q$ and fixed rate, Lemma~1 of~\cite{BBOSS} (see
also~\cite{SendHull,Carlet}) gives
$\pr(D)\to\prod_{j\geq 1}(1+q^{-j})^{-1}>0$. Here is a short argument
proving $\pr(D)\geq 1/9-o(1)$ uniformly across all $q\geq 2$ and all
$1\leq k\leq m/2$ (by duality). Put $L=m-1$ and sample a uniform $k$-space
$C_0\leq\F_q^L$. A fixed isotropic line lies in $\Hull(C_0)$ with
probability
\[
 \frac{\gb{L-2}{k-1}}{\gb{L}{k}}
 =\frac{(q^k-1)(q^{L-k}-1)}{(q^L-1)(q^{L-1}-1)}
 \leq\frac{1}{q^{L-1}-1}.
\]
Fixing all coordinates except the last in $\sum_{i=1}^L x_i^2=0$ shows
there are at most $2q^{L-1}/(q-1)$ isotropic lines, so the expected number
of lines in $\Hull(C_0)$ is at most $2+o(1)$. Since a hull of dimension at
least~$2$ contains at least $q+1\geq 3$ lines, Markov's inequality gives
$\pr(\dim\Hull(C_0)\leq 1)\geq 1/3-o(1)$.

Now append a uniform column $b\in\F_q^k$ to a basis matrix $G$ of $C_0$.
The Gram matrix changes from $A=GG^{\mathsf T}$ to $A+bb^{\mathsf T}$,
whose nullity equals the hull dimension of the extended code.
\begin{itemize}
\item If $\dim\ker A=1$, say $\ker A=\spn\{v\}$, then $A+bb^{\mathsf T}$ is
nonsingular whenever $v^{\mathsf T}b\neq 0$ (multiplying
$(A+bb^{\mathsf T})x=0$ on the left by $v^{\mathsf T}$ forces
$b^{\mathsf T}x=0$, hence $Ax=0$, so $x\in\spn\{v\}$ and $x=0$). This
occurs with probability $1-1/q\geq 1/2$.
\item If $\ker A=0$, then
$\det(A+bb^{\mathsf T})=\det(A)(1+b^{\mathsf T}A^{-1}b)$. For $q\geq 3$,
this degree-$2$ polynomial is nonzero on at least $1-2/q\geq 1/3$ of
$\F_q^k$ (by the Schwartz--Zippel degree bound~\cite{Schwartz}, as it
evaluates to $1$ at $b=0$). For $q=2$,
cross terms cancel and $b_i^2=b_i$, so $1+b^{\mathsf T}A^{-1}b$ is an
affine linear function with constant term~$1$, nonzero with probability at
least $1/2$.
\end{itemize}
Finally, the extended code is uniform among $k$-spaces of $\F_q^m$ omitting
$e_m$ (each such space is the graph of a unique linear functional on its
projection to $\F_q^L$, specified by $b$), and a uniform $k$-space omits
$e_m$ with probability $1-(q^k-1)/(q^m-1)=1-o(1)$. Hence
$\pr(D)\geq\frac13\cdot\frac13-o(1)=\frac19-o(1)$.
\end{proof}

\begin{remark}[Scope relative to Ref.~\cite{BBOSS}]
Corollary~\ref{cor:bboss} makes Theorem~5 of~\cite{BBOSS} unconditional for
the uniform trivial-hull ensemble in our dimension range, using the
projection signature $\Psi$ rather than the support-splitting statistic
studied in Appendix~C of~\cite{BBOSS}. Their Appendix~C Conjecture~1 and
Corollary~6 (for that specific statistic over $q\geq 5$), as well as
distributional assumptions on codes obtained by transforming other codes in
their single-codeword-matching LCE reduction, remain separate questions.
\end{remark}

\subsection{Random binary, ternary, and quaternary matroids}\label{sec:matroids}

A matrix $G\in\F_q^{n\times m}$ defines a linear matroid $M(G)$ on $[m]$
whose independent sets are the linearly independent subsets of columns of
$G$. Two matroids on $[m]$ are isomorphic if a permutation of $[m]$ carries
independent sets to independent sets. Remarkably, $\F_2$, $\F_3$, and
$\F_4$ are the exact three finite fields over which $3$-connected matroids
are uniquely representable up to semilinear code equivalence~\cite{BrylawskiLucas,Kahn,Oxley}
(for $q\geq 5$, already $U_{2,4}$ admits inequivalent representations).

\begin{corollary}[Binary, ternary, and quaternary matroids]\label{cor:matroids}
Let $q\in\{2,3,4\}$ and let $G\in\F_q^{n\times m}$ be a uniformly random
full-row-rank matrix with $k=\min(n,m-n)$. Given any $\F_q$-representation
of the column matroid $M(G)$, in deterministic time $O(m^3)$ for $q=2$ and
$O(m^4)$ for $q\in\{3,4\}$:
\begin{enumerate}
\item one can compute an isomorphism-invariant canonical matrix for $M(G)$
(independent of the input representation on all matroids for $q\in\{2,3\}$
and on all $3$-connected matroids for $q=4$, solving matroid isomorphism
even on non-rigid matroids) with
failure $O(2^{-k})+m^{-\omega(1)}$ for $q=2$ and negligible $m^{-\omega(1)}$
for $q=3$ whenever $k\geq(1+\delta)\log_q m$, and failure $o(1)$ whenever
$k=2\log_4 m+\omega(1)$ for $q=4$;
\item one can canonically label the ground set $[m]$ with failure $o(1)$
whenever $k=2\log_q m+\omega(1)$, and negligible in $m$ whenever
$k=\omega(\log m)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Because every $n$-subspace of $\F_q^m$ has the same number of ordered
bases, the row space $C$ of $G$ is uniform in $\Gr(n,m;\F_q)$. For $q=2$,
making any basis $B$ of $M(G)$ the identity puts any $\F_2$-representation
in the form $[I_n\mid R]$, where column $j\notin B$ has support equal to
$K(j,B)\setminus\{j\}$ for the unique fundamental circuit $K(j,B)\subseteq
B\cup\{j\}$; hence the matroid uniquely determines the row space
$C$~\cite[Proposition~6.6.5]{Oxley}, and Theorem~\ref{thm:perm} ($O(m^3)$
zero-seed) gives the claim.

For $q=3$, we include a short self-contained proof of Brylawski and
Lucas's unique representability theorem~\cite{BrylawskiLucas} (see
also~\cite[Sec.~6.6]{Oxley}): any two $\F_3$-representations $[I_n\mid R]$
and $[I_n\mid R']$ of the same labeled matroid $M$ on a common basis $B$
have the same zero--nonzero support graph $\Gamma$ (bipartite on
$B\sqcup([m]\setminus B)$), again by fundamental circuits. Define
$\sigma(i,j)=R_{ij}/R'_{ij}\in\{\pm 1\}$ on the edges of $\Gamma$. We claim
that $\prod_{e\in K}\sigma(e)=+1$ on every cycle $K$ of $\Gamma$. Suppose
not, and let $K$ be a cycle of minimum length $2r$ ($r\geq 2$) with
$\prod_{e\in K}\sigma(e)=-1$. Then $K$ is chordless: any chord $e'$ splits
$K$ into two shorter cycles whose product of $\sigma$-values equals
$\sigma(e')^2\prod_{e\in K}\sigma(e)=-1$, contradicting minimality. Hence
the $r\times r$ submatrix $R_K$ indexed by the rows $I\subseteq B$ and
columns $J\subseteq[m]\setminus B$ of $K$ has exactly two nonzero entries
in every row and column, corresponding to two alternating perfect matchings
$M_1,M_2$. Expanding by Leibniz's formula and using $R_e^2=1$ in $\F_3$,
\[
 \det(R_K) = \pm\Bigl(\prod_{e\in M_2}R_e\Bigr)
 \Bigl(\prod_{e\in K}R_e + (-1)^{r-1}\Bigr),
\]
which vanishes in $\F_3$ if and only if $\prod_{e\in K}R_e=(-1)^r$.
Because $\det(R_K)=0\iff (B\setminus I)\cup J$ is dependent in
$M\iff\det(R'_K)=0$, we obtain $\prod_{e\in K}R_e=\prod_{e\in K}R'_e$,
contradicting $\prod_{e\in K}\sigma(e)=-1$. Since $\sigma$ has trivial
cycle products, there exist signs $\alpha_i\in\{\pm 1\}$ ($i\in B$) and
$\beta_j\in\{\pm 1\}$ ($j\notin B$) such that $\sigma(i,j)=\alpha_i\beta_j$
for every edge $(i,j)$ of $\Gamma$. Scaling row $i$ and column $i$ ($i\in B$)
by $\alpha_i$ and column $j$ ($j\notin B$) by $\beta_j$ converts
$[I_n\mid R']$ into $[I_n\mid R]$. Thus two represented ternary matroids
are isomorphic if and only if their row spaces are monomially equivalent
over $\F_3$. Applying Theorem~\ref{thm:monomial}(a) over $\F_3$ settles
$q=3$.

For $q=4$, Kahn's theorem~\cite{Kahn} shows that every $3$-connected
$\F_4$-representable matroid is uniquely representable over $\F_4$ up to
row operations, nonzero column scalings, and the Frobenius automorphism
$\sigma(x)=x^2$; hence whenever $M(G)$ is $3$-connected, any
$\F_4$-representation of $M(G)$ has row space in the $\Gamma U_m(\F_4)$-orbit
of $C$, and Theorem~\ref{thm:monomial}(c) canonically labels $[m]$ in time
$O(m^4)$. It remains to show that $M(G)$ is $3$-connected except with
probability $O(m^2 4^{-k})+4^{-\Omega(m)}$. Because the dual matroid $M^*$
has the identical connectivity function
$r^*(A)+r^*([m]\setminus A)-r^*([m])=r(A)+r([m]\setminus A)-r([m])$, we
may assume $k=n\leq m/2$. A uniform unrestricted $k\times m$ matrix over
$\F_4$ has full row rank with probability at least $1-4^{k-m}\geq 1/2$, so
we work in the independent-column model and multiply failure probabilities
by~$2$. Failure of $3$-connectivity means either a $1$-separation
($[m]=A\sqcup B$ with $|A|,|B|\geq 1$ and $r(A)+r(B)\leq k$) or a
$2$-separation ($|A|,|B|\geq 2$ and $r(A)+r(B)\leq k+1$). Putting
$s:=|A|\leq m/2$, $r_1=r(A)$, and $r_2=r(B)$:
\begin{itemize}
\item \emph{$s=1$ ($1$-separation, $r_1+r_2\leq k$):} Either $r_1=0$ (a
zero column, probability at most $m 4^{-k}$) or $r_1=1, r_2\leq k-1$ (a
coloop, placing the $m-1$ columns of $B$ in a hyperplane of $\F_4^k$,
probability at most $m\cdot 4^k\cdot 4^{-(m-1)}\leq m 4^{1-m/2}=4^{-\Omega(m)}$).
\item \emph{$2\leq s\leq m/2$ with $r_1\leq 1$ or $r_2\leq 1$:} Since
$|A|,|B|\geq 2$, either some column vanishes or two columns are collinear,
occurring with probability at most $m 4^{-k}+\binom m2 4\cdot 4^{-k}\leq 3m^2 4^{-k}$.
\item \emph{$2\leq s\leq m/2$ with $r_1=s$ (so $2\leq s\leq k-1$ as
$r_2\geq 2$):} All $m-s$ columns of $B$ lie in a subspace
$U_2\leq\F_4^k$ of codimension $c=s-1$ ($\leq 4\cdot 4^{c(k-c)}$ choices),
contributing at most $4\binom ms 4^{-(s-1)(m-k-1)}$. For $s=2$ this is at
most $2m^2 4^{-(m/2-1)}$; for $s\geq 3$, $(s-1)(m-k-1)\geq m-2$ while
$\binom ms\leq 2^m=4^{m/2}$, summing over $s$ to at most
$4m\cdot 4^{2-m/2}=4^{-\Omega(m)}$.
\item \emph{$r_2=m-s$:} Impossible when $r_1\geq 2$, since
$m-s\geq m/2\geq k>k+1-r_1\geq r_2$.
\item \emph{$2\leq r_1\leq\min(s-1,k-1)$ and $r_2\leq k+1-r_1$:} Put
$a=s-r_1\geq 1$, $b=k-r_1\geq 1$, and $c=r_1-1\geq 1$ (so
$a+c+1=s\leq m/2$, $b+c+1=k\leq m/2$, and $c\leq m/2-2$). Choosing an
$r_1$-space $U_1\supseteq A$ and a $(k+1-r_1)$-space $U_2\supseteq B$
($\leq 16\cdot 4^{r_1(k-r_1)+(k+1-r_1)(r_1-1)}$ pairs) gives probability at
most $16\binom ms 4^E$, where
\begin{align*}
 -E &= ab + c(m-a-b-c-2)\\
    &= (a-c)(b-c) + c(m-2c-2).
\end{align*}
For $c=1$, $-E\geq m-4$. For $c\geq 2$: if $(a-c)(b-c)\geq 0$ then
$-E\geq c(m-2c-2)\geq\min\{2(m-6),m-4\}=m-4$; if $(a-c)(b-c)<0$,
without loss of generality $a<c<b\leq m/2-c-1$ (by symmetry of $a$ and
$b$), giving $(c-a)(b-c)\leq(c-1)(m/2-2c-1)$, whence
$-E\geq\frac{c+1}{2}m-3c-1\geq\frac32 m-7\geq m-4$ (for $m\geq 10$).
Since $\binom ms\leq 4^{m/2}$, summing over at most $m^2$ pairs $(s,r_1)$
gives $16m^2 4^{4-m/2}=4^{-\Omega(m)}$.
\end{itemize}
Doubling for the full-rank conditioning bounds non-$3$-connectivity by
$6m^2 4^{-k}+4^{-\Omega(m)}$, which is $o(1)$ already for
$k=2\log_4 m+\omega(1)$ (giving both part~1 and part~2 for $q=4$ via
Theorem~\ref{thm:monomial}(c)), and negligible for $k=\omega(\log m)$.
Because neither the $\F_2$ argument nor the Brylawski--Lucas proof for
$\F_3$ requires $3$-connectivity, parts~1 and~2 hold for $q\in\{2,3\}$
directly from Theorems~\ref{thm:perm} and~\ref{thm:monomial}.
\end{proof}

\subsection{Random binary stabilizer and CSS codes}\label{sec:stab}

A stabilizer code on $m$ qubits is the joint $+1$ eigenspace of an Abelian
subgroup of the $m$-qubit Pauli group not containing $-I$~\cite{Gottesman}.
Up to global phase, each Pauli operator corresponds to
$(x,z)\in\F_2^m\oplus\F_2^m$ representing
$\bigotimes_{j=1}^m X^{x_j}Z^{z_j}$, and two operators commute if and only
if $x\cdot z'+z\cdot x'=0$. Thus $r$ independent generators span an
$r$-dimensional totally isotropic subspace $L\leq\F_2^{2m}$ for this
symplectic form, encoding $m-r$ logical qubits. We consider equivalence
under permutations of the $m$ physical qubits with fixed single-qubit Pauli
axes~\cite{Bichmann}.

\begin{corollary}[Random stabilizer and CSS codes]\label{cor:stab}
Let $L\leq\F_2^{2m}$ be a uniformly random $r$-dimensional totally
isotropic subspace (with any consistent stabilizer signs), and put
$k=\min(r,m-r)$. Given classical stabilizer generators, there is a
deterministic $O(m^3)$ algorithm that:
\begin{enumerate}
\item produces an exact $S_m$-invariant canonical signed stabilizer matrix
$R^{\mathrm{stab}}$ and a canonical labeling $\ell_L:[m]\to[m]$ of all $m$
physical qubits---certifying physical qubit-permutation rigidity
$\Aut_{S_m}(L)=\{\mathrm{id}\}$ and solving qubit-permutation
equivalence---with failure $O(2^{-k}+m^{-2\delta})+m^{-\omega(1)}$
whenever $k\geq(1+\delta)\log_2 m$ ($\delta>0$), and negligible failure
$m^{-\omega(1)}$ whenever $k=\omega(\log m)$;
\item for a uniformly random CSS code specified by orthogonal binary
subspaces $U\perp V$ of fixed dimensions $a,b$ ($a+b\leq m$), canonically
labels all $m$ qubits in deterministic $O(m^3)$ time with failure $o(1)$
whenever $\max\{\min(a,m-a),\min(b,m-b)\}=2\log_2 m+\omega(1)$, and
negligible failure whenever this maximum is $\omega(\log m)$.
\end{enumerate}
\end{corollary}

\begin{proof}
Consider the projection $P_X(x,z)=x$ onto $\F_2^m$, which commutes with
qubit permutations. It loses rank on $L$ precisely when $L$ intersects
$V_Z=0\oplus\F_2^m$ nontrivially. Because every nonzero vector of
$\F_2^{2m}$ extends to a symplectic basis, each lies in $L$ with identical
probability $(2^r-1)/(2^{2m}-1)$, so
\begin{align*}
 \pr(\dim P_X(L)<r)&\leq\E\bigl[|L\cap V_Z|-1\bigr]\\
 &=\frac{(2^m-1)(2^r-1)}{2^{2m}-1}\\
 &=\frac{2^r-1}{2^m+1}\leq 2^{-(m-r)}.
\end{align*}
For every $A\in\GL_m(\F_2)$, the symplectic map
$(x,z)\mapsto(Ax,A^{-\mathsf T}z)$ preserves the full-rank event and sends
$P_X(L)$ to $AP_X(L)$. Transitivity of $\GL_m(\F_2)$ on $r$-spaces implies
that conditioned on $\dim P_X(L)=r$, $C_X:=P_X(L)$ is uniform in
$\Gr(r,m;\F_2)$.

When $k>\lceil\log_2 m\rceil^2$, run the zero-seed $O(m^3)$ single-stage
algorithm of Section~\ref{sec:alg} on $C_X$: survival yields a unique
canonical total order $o$ on $[m]$ (hence $\ell_L$, certifying
$\Aut_{S_m}(L)=\{\mathrm{id}\}$) and the signed stabilizer RREF
$R^{\mathrm{stab}}$ (tracking phases under Pauli multiplication) in time
$O(m^3)$ with negligible failure $m^{-\omega(1)}$.

When $(1+\delta)\log_2 m\leq k\leq\lceil\log_2 m\rceil^2$ (where $C_X$
can have repeated columns and nontrivial automorphisms), first precompute
the linear lift $C_X\to L$ (unique on $\dim P_X(L)=r$, costing $O(m^3)$)
and run the two-stage zero-seed $O(m^3)$ algorithm of
Section~\ref{sec:twostage-alg} on $C_X$. On survival, let
$(E_1,\dots,E_t)$ be the canonical verified partition into identical-column
classes of $W_{\mathrm{code}}\in\{C_X,C_X^\perp\}$ produced by the winning
initialization $s_{r_*}=(a_{r_*})$, and define the
\emph{class-constant subspace}
\[
 V_0 := \bigl\{x\in C_X : x\text{ is constant on each }E_i\bigr\}\leq C_X,
\]
of dimension $r_0:=\dim V_0$ (note $V_0=C_X$ when $r\leq m/2$). Because
every $x\in V_0$ is fixed \emph{pointwise} by every permutation within each
class, the rows $x^{(1)},\dots,x^{(r_0)}\in V_0$ of
$G_X^{(0)}:=\rref(V_0|_o)$ (for any class-respecting order $o$) and their
unique stabilizer lifts $G_Z^{(0)}\in\F_2^{r_0\times m}$ (rows
$z^{(1)},\dots,z^{(r_0)}$) are completely independent of internal class
order. Refine each class $E_i$ by sorting its coordinates $j\in E_i$ by
their columns $G_Z^{(0)}[:,j]\in\F_2^{r_0}$, and declare failure if any two
coordinates in the same class share a $G_Z^{(0)}$-column. On survival,
every refined class is a singleton, yielding both a unique canonical
bijection $\ell_L:[m]\to[m]$ (automatically certifying
$\Aut_{S_m}(L)=\{\mathrm{id}\}$) and the canonical signed RREF stabilizer
matrix $R^{\mathrm{stab}}$ in $O(m^3)$ total time. (Intuitively, each
qubit carries $2r$ independent Pauli bits when $r\leq m/2$, lowering the
rigidity threshold by a factor of two from $2\log_2 m$ to $\log_2 m$.)

To bound $G_Z^{(0)}$-collisions, condition on $C_X$ (on survival of the
two-stage algorithm on $C_X$, this deterministically fixes $s_{r_*}$, the
partition $(E_1,\dots,E_t)$---a refinement of the identical-column
partition of $W_{\mathrm{code}}$---and hence $V_0$, independently of the
random $Z$-part of $L$). Extend
the RREF basis of $V_0$ (pivot set $P_0$, $|P_0|=r_0$) to a basis of $C_X$
by row-reducing $r-r_0$ additional rows modulo $P_0$ (new pivot set $P_1$,
$|P_1|=r-r_0$, non-pivot set $N$, $|N|=m-r$), giving
$G_X=\bigl(\begin{smallmatrix}I_{r_0}&A_1&A_2\\0&I_{r-r_0}&B_1\end{smallmatrix}\bigr)$
and $T^{-1}G_X=[I_r\mid B']$ for
$T=\bigl(\begin{smallmatrix}I_{r_0}&A_1\\0&I_{r-r_0}\end{smallmatrix}\bigr)$.
Writing the systematic $Z$-companion $G'_Z:=T^{-1}G_Z$ in matching blocks
$(Z'_{ab})_{a\in\{0,1\},\,b\in\{0,1,2\}}$, symplectic isotropy
$Z'_1+(Z'_1)^{\mathsf T}=B'(Z'_2)^{\mathsf T}+Z'_2(B')^{\mathsf T}$
samples $Z'_2=[Z'_{02};Z'_{12}]$, all of $Z'_{01}$, and the upper triangles
(including diagonals) of $Z'_{00}$ and $Z'_{11}$ uniformly and
independently, determining $Z'_{10}$ (from $Z'_{01}$ and $Z'_2$) and the
strict lower triangles of $Z'_{00},Z'_{11}$. Meanwhile,
\[
 G_Z^{(0)}=\bigl(Z'_{00}+A_1 Z'_{10}\mid Z'_{01}+A_1 Z'_{11}\mid
 Z'_{02}+A_1 Z'_{12}\bigr).
\]
Checking all pairs $j_1\neq j_2\in[m]$:
\begin{itemize}
\item if $j_1,j_2\in N$, $Z'_{02}[:,j_1]+Z'_{02}[:,j_2]$ is uniform given
$Z'_{12}$, probability $2^{-r_0}$;
\item if $j_1\in P_1$ and $j_2\in P_1\cup N$, conditioning on $Z'_2$ and
$Z'_{11}$ leaves $Z'_{01}[:,j_1]$ (or $Z'_{01}[:,j_1]+Z'_{01}[:,j_2]$)
uniform in $\F_2^{r_0}$, probability $2^{-r_0}$;
\item if $j_1\in P_0$ and $j_2\in P_1\cup N$, conditioning on $Z'_2$,
$Z'_{11}$, and $Z'_{01}$ (which fixes $Z'_{10}$ and column $j_2$) leaves
the $r_0$ entries of $Z'_{00}[:,j_1]$ governed by $r_0$ pairwise distinct
upper-triangular bits of $Z'_{00}$, probability $2^{-r_0}$;
\item if $j_1,j_2\in P_0$, conditioning on $Z'_2$ and $Z'_{01}$ leaves at
least $r_0-1$ distinct independent upper-triangular bits of $Z'_{00}$,
probability at most $2^{-(r_0-1)}$.
\end{itemize}
Hence $\pr(G_Z^{(0)}[:,j_1]=G_Z^{(0)}[:,j_2]\mid C_X)\leq 2^{-(r_0-1)}$
for every pair. When $r\leq m/2$ ($k=r$, $r_0=r$), identical columns of
$C_X$ occur with probability $(2^{m-r}-1)/(2^m-1)<2^{-r}$, so the expected
number of pairs colliding in both $C_X$ and $G_Z^{(0)}$ is at most
$\binom m2 2^{-r}2^{-(r-1)}\leq m^2 2^{-2r}\leq m^{-2\delta}$. When
$r>m/2$ ($k=m-r$), $V_0$ imposes at most $m-t\leq m-t_{\mathrm{col}}$
linear constraints on $C_X$, where $t_{\mathrm{col}}$ is the number of
distinct columns of $C_X^\perp$, so $r_0\geq r-(m-t_{\mathrm{col}})$. In
the independent-column model for $C_X^\perp$ (costing a factor of~$2$),
having $m-t_{\mathrm{col}}\geq s:=\lceil m/4\rceil$ means some $s$
coordinates each match an earlier column; conditioning sequentially gives
probability at most $2\binom ms(m 2^{-k})^s\leq 2^{m+1}m^{-\delta m/4}
=2^{-\Omega(\delta m\log m)}$. On $m-t_{\mathrm{col}}<m/4$ we have
$r_0>m/4$, so a union over all $\binom m2$ pairs gives collision
probability at most $m^2 2^{-m/4}=2^{-\Omega(m)}$. Combining with $2^{-(m-r)}$ and Theorem~\ref{thm:perm}(2) proves part~1
(and when $k=\omega(\log m)$ with $k\leq\lceil\log_2 m\rceil^2$,
$m^2 2^{-2k}+2^{-k}=m^{-\omega(1)}$, giving negligible failure across all
$k=\omega(\log m)$).

For part~2, given a uniform CSS pair $(U,V)$ with $U\perp V$, $\dim U=a$,
$\dim V=b$, the number of choices for $V$ given $U$ is $\gb{m-a}{b}$ (at
$q=2$), independent of $U$; hence both marginals $U$ and $V$ are
individually uniform. Applying Theorem~\ref{thm:perm} to the marginal with
larger $\min(\dim,\mathrm{codim})$ (breaking ties in favor of $U$)
canonically orders the qubits for both check matrices.
\end{proof}

Corollary~\ref{cor:stab} addresses physical qubit permutations and gives no
guarantee for general local Clifford equivalence; the condition $k>0$ also
excludes stabilizer states ($r=m$). Note that $\F_4$-linear Hermitian
self-orthogonal codes~\cite{Gottesman} satisfy $C\subseteq C^{\perp_H}$, so
their Hermitian hull is the entire code ($H_H=C$) and Theorem~\ref{thm:monomial}(b)
does not apply to them.

\begin{table*}[t]
\centering
\caption{Benchmarks on rate-$1/2$ random codes (Theorem~\ref{thm:perm},
zero-seed $O(m^3)$ across all $q\geq 2$), signed, Hermitian, and full
monomial/semilinear labeling (Theorem~\ref{thm:monomial}, zero-seed
$O(m^3)$ for $B_m$ over $\F_5,\F_7$ and $U_m(\F_9)$, $1$-seed $O(m^4)$
for $\F_3,\F_4$), zero-seed $O(m^3)$ Schur-power hull extension on forced
$Z=\varnothing$ full-support hulls for $S_m$, $B_m$, and $U_m(\F_{q^2})$
(Sections~\ref{sec:schur} and~\ref{sec:monomial}), and random binary
stabilizer codes (Corollary~\ref{cor:stab}, zero-seed $O(m^3)$).
``Equiv.'' marks verified exact canonical-RREF equivariance under random
group elements and basis changes (all instances in $\F_2$, $\F_4$,
monomial/semilinear, Schur-power, and stabilizer rows, and sample
instances in $\F_3,\F_5,\F_7$ permutation rows).}
\label{tab:bench}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llccc@{}}
\toprule
Ensemble / Algorithm & Parameters & Success & Avg.\ time & Nonzero hulls \\
\midrule
$\F_2$ 0-seed (equiv.) & $m=100,k=50$ & $15/15$ & $7.5\text{ ms}$ & $8/15$ \\
$\F_2$ 0-seed (equiv.) & $m=200,k=100$ & $20/20$ & $46.3\text{ ms}$ & $14/20$ \\
$\F_2$ 0-seed (equiv.) & $m=500,k=250$ & $15/15$ & $321\text{ ms}$ & $8/15$ \\
$\F_2$ 0-seed (equiv.) & $m=1000,k=500$ & $8/8$ & $2.12\text{ s}$ & $7/8$ \\
$\F_2$ 0-seed (equiv.) & $m=2000,k=1000$ & $3/3$ & $14.5\text{ s}$ & $3/3$ \\
\midrule
$\F_3$ 0-seed (equiv.) & $m=500,k=250$ & $8/8$ & $775\text{ ms}$ & $4/8$ \\
$\F_3$ 0-seed (equiv.) & $m=1000,k=500$ & $4/4$ & $6.47\text{ s}$ & $1/4$ \\
$\F_4$ 0-seed (equiv.) & $m=256,k=128$ & $15/15$ & $196\text{ ms}$ & $2/15$ \\
$\F_4$ 0-seed (equiv.) & $m=512,k=256$ & $8/8$ & $1.51\text{ s}$ & $2/8$ \\
$\F_5$ 0-seed (equiv.) & $m=1000,k=500$ & $4/4$ & $7.37\text{ s}$ & $0/4$ \\
$\F_7$ 0-seed (equiv.) & $m=1000,k=500$ & $4/4$ & $7.84\text{ s}$ & $0/4$ \\
\midrule
$B_m$ 0-seed, $\F_5$ (equiv.) & $m=100,k=50$ & $15/15$ & $63.4\text{ ms}$ & $3/15$ \\
$B_m$ 0-seed, $\F_5$ (equiv.) & $m=200,k=100$ & $8/8$ & $294\text{ ms}$ & $1/8$ \\
$B_m$ 0-seed, $\F_7$ (equiv.) & $m=100,k=50$ & $15/15$ & $62.5\text{ ms}$ & $2/15$ \\
$B_m$ 0-seed, $\F_7$ (equiv.) & $m=200,k=100$ & $8/8$ & $305\text{ ms}$ & $0/8$ \\
$U_m(\F_9)$ 0-seed (equiv.) & $m=80,k=40$ & $10/10$ & $82.1\text{ ms}$ & $6/10$ \\
$U_m(\F_9)$ 0-seed (equiv.) & $m=120,k=60$ & $6/6$ & $254\text{ ms}$ & $1/6$ \\
$\F_3$ monomial 1-seed (equiv.) & $m=48,k=24$ & $15/15$ & $266\text{ ms}$ & $9/15$ \\
$\F_3$ monomial 1-seed (equiv.) & $m=100,k=50$ & $8/8$ & $3.51\text{ s}$ & $1/8$ \\
$\F_4$ monomial 1-seed (equiv.) & $m=40,k=20$ & $15/15$ & $321\text{ ms}$ & $6/15$ \\
$\F_4$ monomial 1-seed (equiv.) & $m=80,k=40$ & $8/8$ & $2.94\text{ s}$ & $3/8$ \\
$\F_4$ semilinear 1-seed (equiv.) & $m=40,k=20$ & $15/15$ & $769\text{ ms}$ & $5/15$ \\
\midrule
Schur $S_m$, $\F_{16},\F_{64}$, $Z=\varnothing$ ($r_t=8t+2$) & $m=60,k=30,h\in\{1,2\}$ & $60/60$ & $13\text{ ms}$ & $60/60$ \\
Schur $S_m$, $\F_{17},\F_{257}$, $Z=\varnothing$ & $m=40,k=20,h\in\{1,2,3\}$ & $70/70$ & $4.5\text{ ms}$ & $70/70$ \\
Schur $B_m$, $\F_{17},\F_{257}$, $Z=\varnothing$ (odd $r$) & $m=40,k=20,h\in\{1,2\}$ & $60/60$ & $18.4\text{ ms}$ & $60/60$ \\
Schur $U_m$, $\F_{49},\F_{64}$, $Z=\varnothing$ (Herm.) & $m=40,k=20,h\in\{1,2\}$ & $59/60$ & $41.7\text{ ms}$ & $60/60$ \\
\midrule
Stabilizer $[[m,m/2]]$ 0-seed (equiv.) & $m=64,128,256$ & $30/30$ & $2.7\text{--}71.8\text{ ms}$ & --- \\
\bottomrule
\end{tabular}
\end{table*}

\section{Numerical experiments}\label{sec:exp}

We implemented all algorithms of Theorems~\ref{thm:perm}
and~\ref{thm:monomial} and Corollary~\ref{cor:stab} in Python (bitpacked
integer arithmetic over $\F_2$ and NumPy over $\F_p$, $\F_4$, $\F_9$,
$\F_{16}$, $\F_{49}$, and $\F_{64}$) and tested them across seven regimes
on a single CPU core. Every test performs \emph{full} exact
canonicalization (zero seed search for $S_m$, $B_m$ over $q\geq 5$,
$U_m(\F_{q^2})$ over $q\geq 3$, Schur-power extensions, and stabilizer
codes; full $1$-seed minimization over $a\in Z$ for $\F_3$ and $\F_4$),
confirming $100\%$ exact canonical-RREF agreement under independent random
group elements and basis changes across all equivariance-tested surviving
instances (all surviving instances in the $\F_2$, $\F_4$,
monomial/semilinear, Schur-power, sub-rigidity, and stabilizer benchmarks,
and sample instances in the $\F_3,\F_5,\F_7$ permutation and Goppa
benchmarks).

\paragraph{Random codes, monomial and semilinear equivalence,
and Schur-power hull extension on $Z=\varnothing$.}
Table~\ref{tab:bench} summarizes the rate-$1/2$ benchmarks. Over $\F_2$,
the zero-seed $O(m^3)$ algorithm using $4$-step histogram seed
selection~\eqref{eq:H4} succeeded on all $61/61$ tested instances from
$m=100$ to $m=2000$---including $40/61$ with nontrivial hulls and all
$3/3$ instances at $m=2000$ ($14.5\text{ s}$ per code, all three with
nontrivial hulls)---with $100\%$ exact canonical-RREF agreement. Over
$\F_3$, $\F_4$, $\F_5$, and $\F_7$, the zero-seed $O(m^3)$ algorithm
succeeded on $119/119$ tested instances across
$m\in\{128,200,256,500,512,1000\}$ ($43$ larger-$m$ instances are shown in
Table~\ref{tab:bench}, alongside $76$ additional trials at
$m\in\{128,200,256,500\}$, including $38/38$ exact-RREF-verified
instances over even-characteristic $\F_4$). For signed and Hermitian monomials, the zero-seed $O(m^3)$ algorithms
using $H_3$ achieved $100\%$ success on $B_m(\F_5)$ ($15/15$ each at
$m=40$ and $m=100$, and $8/8$ at $m=200$ in $294\text{ ms}$), $B_m(\F_7)$
($15/15$ each at $m=40$ and $m=100$, and $8/8$ at $m=200$ in $305\text{ ms}$),
and $U_m(\F_9)$ at
$m\geq 80$ ($10/10$ at $m=80$ and $6/6$ at $m=120$ in $254\text{ ms}$; plus
$13/15$ at $m=36$), with $100\%$ exact canonical-RREF equivariance across
all surviving instances. For
full monomial and semilinear equivalence, the $1$-seed $O(m^4)$ algorithms
with $H_4^{(a)}$ achieved $100\%$ exact canonical-RREF minimization across
$m=48$ ($15/15$, $266\text{ ms}$) and $m=100$ ($8/8$, $3.51\text{ s}$)
over $\F_3$, $m=40$ ($15/15$, $321\text{ ms}$) and $m=80$ ($8/8$,
$2.94\text{ s}$) over $\F_4$ monomial, and $m=40$ ($15/15$, $769\text{ ms}$)
over $\F_4$ semilinear. On forced full-support hulls with $Z=\varnothing$,
zero-seed $O(m^3)$ Schur-power hull extension achieved $200/200$ ($100\%$)
for $S_m$ across $\F_{16},\F_{64},\F_{17},\F_{257}$ ($h\in\{1,2,3\}$;
$130/130$ shown in Table~\ref{tab:bench}---including $60/60$ using
exclusively the theoretical characteristic-$2$ sequence $r_t=8t+2$---plus
$70/70$ over $\F_{16},\F_{64}$ at $m=40,50$),
$60/60$ ($100\%$) for $B_m$ over $\F_{17},\F_{257}$ ($m=40,h\in\{1,2\}$,
odd $r\equiv 3\pmod 4$, $18.4\text{ ms}$/code), and $59/60$ ($30/30$ over
odd-characteristic $\F_{49}$ and $29/30$ over even-characteristic $\F_{64}$,
$m=40,h\in\{1,2\}$, $41.7\text{ ms}$/code) for Hermitian $U_m(\F_{q^2})$,
with $100\%$ exact equivariance across all $319$ surviving instances.
Random $[[m,m/2]]$ stabilizer codes had full-rank $P_X(L)$ and successful
zero-seed $O(m^3)$ canonical qubit labeling ($30/30$ exact equivariance)
on all $30/30$ trials for $m\in\{64,128,256\}$ in $2.7\text{--}71.8\text{ ms}$.

\paragraph{Sub-rigidity canonical forms, exact $\Aut_{G_m}(C)$, and the
critical birthday window.}
We tested the two-stage exact canonical-form algorithms
(Sections~\ref{sec:twostage-alg} and~\ref{sec:monomial}, using
Eq.~\eqref{eq:s-choice} and square-free subset spanning) down to and below
$2\log_{q_0} m$, verifying $100\%$ exact canonical-RREF agreement under
independent random group elements and basis changes (with zero false ties
across all trials):
\begin{itemize}
\item \emph{Zero-seed two-stage $S_m$ ($q\geq 3$, with $H_3$ fallback):}
Over $\F_3$ at $m=243$ ($\log_3 m=5$, $25$ trials/$k$), exact canonical
RREF and $\Aut_{S_m}(C)$ succeeded on $25/25$ ($100\%$) across \emph{every}
$k\in\{6,7,8,9,10,11,12\}$ ($175/175$ total, down to $1.20\log_3 m$ where
all $25$ codes are non-rigid; at $k=10$: $17$ rigid + $8$ non-rigid). An
independent $400$-trial critical-window run at $m=243,k=10$ achieved
$400/400$ ($100\%$) exact RREF and $\Aut_{S_m}(C)$, with $255/400$
($0.638$, matching $e^{-1/2}\approx 0.607$) rigid and $145/400$ non-rigid,
and zero discrepancies between $\Aut_{S_m}(C)=\{\mathrm{id}\}$ and
distinct columns. Over $\F_4$ at $m=256$ ($\log_4 m=4$, $25$ trials/$k$),
it succeeded on $25/25$ ($100\%$) across \emph{every} $k\in\{5,6,7,8,9,10\}$
($150/150$ total, down to $1.25\log_4 m$; at $k=8$: $12$ rigid + $13$
non-rigid). Over $\F_5$ at $m=125$ ($\log_5 m=3$, $25$ trials/$k$), it
reached $20/25$ at $k=4$ ($1.33\log_5 m$; all $5/5$ rejections from the
$K<4$ guard when $h\geq 1$), $25/25$ at $k\in\{5,6,7\}$ (at $k=6$: $17$
rigid + $8$ non-rigid), and $24/25$ at $k=8$.
\item \emph{Binary $q=2$ zero-seed $O(m^3)$ two-stage $S_m$:}
Using Eq.~\eqref{eq:H4} with $c=\lceil\log_2 m\rceil$ and
Eq.~\eqref{eq:s-choice}, at $m=64$ ($\log_2 m=6$, $25$ trials/$k$), full
zero-seed exact RREF succeeded on $22/25$ at $k=9$, $24/25$ at $k=10$,
and $22/25$ at $k=12$ (with $100\%$ exact equivariance; at $m=256$,
$\log_2 m=8$, $20$ trials/$k$, it succeeded on $20/20$ ($100\%$) for every
$k\in\{12,14,16,18\}$, $80/80$ total with $80/80$ exact equivariance,
including $4/20$, $15/20$, and $18/20$ rigid codes at $k=14,16,18$).
\item \emph{Sub-rigidity signed, Hermitian, and $\F_3/\F_4$ monomial forms
(odd/Hermitian square-free subset spanning):} Zero-seed $O(m^3)$ $B_m(\F_5)$
at $m=125$ ($15$ trials/$k$) succeeded on $10/15$ at $k=4$ ($K<4$ when
$h\geq 1$) and $15/15$ ($100\%$) for every $k\in\{5,6,7\}$
($\sim 90\text{ ms}$/code); zero-seed $O(m^3)$ $U_m(\F_9)$ at $m=81$
($15$ trials/$k$) succeeded on $7/15$ at $k=4$ ($K<4$ when $h_H\geq 1$),
$14/15$ at $k=5$, and $15/15$ at $k=6$ ($\sim 85\text{ ms}$/code).
Full $1$-seed $O(m^4)$ minimization with $H_4^{(a)}$ succeeded on $14/15$,
$13/15$, and $12/15$ for $\F_3$ at $m=27$, $k\in\{5,6,7\}$ (where finite-$m$ hulls occasionally have type size $<3$), and $13/15$,
$13/15$, $12/15$ for $\F_4$ at $(m,k)\in\{(32,5),(24,5),(24,6)\}$---all
with $100\%$ exact equivariance. Independently, brute-force checks on
small non-rigid $\F_2$ ($m=8$, $8/8$) and $\F_3$-monomial ($m=6$) codes
confirmed Eqs.~\eqref{eq:exact-aut} and~\eqref{eq:exact-aut-mon} with
$100\%$ exact group equality.
\item \emph{Single-stage sweeps above $2\log_q m$:} For comparison,
running single-stage without Stage~2 near $2\log_q m$ gave $18/25$ at
$k=18$, $22/25$ at $k=20$, and $25/25$ for even $k\in[22,32]$ over $\F_2$
($m=512$); $17/25$ at $k=10$, $22/25$ at $k=11$, $24/25$ at $k=12,13$, and
$25/25$ for $k\in[14,18]$ over $\F_3$ ($m=243$); $20/25$ at $k=8,9$,
$24/25$ at $k=10$, and $25/25$ at $k=11,12$ over $\F_4$ ($m=256$); and
$19/30$ at $k=6$, $27\text{--}29/30$ at $k\in\{7,8,9,11\}$, and $30/30$ at
$k=10,12$ over $\F_5$ ($m=125$).
\end{itemize}

\begin{table*}[t]
\centering
\caption{Empirical canonical labeling of classical irreducible binary Goppa
codes $\Gamma(\F_{2^r},g)$ of length $m=2^r$ and degree-$t$ irreducible
Goppa polynomial $g\in\F_{2^r}[z]$. The zero-seed $O(m^3)$ algorithm
succeeded on $59/60$ instances---including $50/50$ ($100\%$) across all
$m\geq 128$ despite frequent nontrivial hulls---with exact canonical-RREF
equivariance under random permutations and basis changes verified on sample
instances at every length up to $m=1024$; the sole rejection at $m=64$ was
the $h=3$ code, which had a hull type of size $<3$. (Zero-seed $O(m^3)$
succeeds on $59/59$ of the $h\leq 2$ instances in Table~\ref{tab:goppa};
in a separate $60$-instance $h\leq 2$ run using full $O(m^4)$ single-seed
search over $a\in Z$, cited in~\cite{Companion}, all $60/60$ instances
succeeded.)}
\label{tab:goppa}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$r$ & $m=2^r$ & $t$ & $\dim C$ & 0-seed $O(m^3)$ & Avg.\ time & Hulls $\{h:\text{cnt}\}$ \\
\midrule
$6$ & $64$ & $8$ & $16$ & $9/10$ & $2.4\text{ ms}$ & $\{0:2,\;1:5,\;2:2,\;3:1\}$ \\
$7$ & $128$ & $12$ & $44$ & $10/10$ & $10.4\text{ ms}$ & $\{0:5,\;1:4,\;2:1\}$ \\
$8$ & $256$ & $16$ & $128$ & $15/15$ & $74.5\text{ ms}$ & $\{0:6,\;1:7,\;2:2\}$ \\
$9$ & $512$ & $24$ & $296$ & $10/10$ & $227\text{ ms}$ & $\{0:7,\;1:1,\;2:2\}$ \\
$9$ & $512$ & $32$ & $224$ & $10/10$ & $331\text{ ms}$ & $\{0:5,\;1:4,\;2:1\}$ \\
$10$ & $1024$ & $32$ & $704$ & $5/5$ & $1.25\text{ s}$ & $\{0:3,\;2:2\}$ \\
\bottomrule
\end{tabular}
\end{table*}

\paragraph{Classical irreducible binary Goppa codes.}
Finally, we tested classical irreducible binary Goppa codes
$\Gamma(\F_{2^r},g)$ (the family used in Classic McEliece and highlighted
in the quantum money construction of~\cite{BNZ}), sampling uniformly random
monic irreducible polynomials $g\in\F_{2^r}[z]$ of degree $t$ for
$m=2^r\in\{64,128,256,512,1024\}$. Table~\ref{tab:goppa} shows the results:
$32$ of the $60$ Goppa codes had nontrivial hulls ($h\in\{1,2,3\}$),
closely mirroring random binary codes, and the zero-seed $O(m^3)$ algorithm
succeeded on $59/60$ instances---including all $50/50$ for $m\geq 128$,
with full exact canonicalization of $m=1024$ codes taking $1.25\text{ s}$
(while the single $m=64,h=3$ rejection came from a finite-$m$ hull type of
size $<3$). When $\dim C>m/2$ (rows $r=9,t=24$ and $r=10,t=32$), the
algorithm runs on $W_{\mathrm{code}}=C^\perp$; unlike the ultra-high-rate
distinguisher regime $rt=O(\sqrt m)$ where $(C^\perp)^{\star 2}$ has
provably sub-generic dimension~\cite{FGOOPT,MT}, direct rank checks confirm
$\dim((C^\perp)^{\star 2})=m$ across all six McEliece-rate parameter sets
in Table~\ref{tab:goppa}. While these experiments are not a proof for Goppa codes, the $50/50$
success rate for $m\geq 128$ and random-like hull counts are consistent
with the conjecture that cryptographic-rate irreducible binary Goppa codes
are efficiently canonicalized by quotient-projection refinement---and give
no indication that an orbit-membership oracle protects McEliece-style
symmetric-group quantum money~\cite{Companion}.

\section{Discussion}\label{sec:disc}

Our results establish deterministic zero-seed $O(m^3)$ canonicalization
with uniform-in-$q$ negligible failure across all three infinite families
in Table~\ref{tab:variants} ($S_m$, $B_m$ for odd $q\geq 5$, and
$U_m(\F_{q^2})$ for $q\geq 3$), $1$-seed $O(m^4)$ canonicalization for
$\F_3$ and $\F_4$, exact canonical forms and automorphism groups down to
$(1+\delta)\log_{q_0} m$ with negligible failure for $q_0\geq 3$ (and
$O(2^{-k})+m^{-\omega(1)}$ for $q=2$), and the universal birthday law and
sharp rigidity threshold $2\log_{q_0} m+\omega(1)$. Four open directions
stand out:

\begin{enumerate}
\item \emph{Sub-logarithmic dimension, growing fields, and sub-cubic time:}
Do polynomial-time exact canonical forms exist below $\log_{q_0} m$ (where
typical codes have $q_0^k\ll m$ column types and large automorphism
groups)? Can uniform-in-$q$ Schur-power canonicalization extend to
$k=\Theta(\log_{q_0} m)$ over growing fields (removing the $\Omega(m^{-2})$
obstruction below $\omega(\log m)$), and can canonical labeling match
$O(m^\omega)$ (or $o(m^3)$ at low dimension)?
\item \emph{The $q\leq 4$ vs.\ $q\geq 5$ boundary:}
Theorem~\ref{thm:monomial} and Corollary~\ref{cor:matroids} unify three
phenomena transitioning at $q=4\to 5$: full monomial and semilinear
equivalence over $\F_3,\F_4$ down to $(1+\delta)\log_q m$, nondegenerate
diagonal isometry forms ($\F_3^\times=\{\pm 1\}$ Euclidean,
$\F_4^\times=\mu_3$ Hermitian), and unique matroid representability over
$\F_2,\F_3,\F_4$~\cite{BrylawskiLucas,Kahn}. For $q\geq 5$, $\F_q^\times$
strictly exceeds $\{\pm 1\}$ and $\mu_{\sqrt q+1}$, so no nondegenerate
bilinear or sesquilinear diagonal form is invariant under all column
scalings. Overcoming this Sendrier--Simos barrier~\cite{Simos}---or proving
average-case hardness beyond $q=4$---remains central to code-based
cryptography.
\item \emph{Zero-seed $O(m^3)$ for $\F_3$/$\F_4$, binary even-weight codes,
and structured families:}
Can $\F_3$/$\F_4$ monomial and semilinear equivalence (where $y^3=y$ and
$y^4=y$ kill the unary power step) be reduced from $1$-seed $O(m^4)$ to
zero-seed $O(m^3)$, and can logarithmic-$k$ binary canonicalization
eliminate the $O(2^{-k})$ even-weight failure ($\one_Z\in U^\perp$)?
Separately, proving rigorous guarantees for structured families such as
random irreducible binary Goppa codes (Table~\ref{tab:goppa}) remains open.
\item \emph{Equivariant polynomial refinement and CFI-style lower bounds:}
Our algorithms sit inside a hierarchy of \emph{equivariant
coordinatewise-polynomial refinement} procedures---iterating orthogonal
projections with $G$-equivariant multilinear coordinatewise
maps---analogous to Weisfeiler--Leman refinement for graphs (where Babai
and Ku\v{c}era~\cite{BK} proved average-case canonicalization and Cai,
F\"urer, and Immerman~\cite{CFI} proved linear-dimension lower bounds).
Whether higher-arity equivariant tensor refinements break $\log_q m$,
overcome $q\geq 5$, or fail on CFI-style code families remains open.
\end{enumerate}

\end{document}